\pdfoutput=1
\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{amscd}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs,array,microtype}
\usepackage{graphicx}
\hypersetup{hypertexnames=false}
\usepackage{tabularx}
\usepackage{longtable}
\usepackage[nameinlink,capitalize]{cleveref}

\numberwithin{equation}{section}

\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcounter{prooflink}
\renewcommand{\theprooflink}{\ifnum\value{subsection}=0 \thesection\else\thesubsection\fi}
\newcommand{\prooflink}[1]{\par\noindent{\small Proof in Appendix~\ref{proof:#1}.}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spec}{spec}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Energy}{\mathcal E}\newcommand{\cJ}{\mathcal J}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\makeatletter
\newdimen\pagefoot@stretch
\def\@texttop{\begingroup\vbadness\@M\global\pagefoot@stretch\z@
 \loop\setbox\z@\vbox to\@colht{\unvcopy\@outputbox\vskip-\dp\@outputbox
 \vskip\z@\@plus\pagefoot@stretch}\@tempswafalse
 \ifnum\badness>100 \ifdim\pagefoot@stretch<\@colht\@tempswatrue\fi\fi
 \if@tempswa\global\advance\pagefoot@stretch2\p@\repeat\endgroup}
\def\@textbottom{\vskip\z@\@plus\pagefoot@stretch}
\@ifundefined{abstractfont}{}{\g@addto@macro\abstractfont{\relax\unboldmath}}
\@ifundefined{keywordfont}{}{\g@addto@macro\keywordfont{\relax\unboldmath}}
\makeatother
\providecommand*{\DOI}[1]{\unskip\space\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\providecommand*{\arxiv}[1]{arXiv:\href{https://arxiv.org/abs/#1}{\nolinkurl{#1}}}

\newcommand{\cF}{\mathcal F}
\newcommand{\sK}{\mathsf K}
\newcommand{\rI}{\mathrm i}
\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}

\begin{document}

\title{Isospectral Jacobi matrices of minimal resolvent-diagonal energy}

\author*[1,2]{\fnm{Dmitry} \sur{Pasechnyuk-Vilensky}}\email{dmivilensky1@gmail.com}

\author[1]{\fnm{Martin} \sur{Tak\'a\v{c}}}\email{Takac.MT@gmail.com}

\affil[1]{\orgname{Mohamed bin Zayed University of Artificial Intelligence}, \orgaddress{\city{Abu Dhabi}, \country{United Arab Emirates}}}

\affil[2]{\orgdiv{Laboratoire Jean Kuntzmann}, \orgname{Universit\'e Grenoble Alpes}, \orgaddress{\city{Saint-Martin-d'H\`eres}, \country{France}}}

\abstract{We minimize the sum of squares of the diagonal entries of $(I-J)^{-1}$ over the Jacobi matrices $J$ with prescribed eigenvalues $\zeta_1,\dots,\zeta_n\in(-1,1)$, equivalently over the probability measures with positive weights on $\{\zeta_1,\dots,\zeta_n\}$. When the $\zeta_k$ are the zeros of the Jacobi polynomial $P_n^{(\alpha,\beta)}$, $\alpha,\beta>-1$, the infimum is of order $n^3$. The scaled resolvents of the persymmetric matrices converge in trace norm to the inverse of a Schr\"odinger operator on $(0,1)$ with two inverse-square ends and the eigenvalues $j_{\alpha,k}^2$, constructed by the Gel'fand--Levitan method; its energy $c_*(\alpha)$, independent of $\beta$, is an asymptotic upper bound for $n^{-3}$ times the infimum. Packing every matrix into a density on the line and the sharp Gagliardo--Nirenberg inequality of Sz.-Nagy give an explicit lower bound for all $\alpha,\beta$. The two bounds meet at $\alpha=1/2$, where the limit operator is the Dirichlet Laplacian and its density $\frac14\sech^4$ is the Sz.-Nagy extremal: for every $\beta>-1$ the infimum is $\frac2{15}n^3(1+o(1))$, and when the $\zeta_k$ are the zeros of the Chebyshev polynomial $U_n$ of the second kind, the free Jacobi matrix, whose spectral measure is the Gauss--Chebyshev quadrature of the second kind, is asymptotically optimal. For $\alpha$ near $1/2$ the persymmetric matrices remain asymptotically optimal, with quadratic stability of the continuum problem. The proof uses a second-order expansion of these zeros, uniform up to both endpoints for all $\alpha,\beta>-1$.}



\maketitle

\section*{Introduction}

We study an extremal problem for Jacobi matrices with prescribed spectrum. Let $p$ be a monic polynomial of degree $n$ with simple zeros in $(-1,1)$, and let $\cJ(p)$ be its isospectral fiber: the real symmetric tridiagonal matrices with positive off-diagonal entries and eigenvalues equal to the zeros of $p$. In the language of orthogonal polynomials, $\cJ(p)$ consists of the Jacobi matrices of the probability measures $\mu=\sum_kw_k\delta_{\zeta_k}$, $w_k>0$, on the zeros $\zeta_k$ of $p$~\cite[Section~2, (3)--(5), and Section~5, (17)]{dBG}, and $d_i=[(I-J)^{-1}]_{ii}=\int(1-x)^{-1}\psi_i(x)^2\dd\mu(x)$ with the orthonormal polynomials $\psi_i$ of $\mu$ (\cref{ss:fiber}): the problem is to choose the weights on fixed nodes. The $d_i$ form the diagonal of the Green function of $J$ at the edge $x=1$, a discrete counterpart of~\cite[Section~6]{GS96a}. Their sum $p'(1)/p(1)$ is the same for every $J\in\cJ(p)$, and the energy $\Energy(J)=\sum_id_i^2$ measures how evenly $J$ distributes it along the chain. By the Schur--Horn theorem~\cite[Theorems~4 and~5]{Hor54}, \cite[Theorem~II.1.10 and Exercises~II.1.11--II.1.12]{Bha}, a vector is the diagonal of a real symmetric matrix with given eigenvalues if and only if it is majorized by the vector of these eigenvalues; so some orthogonal conjugate of the edge resolvent has constant diagonal, which minimizes the sum of squares (\cref{ss:fiber}). The tridiagonal constraint removes this convexity: in the compact form, the diagonal map has a nonconvex image on an isospectral set, as noted in~\cite[pp.~46 and~48]{BFR90}. For $p=2^{-n}U_n$, the monic Chebyshev polynomial of the second kind, we prove that the infimum of $\Energy$ over $\cJ(p)$ is $\frac2{15}n^3(1+o(1))$ and is attained up to the factor $1+o(1)$ by the free Jacobi matrix, with zero diagonal and off-diagonal entries $1/2$, whose spectral measure is the Gauss--Chebyshev quadrature of the second kind (\cref{cor:U}).

The problem arose for momentum methods defined by Jacobi matrices: up to normalization, $\Energy(J)$ is the squared first-order response at the spectral endpoint of the three-term recurrence of $J$ when its operator is perturbed independently at every step~\cite[Theorem~5.2 and (3)]{PT1}. Reversal of the vertices preserves $\cJ(p)$ and $\Energy$; its unique fixed point, the persymmetric $J_p^*$ with weights proportional to $|p'(\zeta_k)|^{-1}$, is a critical point of $\Energy$ (\cref{ss:fiber}) and the natural candidate for the minimum.

For the zeros $\zeta_{n,1}>\cdots>\zeta_{n,n}$ of the Jacobi polynomial $P_n^{(\alpha,\beta)}$, $\alpha,\beta>-1$, the hard edge at $x=1$ sets the scale: $2n^2(1-\zeta_{n,k})\to j_{\alpha,k}^2$ for the positive zeros $j_{\alpha,k}$ of the Bessel function $J_\alpha$, and the scaled edge spectrum, the eigenvalues $[n^2(1-\zeta_{n,k})]^{-1}$ of $n^{-2}(I-J)^{-1}$, converges in $\ell^1$ to $\Lambda^{(\alpha)}=(\Lambda_k)_{k\ge1}$, $\Lambda_k=2/j_{\alpha,k}^2$ (\cref{lem:spec}). Here $\sum_id_i=p'(1)/p(1)=n^2M(1+(\alpha+\beta+1)/n)$, $M=\sum_k\Lambda_k=1/(2(\alpha+1))$, and Cauchy--Schwarz gives $n^{-3}\Energy(J)\ge M^2(1+(\alpha+\beta+1)/n)^2$; with the upper bound of result~(1) below, the minimal energy is of order $n^3$. We study\phantomsection\label{intro:e}
\[
 e(\alpha,\beta)=\liminf_{n\to\infty}\ \inf_{J\in\cJ(P_n^{(\alpha,\beta)})}
 n^{-3}\sum_{i=0}^{n-1}[(I-J)^{-1}]_{ii}^2,
 \qquad \alpha,\beta>-1;
\]
as an orthogonal conjugate attains the Cauchy--Schwarz bound, $M^2$ is the limit of the normalized minimum over all real symmetric matrices with these eigenvalues, and $e(\alpha,\beta)-M^2$ is the cost of the tridiagonal structure, $\frac2{15}-\frac19=\frac1{45}$ at $\alpha=1/2$. The main result is the value of $e$ near $\alpha=1/2$: $e(1/2,\beta)=2/15$ for every $\beta>-1$ (result (2)) and $e(\alpha,\beta)=c_*(\alpha)$ for $|\alpha-1/2|<\epsilon_0$ (result (3)). It combines two bounds valid for all $\alpha,\beta>-1$, the upper bound $c_*(\alpha)$ of the canonical continuum limit (result (1)) and the packing lower bound (result (2)); result (4), on the zeros of $P_n^{(\alpha,\beta)}$, controls the finite matrices of (1) up to both spectral edges. Sections~\ref{sec:fiber}--\ref{sec:local} give the statements and short proofs; Appendices~A--F prove the zero expansion, the canonical limit, the packing and the local theory.

\paragraph{Main results.}
\begin{enumerate}[(1), wide]
\item \emph{Canonical limit} (\cref{thm:A}). There is a reflection-symmetric Schr\"odinger operator $H_\alpha=-\partial_t^2+V_\alpha$ on $(0,1)$, self-adjoint and positive with the simple eigenvalues $j_{\alpha,k}^2$ and the Green kernel $G_\alpha$, such that for every $\beta>-1$ the matrices $J_n^*=J_{P_n^{(\alpha,\beta)}}^*$ satisfy $n^{-1}(I-J_n^*)^{-1}_{\lfloor nt\rfloor,\lfloor nt'\rfloor}\to2G_\alpha(t,t')$ uniformly on $[0,1)^2$ and $n^{-3}\Energy(J_n^*)\to c_*(\alpha)=\int_0^1\phi_\alpha(t)^2\dd t$, $\phi_\alpha(t)=2G_\alpha(t,t)$; so $e(\alpha,\beta)\le c_*(\alpha)$, independent of $\beta$. Both ends of $H_\alpha$ have the Frobenius exponent ${\gamma=\alpha/2+3/4}$ of the potential $\gamma(\gamma-1)t^{-2}$; for ${-1<\alpha<-1/2}$, where $\gamma<1/2$, the solution $t^\gamma$ is the larger one at the ends, the nonprincipal branch.
\item \emph{Packing and the Dirichlet point} (\cref{prop:green-coordinate,prop:packing,thm:transfer-main,cor:U}). The spectrum of a density $m\ge0$ on the line consists of the nonzero eigenvalues of the integral operator $\sK_m$ with kernel $\sqrt{m(x)}e^{-|x-y|}\sqrt{m(y)}$, and its energy is $E(m)=\int_\R m^{3/2}\dd x$. In the Green coordinate $x_\alpha$, $\dd x_\alpha=\dd t/\phi_\alpha(t)$, the operator $H_\alpha$ of (1) corresponds to the canonical density $m_\alpha$, with $E(m_\alpha)=c_*(\alpha)$ and spectrum $\Lambda^{(\alpha)}$. Every finite realization packs into a density with the same energy and mass and asymptotically the same spectrum. Under $\xi=\tanh x$~\cite[(3.1)--(3.5)]{BSS00} a density is a string on $(-1,1)$ in the sense of Kac and Krein~\cite[Section~1, p.~20]{KK74}, so the lower bound is an extremal problem for a string with prescribed spectrum, in the line of Krein's extremal problems for the eigenvalues of a string~\cite[p.~163]{Kr51a}. The sharp Gagliardo--Nirenberg inequality of Sz.-Nagy bounds $E(m)$ from below through the second moment $T_2=\sum_k\Lambda_k^2$ of the spectrum, so that $e(\alpha,\beta)\ge(T_2/C_\mathrm{SN})^{3/4}$, $C_\mathrm{SN}=(5/18)^{1/3}$, for all $\alpha,\beta>-1$; this bound equals $c_*(\alpha)$ if and only if $m_\alpha$ is an extremal. At $\alpha=1/2$ the reconstruction of (1) is explicit: $H_{1/2}=-\partial_t^2$ is the Dirichlet Laplacian, $\phi_{1/2}(t)=2t(1-t)$, and $m_{1/2}=\frac14\sech^4$ is the Sz.-Nagy extremal; for every $\beta>-1$,
\[
 e(1/2,\beta)=c_*(1/2)=\frac2{15}.
\]
\item \emph{Local optimality} (\cref{thm:unified-stability,cor:unified-finite}). There is $\epsilon_0>0$ such that for ${|\alpha-1/2|<\epsilon_0}$, $M'>0$ and every density $m\in L^{3/2}(\R)$ with $\int_\R m\dd x\le M'$,
\[
 \int_\R m(x)^{3/2}\dd x-c_*(\alpha)\ge\kappa\inf_{b\in\R}\nrm{m^{3/4}(\cdot+b)-m_\alpha^{3/4}}_2^2-C_{M'}\nrm{\mu(m)-\mu(m_\alpha)}_{\ell^2},
\]
where $\mu(m)$ lists the eigenvalues of $\frac12\sK_m$ in nonincreasing order, and ${\kappa>0}$ and $C_{M'}$ are independent of $\alpha$; at the exact limiting spectrum, $m_\alpha$ is the unique minimizer of the energy up to translation. Using the whole spectrum instead of its second moment, the packing bound of (2) improves to $c_*(\alpha)$; like that of (2), it needs only the $\ell^1$ limit $\Lambda^{(\alpha)}$ of the scaled edge spectrum (\cref{thm:transfer-main}, \cref{cor:unified-finite}(a)). For every $\beta>-1$ the infimum of $n^{-3}\Energy$ on $\cJ(P_n^{(\alpha,\beta)})$ converges to $c_*(\alpha)=\lim_nn^{-3}\Energy(J_n^*)$: $e(\alpha,\beta)=c_*(\alpha)$, and the persymmetric realizations are asymptotically optimal.
\item \emph{Zeros of the Jacobi polynomials} (\cref{prop:zeros}). For all $\alpha,\beta>-1$ the zeros $\zeta_{n,k}=\cos\vartheta_{n,k}$ of $P_n^{(\alpha,\beta)}$ satisfy, uniformly for $k\le\lceil n/2\rceil$,
\[
 \vartheta_{n,k}=x_k+\frac{c_{0\alpha}\cot(x_k/2)-c_{0\beta}\tan(x_k/2)}{4N^2}+O\Bigl(\frac1{Nk^3}+\frac1{N^3k}\Bigr),
\]
where $N=n-1+\gamma_\alpha+\gamma_\beta$, $x_k=(k-1+\gamma_\alpha)\pi/N$, $\gamma_a=a/2+3/4$, $c_{0a}=1/4-a^2$, and the implied constant depends only on $\alpha,\beta$; reflection gives the zeros near $-1$. Up to the edges, expansions of this order were known for $\alpha,\beta$ in parts of $[-1/2,\infty)$, in part with a weaker remainder~\cite[Theorems~5.1 and~5.2]{BG88}, \cite[Corollary~2]{FW85}, and at the edge $x=1$ for $\alpha\ge0$~\cite[Theorem~2]{MZL03}; (4) holds for all $\alpha,\beta>-1$, in particular at an edge whose parameter lies in $(-1,-1/2)$, and \cref{app:edge} compares the ranges and the uniform expansion of~\cite[Theorem~5.1]{WZ03}.
\end{enumerate}

\paragraph{Related work.}
A persymmetric (mirror-symmetric) XX spin chain transfers a state perfectly between its ends if its consecutive eigenvalue gaps are odd multiples of one positive number~\cite[Sections~III--IV, (29)--(30)]{VZ12}. The spectrum determines the diagonal of a persymmetric Jacobi matrix with given off-diagonal entries~\cite[Theorem~2]{Hoch67}, and de Boor and Saff reconstruct a Jacobi matrix from its spectrum and that of a principal submatrix of order $n-1$~\cite[Theorem~2 and Section~3]{dBS86}.

For regular Sturm--Liouville operators with Dirichlet conditions one spectrum determines a symmetric integrable potential by a theorem of Borg~\cite[Satz~$P_1$, p.~69]{Borg46}. At a limit-circle end, which for an inverse-square end of exponent $\gamma$ means $\gamma<3/2$, the spectral measure normalized as in~\cite[Theorem~4.1]{EGNT13b}, or two spectra, determine a locally integrable potential together with any separated boundary condition there~\cite[Lemma~4.2 and Corollaries~3.5 and~4.6]{EGNT13b}, in particular on the nonprincipal branch. On the principal branch, uniqueness for Bessel-type ends is proved in~\cite[Theorems~1.2 and~1.3]{Car97} and~\cite[Theorem~2.8]{KST10}; for integer indices the spectral data are characterized~\cite[Theorems~1.1 and~1.2]{AHM07}, and each admissible spectrum belongs to a unique symmetric problem~\cite[Theorem~4.8]{Gul23}. With splitting at the midpoint as in the proof of~\cite[Theorem~1.4]{Car97}, one spectrum determines $H_\alpha$ (\cref{ss:limit}). New here is the existence of an operator with these spectral data for noninteger $\gamma$, in particular on the nonprincipal branch $\gamma<1/2$: the operator $H_\alpha$ of (1) is the Gel'fand--Levitan reconstruction~\cite{GeLe51}, \cite[Section~2.3]{Mar86} from its eigenvalues and explicit norming constants, with two inverse-square ends of one real exponent $\gamma>1/4$ (\cref{app:closure}). The finite matrices reach it through the discrete form of the method~\cite[Section~3]{GW89}, \cite{DBK05} (\cref{sec:finite-square}), with control uniform up to both spectral edges that rests on (4) (\cref{app:aw,app:dgl,app:edge}); the continuum limit of discrete reconstruction is known for a smooth, strictly positive coefficient~\cite{BDK05c}.

For persymmetric para-Racah chains, whose spectra are quadratic bi-lattices~\cite[(8)]{BCL26a}, Beaulac et al.\ derive formally a trigonometric P\"oschl--Teller operator with inverse-square walls at both ends and, in general, at the center~\cite[Section~3, (33)--(35)]{BCL26a}, discuss the self-adjoint extension selected by the chain at these three points~\cite[Section~4.1]{BCL26a} and prove the limit of each fixed mode away from the center~\cite[Proposition~1]{BCL26a}. For the Jacobi zeros, $H_\alpha$ has the squared Bessel zeros as eigenvalues and no central singularity, and every mode converges uniformly on $[0,1)$; the comparison chain of our proof, a truncated Askey--Wilson chain (\cref{app:aw}), is a $q$-analogue of the para-Racah chains, as its $q$-para-Racah polynomials reduce to para-Racah polynomials for $q\to1$~\cite[Section~3.3, (3.23)]{LVZ18}. \Cref{thm:A} is a hard-edge limit for discrete measures on the zeros of $P_n^{(\alpha,\beta)}$, whose gaps near $\pm1$ are of order $n^{-2}$. Riemann--Hilbert analysis gives Bessel-type limits near $x=1$ for analytic modifications of the Jacobi weight~\cite[Theorem~1.13]{KMVV04}, and the asymptotics of discrete orthogonal polynomials whose nodes have a positive real-analytic density on a closed interval and whose weights are $e^{-NV}/|p'|$ at the zeros of the node polynomial $p$~\cite[Section~1.3.1, (1.14)--(1.16)]{BKMM07}; for $V=0$ these are the persymmetric weights \eqref{lem:persym}. The Laguerre and Jacobi models of Dyson index $\infty$ discretize the Bessel operator~\cite[Theorems~5.6 and~5.10]{ES07}; for general index, scaled inverses of the bidiagonal Laguerre models converge in Hilbert--Schmidt norm along subsequences~\cite[Lemma~6]{RR09}. The operator $\sK_m$ is twice the Birman--Schwinger operator for $-y''+y=z\,m\,y$ on $\R$. Thus an eigenvalue $\lambda>0$ of $\sK_m$ corresponds to $z=2/\lambda$. After $x\mapsto x/2$ the equation is the Camassa--Holm isospectral problem~\cite[(2) and (36)--(37)]{EKT16}; Beals, Sattinger and Szmigielski~\cite[(2.1), (3.1)--(3.5)]{BSS00} use the opposite sign of $z$.
\section{The finite fiber and its spectral data}\label{sec:fiber}

\subsection{The fiber and its energy}\label{ss:fiber}

Let $p$ be monic of degree $n$, with zeros $1>\zeta_1>\cdots>\zeta_n>-1$. For any scalar normalization of a polynomial, $\cJ(p)$ denotes the fiber of its monic normalization. Number the vertices of $J\in\cJ(p)$ by $0,\ldots,n-1$ and set
\begin{equation}\label{eq:energy}
 d_i(J)=[(I-J)^{-1}]_{ii},\qquad
 \Energy(J)=\sum_i d_i(J)^2,\qquad
 \sum_i d_i(J)=\frac{p'(1)}{p(1)}.
\end{equation}
Cauchy--Schwarz gives $\Energy(J)\ge n^{-1}(p'(1)/p(1))^2$, and some orthogonal conjugate of $(I-J)^{-1}$ has constant diagonal and attains this bound~\cite[Theorem~II.1.10 and Exercise~II.1.11]{Bha}.

Let $\varphi_k$ be the unit eigenvector at $\zeta_k$, positive at vertex zero; the weights $w_k=\varphi_k(0)^2>0$ sum to one. Conversely, orthonormalizing $1,x,\ldots,x^{n-1}$ for $\sum_k w_k\delta_{\zeta_k}$ gives polynomials $\psi_i$ and their Jacobi recurrence~\cite[Section~2, (3)--(5)]{dBG}, so
\begin{equation}\label{eq:eigvec}
 \varphi_k(i)=\sqrt{w_k}\psi_i(\zeta_k),\qquad
 d_i(J)=\sum_k\frac{w_k\psi_i(\zeta_k)^2}{1-\zeta_k},
\end{equation}
and the open probability simplex parametrizes the fiber analytically.

Let $\mathsf R$ be the reversal permutation matrix and $v$ the weights of $\mathsf RJ\mathsf R$; $J$ is persymmetric when $\mathsf RJ\mathsf R=J$. The endpoint cofactor and its residue at $\zeta_k$ give
\[
 \varphi_k(0)\varphi_k(n-1)p'(\zeta_k)=\prod_{i=1}^{n-1}J_{i-1,i},
 \qquad v_k=\frac{[w_kp'(\zeta_k)^2]^{-1}}
 {\sum_\ell[w_\ell p'(\zeta_\ell)^2]^{-1}}.
\]
As the weights determine the matrix, $J$ is persymmetric if and only if $w=v$, that is,
\begin{equation}\label{lem:persym}
 w_k^*=\frac{|p'(\zeta_k)|^{-1}}{\sum_\ell|p'(\zeta_\ell)|^{-1}}.
\end{equation}
So $\cJ(p)$ contains exactly one persymmetric matrix $J_p^*$, with the weights \eqref{lem:persym}~\cite[p.~254]{dBG}, \cite[(3.8)]{GTVZ17}; its uniqueness, with a construction from the spectrum, is also proved in~\cite[Theorem~3]{Hoch74} and~\cite[Lemma~3.2]{GTVZ17}. Its eigenvectors have reflection sign $(-1)^{k-1}$ and its resolvent diagonal is symmetric.

In the analytic coordinates $\xi_k=\log(w_k|p'(\zeta_k)|)$ modulo constants, reversal is $\xi\mapsto-\xi$ and preserves $\Energy$, and $J_p^*$ is $\xi=0$ by \eqref{lem:persym}; as an even smooth function has zero differential at $\xi=0$, $J_p^*$ is a critical point of $\Energy$ on $\cJ(p)$.

\subsection{The limiting spectral data}\label{ss:edge}

For $\alpha,\beta>-1$ write $J_n^*=J_{P_n^{(\alpha,\beta)}}^*$, with eigenvectors $\varphi_{n,k}^*$ and weights $w_{n,k}^*$ as in \eqref{eq:eigvec}. Let $j_{\alpha,k}$ be the ordered positive zeros of the Bessel function $J_\alpha$ of the first kind, and put $\sigma_k=j_{\alpha,k}^2$, $\Lambda_k=2/\sigma_k$ and
\begin{equation}\label{eq:edgedata}
 M=\sum_k\Lambda_k=\frac1{2(\alpha+1)},\qquad
 T_2=\sum_k\Lambda_k^2=\frac1{4(\alpha+1)^2(\alpha+2)}.
\end{equation}
The two sums are the first coefficients of the Bessel product~\cite[(10.21.15)]{DLMF}, which holds for every $\alpha>-1$ by Hadamard's factorization~\cite[Lecture~4, Section~4.2, Theorem~1]{Lev}, as $x^{-\alpha}J_\alpha(x)$ is an entire function of $x^2$ of order $1/2$ with real zeros~\cite[Section~10.21(i)]{DLMF}. Write $\Lambda^{(\alpha)}=(\Lambda_k)_{k\ge1}$, $\gamma_a=a/2+3/4$ and $\gamma=\gamma_\alpha>1/4$.

\begin{lemma}[Spectral convergence]\label{lem:spec}
Let $\zeta_{n,k}$ be the decreasing zeros of $P_n^{(\alpha,\beta)}$ and $r_{n,k}=[n^2(1-\zeta_{n,k})]^{-1}$, with $r_{n,k}=0$ for $k>n$. Then $\|r_n-\Lambda\|_{\ell^1}\to0$.
\end{lemma}
\begin{proof}
As a consequence of the Mehler--Heine formula~\cite[Theorem~8.1.2, (8.1.3)]{Sz}, $n\arccos\zeta_{n,k}\to j_{\alpha,k}$, so $r_{n,k}\to\Lambda_k$ for each $k$. By \eqref{eq:energy}, $\sum_kr_{n,k}=n^{-2}p'(1)/p(1)=(n+\alpha+\beta+1)/(2n(\alpha+1))\to M$. Hence $\|r_n-\Lambda\|_{\ell^1}=2\sum_k(\Lambda_k-r_{n,k})_++\sum_kr_{n,k}-M\to0$, by dominated convergence with $0\le(\Lambda_k-r_{n,k})_+\le\Lambda_k$.
\end{proof}

We write $f\sim g$ when $f/g\to1$ and $f\asymp g$ when $c\le f/g\le C$; the constants $c,C$ depend only on the fixed parameters. For functions $\nrm{\cdot}_p$ is the $L^p$ norm; for operators $\nrm{\cdot}$, $\nrm{\cdot}_1$ and $\nrm{\cdot}_{\mathfrak S_p}$ are the operator, trace and Schatten-class norms.

\section{The canonical continuum limit}\label{sec:canonical}

\subsection{Reconstruction from spectral data}\label{sec:contpersym}

We perturb an explicit reference spectrum whose quadratic part matches the Bessel levels through their constant term. The reference potential and eigenvalues are
\begin{equation}
 q_\alpha(t)=\frac{\gamma(\gamma-1)\pi^2}{\sin^2\pi t}+c_0,
 \qquad \tau_k=\pi^2(k-1+\gamma)^2+c_0,
 \qquad c_0=\tfrac14-\alpha^2.
\end{equation}
Let $f(t,z)$ solve $-f''+q_\alpha f=zf$ with
$f(t,z)=t^\gamma(1+O(t^2))$ as $t\downarrow0$; the order of this remainder specifies the branch for every $\gamma>1/4$. These are the P\"oschl--Teller data~\cite[(2a), (8a)]{PTel33} with both exponents $\gamma$, derived there for exponents greater than~$1$; for every $\gamma>1/4$, the Gegenbauer equation in the angle variable~\cite[(4.7.11)]{Sz} shows that $\sin^\gamma(\pi t)\,C_{k-1}^{(\gamma)}(\cos\pi t)$ solves $-f''+q_\alpha f=\tau_kf$, and \cref{lem:f} gives the norms. McMahon's expansion, proved for every $\alpha>-1$ in the proof of \cref{prop:zeros}, gives $\sigma_k-\tau_k=O(k^{-2})$. Define
\begin{equation}\label{eq:norming-main}
 c_k^0=\biggl(\int_0^1f(t,\tau_k)^2\dd t\biggr)^{-1},\qquad
 c_k=c_k^0\prod_{\ell\ne k}\frac{\tau_\ell-\tau_k}{\sigma_\ell-\sigma_k}.
\end{equation}
By \cref{lem:recon-data}(a) the product converges absolutely and gives $c_k$ in closed form; it is the continuum form of the reciprocal-derivative weights \eqref{lem:persym}.

The two sets of spectral data give, on $0\le t',t\le1/2$, the kernel
\begin{equation}\label{eq:F}
 F_\alpha(t,t')=\sum_{k\ge1}
 \bigl[c_k f(t,\sigma_k)f(t',\sigma_k)-c_k^0f(t,\tau_k)f(t',\tau_k)\bigr].
\end{equation}
For $0<t\le1/2$, let $\cF_t=\cF_{\alpha,t}$ be the integral operator with kernel $F=F_\alpha$ on $L^2((0,t),\dd t')$. The kernel $K=K_\alpha$ and the transformed waves $u$ are determined by
\begin{equation}\label{eq:GL}
 \begin{aligned}
 &K(t,t')+F(t,t')+\int_0^tK(t,r)F(r,t')\dd r=0,\qquad 0\le t'\le t\le1/2,\\
 &u(t,z)=f(t,z)+\int_0^tK(t,t')f(t',z)\dd t'.
 \end{aligned}
\end{equation}
With $\mathsf k(t)=K(t,t)$ and $V_\alpha=q_\alpha+2\mathsf k'$, by \cref{prop:reconstruction} the waves $\upsilon_k=\sqrt{c_k}u(\cdot,\sigma_k)$, reflected from $(0,1/2]$ with sign $(-1)^{k-1}$, are the eigenfunctions of the operator $H_\alpha$ of \cref{thm:A} below, bounded uniformly in $k$ and $t$, and $G_\alpha(t,t')=\sum_k\upsilon_k(t)\upsilon_k(t')/\sigma_k$ is its Green kernel.

\subsection{The limiting operator and energy}\label{ss:limit}

Write $W(f,g)=fg'-f'g$; the maximal domain consists of the $v$ with $v,v'$ locally absolutely continuous and $v,-v''+V_\alpha v\in L^2(0,1)$, and $(\mathcal U_nv)(t)=\sqrt nv_{\lfloor nt\rfloor}$, $0\le t<1$.

\begin{theorem}[Canonical limit]\label{thm:A}
Let $\alpha>-1$ and $\gamma=\alpha/2+3/4$, and put
\[
 \sigma_k=j_{\alpha,k}^2,\qquad
 c_k=\frac{2^{\alpha+1}\Gamma(\gamma)^2}{\sqrt{\pi}\,\Gamma(\alpha+3/2)^2}\,\frac{j_{\alpha,k}^{\alpha+1}}{|J_{\alpha+1}(j_{\alpha,k})|}.
\]
The Gel'fand--Levitan construction of \cref{sec:contpersym} gives from these data a real potential $V_\alpha\in C(0,1)$ with $V_\alpha(1-t)=V_\alpha(t)$ and, for every complex $z$, a solution $u(t,z)=t^\gamma(1+O(t))$, $t\downarrow0$, of $-u''+V_\alpha u=zu$. The operator $H_\alpha=-\partial_t^2+V_\alpha$ on the maximal domain restricted by
\[
 \lim_{t\downarrow0}W(v,u_0)(t)=\lim_{t\uparrow1}W(v,u_0(1-\cdot))(t)=0,\qquad
 u_0=u(\cdot,0),
\]
is self-adjoint and positive, with the simple eigenvalues $\sigma_k$ and a continuous Green kernel $G_\alpha$. For every $\beta>-1$, the operators $\mathcal U_n(2n^2(I-J_n^*))^{-1}\mathcal U_n^*$ converge to $H_\alpha^{-1}$ in trace norm, $n^{-1}(I-J_n^*)^{-1}_{\lfloor nt\rfloor,\lfloor nt'\rfloor}\to2G_\alpha(t,t')$ uniformly on $[0,1)^2$, and
\begin{equation}\label{eq:canonical}
 n^{-3}\Energy(J_n^*)\to c_*(\alpha)=\int_0^1\phi_\alpha(t)^2\dd t,\qquad \phi_\alpha(t)=2G_\alpha(t,t).
\end{equation}
\end{theorem}
\par\noindent{\small Proof in \cref{sec:finite-square}.}

As $J_n^*\in\cJ(P_n^{(\alpha,\beta)})$, \eqref{eq:canonical} gives $e(\alpha,\beta)\le c_*(\alpha)$. Computed numerically from the spectral data (Nystr\"om discretization of \eqref{eq:GL}), $c_*(-3/4)\approx4.4795$, $c_*(0)\approx0.29411$, $c_*(1)\approx0.076085$ and $c_*(2)\approx0.034478$. The regular part $V_\alpha-q_\alpha$ equals $2\mathsf k'$ on $(0,1/2]$ and is continuous on $(0,1)$; as $\mathsf k$ is continuous on $[0,1/2]$ with $\mathsf k(0)=\mathsf k(1/2)=0$, its primitive vanishes at the ends: $\int_t^{1/2}(V_\alpha-q_\alpha)\dd r=-2\mathsf k(t)\to0$ as $t\downarrow0$. For $\alpha$ near $1/2$ it is bounded, with $\mathsf k''$ square integrable (\cref{lem:k-small}).

The spectrum alone determines $H_\alpha$ among reflection-symmetric operators: if $V$ is real and locally integrable on $(0,1)$ with $V(1-t)=V(t)$, and $H$ is a self-adjoint realization of $-\partial_t^2+V$ with purely discrete spectrum $\{j_{\alpha,k}^2\}_{k\ge1}$ and separated boundary conditions, absent at limit-point ends, that $t\mapsto1-t$ maps onto each other, then $V=V_\alpha$ almost everywhere and $H=H_\alpha$. $H$ and $H_\alpha$ split at the midpoint, as in the proof of~\cite[Theorem~1.4]{Car97}, into Neumann and Dirichlet realizations on $(0,1/2)$. With the regular end at $1/2$, the two spectra of each operator are the poles and the zeros of a Nevanlinna--Herglotz function~\cite[Theorem~4.1, (4.2) and (4.6)]{EGNT13b}, hence interlace~\cite[Lecture~27, Section~27.2, Theorem~1]{Lev}. The ground state has no zero in $(0,1)$, so it is even and $\sigma_1$ is a Neumann level; by interlacing, the Neumann levels of $H$ and of $H_\alpha$ are the odd-indexed ones. So \cite[Corollary~4.6]{EGNT13b}, applied on $(0,1/2)$ with the regular end $1/2$, identifies their halves, its shift $\eta_0$ being zero on the common interval. For $-1<\alpha<-1/2$ the spectrum therefore selects the nonprincipal boundary condition as well.

At $\alpha=1/2$, $J_{1/2}(x)=(2/(\pi x))^{1/2}\sin x$~\cite[(10.2.2), (5.5.5)]{DLMF} gives $\sigma_k=\tau_k=\pi^2k^2$, $\gamma=1$ and $c_0=0$, so $q_{1/2}=0$, $c_k=c_k^0$, $F=K=0$ and the Gel'fand--Levitan correction vanishes: $u=f$, $u(t,0)=t$, and, as $W(v,t)=v-tv'\to v(0)$, $H_{1/2}=-\partial_t^2$ is the Dirichlet Laplacian, with Green kernel $(t\wedge t')(1-t\vee t')$, $\phi_{1/2}(t)=2t(1-t)$ and $c_*(1/2)=4\int_0^1t^2(1-t)^2\dd t=2/15$.

\subsection{The finite reconstruction}\label{sec:finite-square}

The finite matrices are reached through the discrete form of the reconstruction of \cref{sec:contpersym}. The comparison chain $J_n^0$ is an explicit persymmetric truncation of the Askey--Wilson recurrence (\cref{app:aw}); its eigenvalues $\zeta_{n,k}^0$ are close to the Jacobi zeros at both edges (\cref{prop:zeros}(b)), and $w_{n,k}^0$ and $\psi_{n,i}^0$ denote its spectral weights and orthonormal polynomials. As the spectral measure $\sum_kw_{n,k}^*\delta_{\zeta_{n,k}}$ of $J_n^*$ is positive on $n$ distinct nodes, the Gram matrix of the $\psi_{n,i}^0$ in it,
\[
 \delta_{ij}+(B_n)_{ij}=\sum_{k=1}^n w_{n,k}^*\psi_{n,i}^0(\zeta_{n,k})\psi_{n,j}^0(\zeta_{n,k}),\qquad 0\le i,j<n,
\]
is positive definite, and orthonormalizing $\psi_{n,0}^0,\psi_{n,1}^0,\ldots$ in this measure gives the orthonormal polynomials of $J_n^*$, both with positive leading coefficients:
\begin{align}
 \psi_{n,i}^*&=\Psi_{n,i}^{-1/2}\Bigl(\psi_{n,i}^0+\sum_{j<i}c_{n,ij}\psi_{n,j}^0\Bigr),\label{eq:cholesky}\\
 c_{ij}+B_{ij}+\sum_{\ell<i}c_{i\ell}B_{\ell j}&=0\quad(j<i),\qquad
 \Psi_i=1+B_{ii}+\sum_{j<i}c_{ij}B_{ji},\label{eq:dgl}
\end{align}
the second line being orthogonality to $\psi_{n,j}^0$, $j<i$, and normalization. This Cholesky orthogonalization is the discrete Gel'fand--Levitan reconstruction of Gladwell and Willms~\cite[Section~3]{GW89}, in the form of~\cite[Section~2.1, Theorems~1 and~2, Algorithm~1 and (7), and Section~2.2]{DBK05}: \eqref{eq:dgl} and \eqref{eq:cholesky} are the discrete forms of the two lines of \eqref{eq:GL}, with datum $B_n$ and kernel $(c_{n,ij})_{j<i}$. The proof of the finite part of \cref{thm:A} establishes the vertical arrows of the diagram, from left to right:
\[
\begin{CD}
 (J_n^0;\,w_n^*) @>\text{Gram}>> I+B_n @>\eqref{eq:dgl}>> (c_{n,ij}) @>\eqref{eq:cholesky}>> J_n^*\\
 @V{\text{Lem.~\ref{lem:spec}, \ref{lem:aw-limit}, \ref{lem:gram-data}}}VV @V{\eqref{eq:gram-limit}}VV @V{\text{Lem.~\ref{lem:dgl-stability}}}VV @VV{\text{Prop.~\ref{prop:finite-limit}}}V\\
 (q_\alpha;\,\sigma_k,c_k) @>\eqref{eq:F}>> F_\alpha @>\eqref{eq:GL}>> K_\alpha @>\text{Prop.~\ref{prop:reconstruction}}>> H_\alpha
\end{CD}
\]
Its horizontal arrows are the constructions of this section and of \cref{sec:contpersym}. Its vertical arrows are limits in $t=i/n$ and $z=2n^2(1-x)$, labeled by the lemmas, propositions and equations that give them; the middle two concern $nB_n$ and $nc_{n,ij}$ on the first half of the chain, up to alternating copies of $F_\beta$ and $K_\beta$ (\cref{app:aw} scales by $2N^2$, with the same limits, as $N-n$ is bounded).

Put $t_i=i/n$, $I_n=\{0,\ldots,\lfloor n/2\rfloor\}$, $\bar n=\lceil n/2\rceil$, and $\hat d_k=\min(k,n+1-k)$. The datum involves both edges: its limit is $F_\alpha$ plus an alternating copy of $F_\beta$, which enters the waves through alternating sums that vanish in the limit. As $(-1)^{k-1}w_{n,k}^*$ is proportional to $1/p'(\zeta_{n,k})$ for $p=P_n^{(\alpha,\beta)}$ \eqref{lem:persym}, Lagrange interpolation gives $\sum_k(-1)^{k-1}w_{n,k}^*\pi(\zeta_{n,k})=0$ for every polynomial $\pi$ of degree at most $n-2$~\cite[(3.25) and Lemma~3.4]{GTVZ17}, so for $i,j\in I_n$ with $i+j\le n-2$ the odd and even nodes each contribute half of the Gram entry, the discrete counterpart of \cref{lem:parity}.

\begin{lemma}[Comparison chain]\label{lem:aw-limit}
The chain $J_n^0$ is persymmetric with the simple eigenvalues $\zeta_{n,k}^0$, and for large $n$:
\begin{enumerate}[(a)]
\item for fixed $k$ and $x_n$ with $2n^2(1-x_n)\to z\in\C$,
\[
 \sup_{0\le i\le n/2}\Bigl|\sqrt{nw_{n,k}^0}\,\psi_{n,i}^0(x_n)-\sqrt{c_k^0}\,f(i/n,z)\Bigr|\to0;
\]
\item for all $k$, all $i\le n/2$ and all $x$ between $\zeta_{n,k}^0$ and $\zeta_{n,k}$,
\[
 nw_{n,k}^0\le C\Bigl(\frac{\hat d_k}n\Bigr)^{2\gamma_{(k)}},\qquad
 \sqrt{nw_{n,k}^0}\,|\psi_{n,i}^0(x)|\le C,\qquad
 \sqrt{nw_{n,k}^0}\,|\partial_x\psi_{n,i}^0(x)|\le \frac{Cn^2}{\hat d_k},
\]
where $\gamma_{(k)}=\gamma$ for $k\le\bar n$ and $\gamma_{(k)}=\gamma_\beta$ otherwise.
\end{enumerate}
\end{lemma}
\prooflink{lem:aw-limit}

\begin{lemma}[Gram datum]\label{lem:gram-data}
For large $n$ and all $k$, $|w_{n,k}^*/w_{n,k}^0-1|\le C\hat d_k^{-2}+o(n^{-1})$, with the last term independent of $k$, and $w_{n,k}^*/w_{n,k}^0\to c_k/c_k^0$ for each fixed $k$. Moreover
\begin{equation}\label{eq:gram-limit}
 \sup_{i,j\in I_n}\bigl|n(B_n)_{ij}-F_\alpha(t_i,t_j)-(-1)^{i+j}F_\beta(t_i,t_j)\bigr|\to0.
\end{equation}
\end{lemma}
\prooflink{lem:gram-data}

\begin{lemma}[Discrete Gel'fand--Levitan stability]\label{lem:dgl-stability}
Let $\nu_*>0$ satisfy $I+\cF_{\alpha,t}\ge\nu_*I$ and $I+\cF_{\beta,t}\ge\nu_*I$ for $0<t\le1/2$ (\cref{prop:reconstruction}), and let $B_n$ be real symmetric matrices indexed by $I_n$ that satisfy \eqref{eq:gram-limit}. Then for large $n$:
\begin{enumerate}[(a)]
\item $\ip{(I+B_n)v}{v}\ge\frac12\nu_*\nrm v^2$ for $v\in\R^{I_n}$; hence \eqref{eq:dgl} determines $c_{n,ij}$ and $\Psi_{n,i}>0$ for $j<i$ in $I_n$, and $\sum_{j<i}|c_{n,ij}|\le C$ and $|\Psi_{n,i}-1|\le C/n$;
\item $\sup_{j<i,\ i\in I_n}\bigl|nc_{n,ij}-K_\alpha(t_i,t_j)-(-1)^{i+j}K_\beta(t_i,t_j)\bigr|\to0$;
\item if $y\in C[0,1/2]$ and $\sup_{j\in I_n}|y_n(j)-y(t_j)|\to0$, then, uniformly in $i\in I_n$,
\[
 \Psi_{n,i}^{-1/2}\Bigl(y_n(i)+\sum_{j<i}c_{n,ij}y_n(j)\Bigr)-y(t_i)-\int_0^{t_i}K_\alpha(t_i,t')y(t')\dd t'\to0.
\]
\end{enumerate}
\end{lemma}
\prooflink{lem:dgl-stability}

\begin{proposition}[Finite waves]\label{prop:finite-limit}
\begin{enumerate}[(a)]
\item For fixed $k$, $\sup_{0\le i<n}\bigl|\sqrt n\,\varphi_{n,k}^*(i)-\upsilon_k(i/n)\bigr|\to0$.
\item $n\varphi_{n,k}^*(i)^2\le C$ for all $n\ge1$, $0\le i<n$ and $1\le k\le n$.
\end{enumerate}
\end{proposition}
\prooflink{prop:finite-limit}

\begin{proof}[Proof of \cref{thm:A}]\refstepcounter{prooflink}\label{proof:thm:A}
\Cref{prop:reconstruction} gives $V_\alpha$, $u(\cdot,z)$ and $H_\alpha$ with the stated properties. Let $\Phi_{n,k}=\mathcal U_n\varphi_{n,k}^*$, a unit vector with $\Phi_{n,k}(t)=\sqrt n\varphi_{n,k}^*(\lfloor nt\rfloor)$, and $r_{n,k}$ as in \cref{lem:spec}. The spectral expansions give
\[
 \mathcal U_n\bigl(2n^2(I-J_n^*)\bigr)^{-1}\mathcal U_n^*=\tfrac12\mathcal G_n,\quad
 \tfrac1n(I-J_n^*)^{-1}_{\lfloor nt\rfloor,\lfloor nt'\rfloor}=\mathcal G_n(t,t'),\quad
 H_\alpha^{-1}=\tfrac12\mathcal G,\quad 2G_\alpha=\mathcal G,
\]
for the operators $\mathcal G_n=\sum_{k\le n}r_{n,k}\Phi_{n,k}\otimes\Phi_{n,k}$ and $\mathcal G=\sum_k\Lambda_k\upsilon_k\otimes\upsilon_k$ and their kernels. By \cref{prop:finite-limit}(a) and the uniform continuity of $\upsilon_k$ on $[0,1]$, $\Phi_{n,k}\to\upsilon_k$ uniformly on $[0,1)$ for each $k$, and by \cref{prop:finite-limit}(b) $|\Phi_{n,k}|\le C$, hence $|\upsilon_k|\le C$. Let $\nrm\cdot_*$ be the trace norm or the supremum of the kernel on $[0,1)^2$; each rank-one term $\Phi_{n,k}\otimes\Phi_{n,k}$, $\upsilon_k\otimes\upsilon_k$ has $\nrm\cdot_*\le C$, so for every $L$
\[
 \nrm{\mathcal G_n-\mathcal G}_*\le\sum_{k\le L}\nrm{r_{n,k}\Phi_{n,k}\otimes\Phi_{n,k}-\Lambda_k\upsilon_k\otimes\upsilon_k}_*+C\sum_{k>L}(r_{n,k}+\Lambda_k).
\]
As $n\to\infty$ the first sum tends to zero, using $\nrm{\Phi\otimes\Phi-\upsilon\otimes\upsilon}_1\le\nrm{\Phi-\upsilon}_2(\nrm\Phi_2+\nrm\upsilon_2)$ for the trace norm, and by \cref{lem:spec} the second tends to $2C\sum_{k>L}\Lambda_k$; letting $L\to\infty$ gives the trace-norm and kernel limits. On the diagonal $d_{\lfloor nt\rfloor}(J_n^*)/n\to\phi_\alpha(t)$ uniformly on $[0,1)$, so $n^{-3}\Energy(J_n^*)=\int_0^1(d_{\lfloor nt\rfloor}(J_n^*)/n)^2\dd t\to c_*(\alpha)$.
\end{proof}

\subsection{The Green coordinate}\label{sec:trichotomy}

The Green diagonal also determines a density with the full limiting spectrum. A density here is a nonnegative function $m\in L^1(\R,\dd x)$, with mass $\nrm m_1=\int_\R m\dd x$ and energy $E(m)=\int_\R m^{3/2}\dd x$, possibly $+\infty$. For a positive compact operator $A$, write $\lambda(A)=(\lambda_k(A))_{k\ge1}$ in nonincreasing order with multiplicities, padded by zeros for finite rank. Let $\sK_m$ be the integral operator on $L^2(\R,\dd x)$ with kernel
\[
 \sK_m(x,y)=\sqrt{m(x)}e^{-|x-y|}\sqrt{m(y)},
\]
and let $A_m$ be the positive operator on $H^1(\R)$, normed by $\int_\R(v'^2+v^2)\dd x$, with form $\int_\R mvw\dd x$; the nonzero eigenvalues of $\sK_m$ are those of $2A_m$, with multiplicities \eqref{eq:Km-Am}.

\begin{proposition}[The Green coordinate]\label{prop:green-coordinate}
Put $h_-=u_0$ and $h_+=u_0(1-\cdot)$, with $u_0$ as in \cref{thm:A}. Then $h_\pm$ are positive on $(0,1)$, $W(h_+,h_-)$ is a positive constant, and
\[
 G_\alpha(t,t')=h_-(t\wedge t')h_+(t\vee t')/W(h_+,h_-),\qquad t\wedge t'=\min(t,t'),\quad t\vee t'=\max(t,t').
\]
Define the Green coordinate $x_\alpha$ and the canonical density $m_\alpha$ by
\begin{equation}\label{eq:xpic}
 \frac{\dd x_\alpha}{\dd t}=\phi_\alpha(t)^{-1},\qquad x_\alpha(1/2)=0,\qquad
 m_\alpha(x_\alpha(t))=\phi_\alpha(t)^2,
\end{equation}
and extend $m_\alpha$ by zero beyond $X_\alpha=x_\alpha((0,1))$. Then
\begin{equation}\label{eq:green-density-kernel}
 2G_\alpha(t,t')=\sqrt{\phi_\alpha(t)\phi_\alpha(t')}
                  e^{-|x_\alpha(t)-x_\alpha(t')|}.
\end{equation}
The nonzero eigenvalues of $\sK_{m_\alpha}$, with multiplicities, are $\Lambda_k=2/\sigma_k$. The nonzero eigenvalues of $A_{m_\alpha}$ are the simple numbers $\sigma_k^{-1}$, and the corresponding unit eigenvectors $e_k$ in $H^1(\R)$ satisfy, up to sign, $e_k(x_\alpha(t))=\sigma_k^{-1/2}\phi_\alpha(t)^{-1/2}\upsilon_k(t)$, $0<t<1$. Moreover
\[
 E(m_\alpha)=c_*(\alpha),\qquad \int_\R m_\alpha(x)\dd x=M,\qquad
 \int_\R\sqrt{m_\alpha(x)}\dd x=1.
\]
\end{proposition}
\prooflink{prop:green-coordinate}

The kernel identity \eqref{eq:green-density-kernel} is the Davies--Harrell representation through the Green diagonal~\cite[Proposition~4.1 and p.~176]{DH87}, proved there for regular or infinite ends; at the singular ends of $H_\alpha$ it is the local form~\cite[Theorem~2.1(3)]{HW13} applied to the factorization of $G_\alpha$ in \cref{prop:green-coordinate}.
For $\alpha=1/2$, $\phi_{1/2}(t)=2t(1-t)$ (\cref{ss:limit}) gives $x_{1/2}(t)=\frac12\log\frac t{1-t}$, $\phi_{1/2}(t_{1/2}(x))=\frac12\sech^2x$ and $m_{1/2}=\tfrac14\sech^4x$.

\section{Packing and the Dirichlet point}\label{sec:lower}

\subsection{Packing all realizations}\label{ss:packing}

\begin{proposition}[Resolvent packing]\label{prop:packing}
Let $J$ be a symmetric tridiagonal $n\times n$ matrix with positive off-diagonal entries and $\nrm J<1$. There are intervals $Z_i$ of lengths $1/d_i$, with disjoint interiors, such that $m_J=\sum_i n^{-2}d_i^2\ind_{Z_i}$ satisfies
\begin{equation}\label{eq:packing-main}
 \begin{gathered}
 \int_\R m_J(x)\dd x=M_J,\qquad
 E(m_J)=n^{-3}\Energy(J),\\
 \nrm{\lambda(\sK_{m_J})-\lambda(n^{-2}(I-J)^{-1})}_{\ell^1}
 \le2\sqrt{M_J/n},\qquad M_J=n^{-2}\tr(I-J)^{-1}.
 \end{gathered}
\end{equation}
\end{proposition}
\prooflink{prop:packing}

Let $p_n$ have degree $n$ and simple zeros $1>\zeta_{n,1}>\cdots>\zeta_{n,n}>-1$, and let $r_{n,k}=[n^2(1-\zeta_{n,k})]^{-1}$, padded by zeros, be its scaled edge spectrum (\cref{lem:spec}). Every $J\in\cJ(p_n)$ satisfies the hypotheses of \cref{prop:packing}, the nonincreasing eigenvalues of $n^{-2}(I-J)^{-1}$ are $r_n$, and $M_J=M_n:=\sum_kr_{n,k}$. Let $\Lambda$ be a nonincreasing positive summable sequence with $M=\sum_k\Lambda_k$ and $T_2=\sum_k\Lambda_k^2$, as in \eqref{eq:edgedata} for $\Lambda^{(\alpha)}$, and put $\varepsilon_n=\sqrt{M_n/n}+\frac12\nrm{r_n-\Lambda}_{\ell^1}$. By \eqref{eq:packing-main}, the triangle inequality and $\lambda(\sK_m)=2\lambda(A_m)$ \eqref{eq:Km-Am}, every $J\in\cJ(p_n)$ satisfies
\begin{equation}\label{eq:transfer}
 \begin{gathered}
 E(m_J)=n^{-3}\Energy(J),\qquad \nrm{m_J}_1=M_n,\\
 \tfrac12\nrm{\lambda(\sK_{m_J})-\Lambda}_{\ell^1}=\nrm{\lambda(A_{m_J})-\tfrac12\Lambda}_{\ell^1}\le\varepsilon_n ,
 \end{gathered}
\end{equation}
with right sides independent of $J$; and $\varepsilon_n\to0$ when $r_n\to\Lambda$ in $\ell^1$, since then $M_n\to M$.

\subsection{The second moment}\label{sec:second}

The simplest spectral constraint is the second moment $T_2(m)=\tr\sK_m^2$, the integral of $m(x)e^{-2|x-y|}m(y)$ over $\R^2$. The sharp Gagliardo--Nirenberg inequality on the line, with sharp constants and extremals due to Sz.-Nagy~\cite[(2) and (4), pp.~64--65]{SzN41} (his parameters $(\alpha,\beta,p)=(2,1,2)$), in the normalization of~\cite[(1.7) and (4.1)]{DELL14}, and H\"older's inequality give (\cref{app:moment})
\begin{equation}\label{eq:sharp-main}
 T_2(m)\le C_\mathrm{SN}E(m)^{4/3},\qquad C_\mathrm{SN}=(5/18)^{1/3},
\end{equation}
for every nonnegative $m\in L^{3/2}(\R,\dd x)$, with $T_2(m)$ the double integral when the mass is infinite; the nonzero equality cases are the functions $c\sech^4(x-x_0)$, $c>0$.

\subsection{The lower bound and its equality}\label{ss:lower-bound}

\begin{theorem}[Lower bound for general edge data]\label{thm:transfer-main}
Let $\Lambda$, $M$, $T_2$, $p_n$, $r_n$, $M_n$ and $\varepsilon_n$ be as in \cref{ss:packing}. Every $J\in\cJ(p_n)$ satisfies $n^{-3}\Energy(J)\ge(\max\{0,T_2-2(M_n+M)\varepsilon_n\}/C_\mathrm{SN})^{3/4}$, and if $r_n\to\Lambda$ in $\ell^1$, then
\[
 \liminf_{n\to\infty}\inf_{J\in\cJ(p_n)}n^{-3}\Energy(J)\ge(T_2/C_\mathrm{SN})^{3/4}.
\]
\end{theorem}
\begin{proof}
The spectrum $\lambda=\lambda(\sK_{m_J})$ of the packed density has $\nrm\lambda_{\ell^1}=\tr\sK_{m_J}=M_n$ \eqref{eq:Km-Am} and $\nrm{\lambda-\Lambda}_{\ell^1}\le2\varepsilon_n$ \eqref{eq:transfer}, and $\sum_k|\lambda_k^2-\Lambda_k^2|\le(\nrm\lambda_{\ell^1}+\nrm\Lambda_{\ell^1})\nrm{\lambda-\Lambda}_{\ell^1}$; hence $|T_2(m_J)-T_2|\le2(M_n+M)\varepsilon_n$. With \eqref{eq:transfer} and \eqref{eq:sharp-main}, $n^{-3}\Energy(J)=E(m_J)\ge(T_2(m_J)/C_\mathrm{SN})^{3/4}$, which gives the first bound. If $r_n\to\Lambda$ in $\ell^1$, then $\varepsilon_n\to0$ and $M_n\to M$ (\cref{ss:packing}), and the first bound tends to $(T_2/C_\mathrm{SN})^{3/4}$.
\end{proof}

For the Jacobi zeros, \cref{lem:spec} gives the hypothesis $r_n\to\Lambda$ of \cref{thm:transfer-main} for all $\alpha,\beta>-1$ with $\Lambda=\Lambda^{(\alpha)}$; the bound $(T_2/C_\mathrm{SN})^{3/4}$ exceeds the Cauchy--Schwarz bound $M^2$ if and only if $-0.5306\ldots<\alpha<10.122\ldots$. As $E(m_\alpha)=c_*(\alpha)$ and $T_2(m_\alpha)=\tr\sK_{m_\alpha}^2=T_2$ (\cref{prop:green-coordinate}), the bound equals $c_*(\alpha)$ if and only if $m_\alpha$ is an equality case of \eqref{eq:sharp-main}. At $\alpha=1/2$ it is one, $m_{1/2}=\frac14\sech^4$ (\cref{sec:trichotomy}), and with $T_2=2/45$ \eqref{eq:edgedata} the bound is $(T_2/C_\mathrm{SN})^{3/4}=2/15=c_*(1/2)$ (\cref{ss:limit}).

\begin{theorem}[The Dirichlet point]\label{cor:U}
For every $\beta>-1$, the infimum of $n^{-3}\Energy$ on $\cJ(P_n^{(1/2,\beta)})$ and $n^{-3}\Energy(J_n^*)$ converge to $c_*(1/2)=2/15$.
\end{theorem}
\begin{proof}
\Cref{thm:transfer-main} with \cref{lem:spec} bounds the lower limit of the infimum from below by $(T_2/C_\mathrm{SN})^{3/4}=2/15$, and the infimum is at most $n^{-3}\Energy(J_n^*)$, which tends to $c_*(1/2)=2/15$ by \cref{thm:A}.
\end{proof}

For $\beta=1/2$, the free chain, with zero diagonal and links $1/2$, is persymmetric with the zeros of $U_n$ as eigenvalues, so it is $J_n^*$. With $\theta_k=k\pi/(n+1)$, $U_n(\cos\theta)=\sin((n+1)\theta)/\sin\theta$ gives $|U_n'(\cos\theta_k)|=(n+1)/\sin^2\theta_k$, so the weights \eqref{lem:persym} of the free chain are $\frac2{n+1}\sin^2\theta_k$, the Christoffel numbers $\frac\pi{n+1}\sin^2\theta_k$ of the weight $(1-x^2)^{1/2}$~\cite[(15.3.4)]{Sz} divided by its mass $\pi/2$: for $U_n$, the spectral measure of the asymptotically optimal realization is the $n$-point Gauss--Chebyshev quadrature of the second kind. As $I-J_n^*$ is half the discrete Dirichlet Laplacian, $d_i(J_n^*)=2(i+1)(n-i)/(n+1)$ and $\Energy(J_n^*)=\frac2{15}n(n+2)(n^2+2n+2)/(n+1)$ for every $n$; so for $U_n$ the theorem follows from this formula and the lower bound of \cref{thm:transfer-main} with \cref{lem:spec}, independently of \cref{thm:A}. Numerically, minimization over the weights of \cref{ss:fiber} from random starts finds no point of $\cJ(2^{-n}U_n)$ with smaller energy than the free matrix for $n\le24$, and the Hessian of $\Energy$ in these weights at the free matrix shows a strict local minimum for $n\le60$; whether it is the exact minimizer for every $n$ is open.

\section{Local optimality near the Dirichlet point}\label{sec:local}

The continuum competitors are the functions $m\ge0$ of finite energy $E(m)=\int_\R m(x)^{3/2}\dd x$, which may have infinite mass. For such $m$ the form $\int_\R mvw\dd x$ on $H^1(\R)$ still defines a positive operator $A_m$, of the Schatten class $\mathfrak S_{3/2}$ (\cref{app:foundation,lem:density-trace-ideal}). Let $\mu(m)=(\mu_n(m))_{n\ge1}=\lambda(A_m)$. By \cref{prop:green-coordinate}, $A_\alpha=A_{m_\alpha}$ has the simple eigenvalues $\mu_n=\mu_n(m_\alpha)=\sigma_n^{-1}=\Lambda_n/2$, with unit eigenvectors $e_n$ in $H^1(\R)$, and $E(m_\alpha)=c_*(\alpha)$. Put $s=\alpha-1/2$, $u_\alpha=m_\alpha^{3/4}$, $g_\alpha(t)=G_\alpha(t,t)=\phi_\alpha(t)/2$, $D(m)=\nrm{m^{3/4}-u_\alpha}_2$, $D_c(m)=\inf_{b\in\R}\nrm{m^{3/4}(\cdot+b)-u_\alpha}_2$, $\Delta_n(m)=\mu_n(m)-\int_\R me_n^2\dd x$ and, for nonnegative sequences $a,b$ with $\sum_ka_k^{3/2}+\sum_kb_k^{3/2}<\infty$, $\Omega_s(a,b)=|\sum_ka_k^2-\sum_kb_k^2|+|s|\sum_k|a_k^{3/2}-b_k^{3/2}|$.

\begin{theorem}[Continuum stability]\label{thm:unified-stability}
There are $\epsilon_0\in(0,1/2]$ and $\kappa,C_\Omega>0$ such that, whenever $|s|<\epsilon_0$ and $m\ge0$ belongs to $L^{3/2}(\R,\dd x)$, of finite or infinite mass,
\begin{equation}\label{eq:unified-omega}
 E(m)-c_*(\alpha)\ge\kappa D_c(m)^2-C_\Omega\Omega_s(\mu(m),\mu(m_\alpha)).
\end{equation}
If in addition $m$ has finite mass $\int_\R m(x)\dd x\le M'$, then, with $C_{M'}=(1+M')C_\Omega$,
\begin{equation}\label{eq:unified-lipschitz}
 E(m)-c_*(\alpha)\ge\kappa D_c(m)^2-C_{M'}\nrm{\mu(m)-\mu(m_\alpha)}_{\ell^2}.
\end{equation}
At the exact spectrum $\mu(m_\alpha)$, $m_\alpha$ is the unique minimizer of $E$ up to translation.
\end{theorem}
\prooflink{thm:unified-stability}

The constants $\epsilon_0$, $\kappa$ and $C_\Omega$ are those produced by the proof from the constants of \cref{prop:calibration,prop:key,prop:diag-reg} and \cref{lem:canonical-metric}. At $\alpha=\frac12$ the theorem holds with some $\kappa>2.9\cdot10^{-6}$ and $C_\Omega=25$, as shown after \cref{lem:global-localization}. The theorem controls the energy by the whole spectrum; for the lowest eigenvalue of a Schr\"odinger operator, stability in terms of the potential is due to Carlen, Frank and Lieb~\cite[Theorem~2.2, pp.~65--66]{CFL14}. Near the translation orbit of $m_\alpha$ the proof gives more: there is $r_2>0$ such that \eqref{eq:unified-omega} holds with $\kappa=\frac1{20}$ if, in addition, $D_c(m)<r_2$ and $\Omega_s(\mu(m),\mu(m_\alpha))\le1$ \eqref{eq:local-stability}.

\Cref{thm:unified-stability} follows from the five links below: \cref{lem:global-localization}, \cref{prop:calibration,prop:key,prop:diag-reg} and \cref{lem:homogeneous-gap}.

\emph{Localization.} By \eqref{eq:sharp-main}, $E(m)\ge E_{\mathrm{SN}}(m)=(T_2(m)/C_\mathrm{SN})^{3/4}$, with equality at $m_{1/2}=\frac14\sech^4$. The Emden--Fowler substitution $u(y)=|y|^{-2}w(\log|y|)$ turns the sharp inequality \eqref{eq:sharp-GN} on the line (\cref{app:moment}) into the sharp Sobolev inequality for radial functions on $\R^6$, the extremal $\sech^2$ becoming the Aubin--Talenti function (cf.~\cite[p.~528]{DELL14} for $S^6$). The explicit stability bound of Dolbeault, Esteban, Figalli, Frank and Loss~\cite{DEFFL25} gives its quantitative form. Here $u_{1/2}=2^{-3/2}\sech^3$ and $\nrm{u_{1/2}}_2^2=\frac2{15}$.

\begin{lemma}[Density stability]\label{lem:global-localization}
There is $c_1>0$ such that for nonzero $m\ge0$ in $L^{3/2}(\R)$
\begin{equation}\label{eq:global-localization}
 E(m)-E_{\mathrm{SN}}(m)\ge c_1\inf_{b\in\R}\nrm{m^{3/4}-\sqrt{15E_{\mathrm{SN}}(m)/2}\,u_{1/2}(\cdot-b)}_2^2.
\end{equation}
\end{lemma}
\prooflink{lem:global-localization}

One can take $c_1=(18+768/c_A)^{-1}>5.9\cdot10^{-6}$, where $c_A=\frac14(\frac1{20}-\frac1{12\sqrt7})>\frac1{220}$ (\cref{sec:localization}). \Cref{lem:global-localization} transfers the stability of the Sz.-Nagy inequality to its dual inequality \eqref{eq:sharp-main}, in the spirit of the duality transfer of~\cite[Theorems~3.2 and~3.3, p.~341]{Car17}.

At $\alpha=\frac12$, \eqref{eq:unified-omega} holds with $\kappa=c_1/2>2.9\cdot10^{-6}$ and $C_\Omega=25$. At $s=0$, \cref{lem:density-trace-ideal} gives $\Omega=\Omega_s(\mu(m),\mu(m_{1/2}))=\frac14|T_2(m)-\frac2{45}|$. If $\Omega\le\frac1{180}$, then $T_2(m)\ge\frac1{45}$, so $m\ne0$; the derivative of $(x/C_\mathrm{SN})^{3/4}$ is at most $\frac94\,2^{1/4}$ for $x\ge\frac1{45}$, so $|E_{\mathrm{SN}}(m)-\frac2{15}|\le9\cdot2^{1/4}\,\Omega$, and, with $\varsigma^2$ the infimum in \eqref{eq:global-localization} and $\nrm{u_{1/2}}_2^2=\frac2{15}$, $D_c(m)\le\varsigma+|\sqrt{E_{\mathrm{SN}}(m)}-\sqrt{2/15}|$, so $D_c(m)^2\le2\varsigma^2+2|E_{\mathrm{SN}}(m)-\frac2{15}|$ and $E(m)-\frac2{15}\ge c_1\varsigma^2-|E_{\mathrm{SN}}(m)-\frac2{15}|\ge\frac{c_1}2D_c(m)^2-25\,\Omega$. If $\Omega>\frac1{180}$, then $D_c(m)^2\le2E(m)+\frac4{15}$ and $\frac{25}{180}>\frac2{15}(1+c_1)$ give $\frac{c_1}2D_c(m)^2-25\,\Omega<E(m)-\frac2{15}$.

\emph{Calibration.} The first variation $\frac32\sqrt{m_\alpha}$ of $E$ at $m_\alpha$, expanded in the $e_n^2$, is that of a function of the spectrum.

\begin{proposition}[Calibration]\label{prop:calibration}
There are $r_G>0$ and $C$ such that the following holds for real $s$ with $|s|<r_G$ and every $m\ge0$ in $L^{3/2}(\R)$.
\begin{enumerate}[(a)]
\item Let $\eta_n$, $n\ge1$, be real numbers with $|\eta_n|\le C_\eta\sqrt{\mu_n}$ and $\frac32\sqrt{m_\alpha}=\sum_n(18\mu_n+\eta_n)e_n^2$ on $\R$, and put $\mathcal C(m)=9\tr A_m^2+\sum_n\eta_n\mu_n(m)$. Then all series below converge absolutely,
\begin{equation}\label{eq:unified-calibration-gap}
 E(m)-E(m_\alpha)\ge\tfrac12D(m)^2-9\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}^2+\mathcal C(m)-\mathcal C(m_\alpha)-\sum_n\eta_n\Delta_n(m).
\end{equation}
\item The series $\sum_n\sqrt{\mu_n}\,\Delta_n(m)$ converges absolutely, and $0\le\sum_n\sqrt{\mu_n}\,\Delta_n(m)\le CD(m)^2$.
\end{enumerate}
\end{proposition}
\prooflink{prop:calibration}

\emph{The critical coefficient.} \Cref{app:key} writes $\eta_n$ as the integral over $(0,\frac12)$ of an odd source against $\upsilon_n$ times a companion solution at $\sigma_n$. The source vanishes at $\alpha=\frac12$; for $\alpha\ne\frac12$ its singular part is $6(g_\alpha'(0)^2-1)t^{-1}=-24\gamma(\gamma-1)(2\gamma-1)^{-2}t^{-1}$, as the Green diagonal leaves the end with slope $g_\alpha'(0)=(2\gamma-1)^{-1}$, $\gamma>1/2$ (\cref{app:key}) instead of the Dirichlet slope $1$, and it yields the coefficient $\lambda_s\sqrt{\mu_n}$ of \cref{prop:key} below, of order $s/n$, the factor $\pi$ coming from $\int_0^\infty J_\nu Y_\nu\dd x=-\frac12$ (\cref{lem:companion}(a)). It is not summable termwise against $|\Delta_n(m)|\le CD(m)^2(1+\log n)^2$ (\cref{prop:diag-reg} below), so \cref{prop:calibration}(b) bounds its sum as a whole, and the remainder $\eta_n-\lambda_s\sqrt{\mu_n}$ is paired termwise.

\begin{proposition}[Key estimate]\label{prop:key}
There are $r_K>0$ and $C$ such that for real $s$, $|s|<r_K$:
\begin{enumerate}[(i)]
\item there are real $a_{s,n}$, $n\ge1$, with, for the eigenfunctions $\upsilon_n$ of \cref{sec:contpersym},
\begin{equation}\label{eq:recon-gradient}
 6g_\alpha(t)^2=\sum_{n\ge1}a_{s,n}\upsilon_n(t)^2\quad\text{uniformly on }[0,1];
\end{equation}
\item for $\eta_n:=a_{s,n}/\mu_n-18\mu_n$ and the critical coefficient
\[
 \lambda_s=\frac{6\pi\gamma(\gamma-1)}{(2\gamma-1)^2}=\frac{3\pi}2\,\frac{s(2+s)}{(1+s)^2},
\]
\begin{equation}\label{eq:key-split}
 \sum_{n\ge1}n^2\bigl(\eta_n-\lambda_s\sqrt{\mu_n}\bigr)^2\le Cs^2;
\end{equation}
\item for all $n\ge1$,
\begin{equation}\label{eq:key-value}
 |\eta_n|\le C|s|\sqrt{\mu_n}.
\end{equation}
\end{enumerate}
\end{proposition}
\prooflink{prop:key}

The coefficient $\lambda_s$ has the sign of $s$, and $|\lambda_s|\le12|s|$ for $|s|\le\frac18$. In the Green coordinate, $\sqrt{m_\alpha}=2g_\alpha$ and $e_n^2=\mu_n\upsilon_n^2/(2g_\alpha)$ (\cref{prop:green-coordinate}), so \eqref{eq:recon-gradient} is the expansion $\frac32\sqrt{m_\alpha}=\sum_n(a_{s,n}/\mu_n)e_n^2$ of \cref{prop:calibration}(a) on all of $\R$ (\cref{lem:canonical-metric}: $x_\alpha$ maps $(0,1)$ onto $\R$). In function form, (ii) splits $6g_\alpha^2$ into $18$ and $\lambda_s$ times the kernel diagonals of $H_\alpha^{-2}$ and $H_\alpha^{-3/2}$ and a remainder (\cref{cor:key-identity}).

\begin{proposition}[Diagonal regularity]\label{prop:diag-reg}
There are $r_D>0$ and $C$ such that for real $s$ with $|s|<r_D$ and every $m\ge0$ in $L^{3/2}(\R)$,
\[
 |\Delta_n(m)|\le CD(m)^2(1+\log n)^2\qquad\text{for all }n\ge1.
\]
\end{proposition}
\prooflink{prop:diag-reg}

\begin{lemma}[Homogeneous gap]\label{lem:homogeneous-gap}
The operator $Ty=3\sech\cdot(e^{-2|\cdot|}*(y\sech))$ on $L^2(\R)$ is compact and self-adjoint, and its nonzero eigenvalues are $12/[(j+2)(j+3)]$, $j\ge0$, all simple. Moreover $Tu_{1/2}=2u_{1/2}$, $Tu_{1/2}'=u_{1/2}'$, and, with $a_{1/2}=\frac43u_{1/2}^{1/3}$, for real $y\in L^2(\R)$
\begin{equation}\label{eq:homogeneous-gap}
 \langle Ty,y\rangle\le\tfrac35\nrm y_2^2
 \quad(y\perp u_{1/2},u_{1/2}'),\qquad
 9\nrm{A_{a_{1/2}y}}_{\mathfrak S_2}^2=\tfrac23\langle Ty,y\rangle.
\end{equation}
\end{lemma}
\prooflink{lem:homogeneous-gap}

\emph{Reduction of \cref{thm:unified-stability} to the links.} Let $|s|<r_0=\min(r_G,r_K,r_D)$, let $\eta_n$ and $\lambda_s$ be those of \cref{prop:key}, and let $m\ge0$ belong to $L^{3/2}(\R)$, with $D=D(m)$. By the expansion $\frac32\sqrt{m_\alpha}=\sum_n(a_{s,n}/\mu_n)e_n^2$ and \eqref{eq:key-value}, \cref{prop:calibration}(a) applies with $C_\eta=C|s|$, and $\sqrt b\,|a-b|\le|a^{3/2}-b^{3/2}|$ for $a,b\ge0$ gives $|\mathcal C(m)-\mathcal C(m_\alpha)|\le C\Omega_s(\mu(m),\mu(m_\alpha))$. In $\sum_n\eta_n\Delta_n(m)=\lambda_s\sum_n\sqrt{\mu_n}\,\Delta_n(m)+\sum_n(\eta_n-\lambda_s\sqrt{\mu_n})\Delta_n(m)$ the first part is at most $|\lambda_s|CD^2\le C|s|D^2$ by \cref{prop:calibration}(b), and the second, by the Cauchy--Schwarz inequality, \cref{prop:diag-reg} and \eqref{eq:key-split}, at most $CD^2(\sum_nn^2(\eta_n-\lambda_s\sqrt{\mu_n})^2)^{1/2}{(\sum_n(1+\log n)^4n^{-2})^{1/2}}\le C|s|D^2$. Hence \eqref{eq:unified-calibration-gap} becomes
\begin{equation}\label{eq:unified-local-start}
 E(m)-E(m_\alpha)\ge\tfrac12D(m)^2-9\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}^2-C|s|D(m)^2-C\Omega_s(\mu(m),\mu(m_\alpha)).
\end{equation}
\Cref{sec:unified-finite} concludes with \cref{lem:homogeneous-gap} near the translation orbit of $m_\alpha$, where the gap is $\frac12-\frac23\cdot\frac35=\frac1{10}$, and \cref{lem:global-localization} away from it.

\begin{theorem}[Finite optimality]\label{cor:unified-finite}
Let $\epsilon_0$ be as in \cref{thm:unified-stability} and $|\alpha-1/2|<\epsilon_0$.
\begin{enumerate}[(a)]
\item If polynomials $p_n$ as in \cref{ss:packing} satisfy $r_n\to\Lambda^{(\alpha)}$ in $\ell^1$, then
\[
 \liminf_{n\to\infty}\inf_{J\in\cJ(p_n)}n^{-3}\Energy(J)\ge c_*(\alpha).
\]
\item For every $\beta>-1$,
\begin{equation}\label{eq:unified-finite-limit}
 \lim_{n\to\infty}\inf_{J\in\cJ(P_n^{(\alpha,\beta)})}n^{-3}\Energy(J)=c_*(\alpha)
 =\lim_{n\to\infty}n^{-3}\Energy(J_n^*).
\end{equation}
\end{enumerate}
\end{theorem}
\prooflink{cor:unified-finite}

\appendix
\begingroup\setlength{\emergencystretch}{2em}
\section{Uniform edge estimates}\label{app:edge}

Write $\zeta_{n,k}=\cos\vartheta_{n,k}$, ${c_{0a}=1/4-a^2}$ and
\begin{equation}
 \begin{gathered}
 \gamma_a=\tfrac a2+\tfrac34\ \ (a=\alpha,\beta),\quad
 \bar\gamma=\tfrac12(\gamma_\alpha+\gamma_\beta),\quad
 N=n-1+2\bar\gamma,\quad h=\pi/N,\\
 \mathsf c_n=1-\frac{c_{0\alpha}+c_{0\beta}}{4N^2},\qquad
 \mathsf d_n=\frac{c_{0\beta}-c_{0\alpha}}{4N^2},
 \end{gathered}
\end{equation}
$x_k=(k-1+\gamma_\alpha)h$ and $\zeta_{n,k}^0=\mathsf c_n\cos x_k+\mathsf d_n$. With $\bar n$ and $\hat d_k$ of \cref{sec:finite-square}, let $m_{k\ell}=\min(k+\ell,2n+2-k-\ell)$. By~\cite[(4.1.3)]{Sz}, $\zeta_{n,n+1-k}(\alpha,\beta)=-\zeta_{n,k}(\beta,\alpha)$, and, as $x_{n+1-k}(\alpha,\beta)=\pi-x_k(\beta,\alpha)$, $\zeta_{n,n+1-k}^0(\alpha,\beta)=-\zeta_{n,k}^0(\beta,\alpha)$.

\begin{proposition}[Uniform zero asymptotics]\label{prop:zeros}
For $\alpha,\beta>-1$ there are $C,c>0$ and $n_0$, depending only on $\alpha$ and $\beta$, such that for $n\ge n_0$:
\begin{enumerate}[(a)]
\item for $k\le \bar n$,
\[
 \biggl|\vartheta_{n,k}-x_k-\frac{c_{0\alpha}\cot(x_k/2)-c_{0\beta}\tan(x_k/2)}{4N^2}\biggr|
 \le C\biggl(\frac1{Nk^3}+\frac1{N^3k}\biggr);
\]
\item $|\zeta_{n,k}-\zeta_{n,k}^0|\le C(N^{-2}\hat d_k^{-2}+N^{-4}\hat d_k)$;
\item $c\hat d_k/N\le\min(\vartheta_{n,k},\pi-\vartheta_{n,k})\le C\hat d_k/N$ and $\vartheta_{n,k+1}-\vartheta_{n,k}\ge c/N$; for $k\ne\ell$, both $|\zeta_{n,k}-\zeta_{n,\ell}|$ and $|\zeta_{n,k}^0-\zeta_{n,\ell}^0|$ are at least $c{|k-\ell|}m_{k\ell}/N^2$;
\item if $\vartheta\in[0,\pi]$ and $\mathsf c_n\cos\vartheta+\mathsf d_n$ lies between $\zeta_{n,k}^0$ and $\zeta_{n,k}$, then $c\hat d_k/n\le\sin\vartheta\le C\hat d_k/n$.
\end{enumerate}
\end{proposition}
\begin{proof}
We take $k\le\bar n$; reflection treats the other edge.

\emph{The comparison equation.} By~\cite[(4.24.2)]{Sz}, $u=\sin^{\alpha+1/2}\frac\vartheta2\cos^{\beta+1/2}\frac\vartheta2\,P_n^{(\alpha,\beta)}(\cos\vartheta)$ solves $u''+(N^2+c_{0\alpha}\vartheta^{-2}+r)u=0$ on $(0,\pi)$, where $r=\mathcal R'$ and $\mathcal R(\vartheta)=c_{0\alpha}{(\vartheta^{-1}-\tfrac12\cot\frac\vartheta2)}+\tfrac12c_{0\beta}\tan\frac\vartheta2$ is odd and analytic on $(-\pi,\pi)$; by~\cite[(4.1.1)]{Sz}, $u=\vartheta^{\alpha+1/2}g(\vartheta)$ with $g$ even and analytic near zero and $g(0)>0$. Let $\Phi(\vartheta)=N\vartheta+\mathcal R(\vartheta)/(2N)$, the comparison function of~\cite[(2.5)--(2.6)]{BG88}; for large $n$, $N/2\le\Phi'\le3N/2$ and $N\vartheta/2\le\Phi(\vartheta)\le3N\vartheta/2$ on $[0,3\pi/4]$. By Bessel's equation~\cite[(10.2.1)]{DLMF} and~\cite[(2.3)--(2.4)]{BG88}, $v=(\Phi/\Phi')^{1/2}J_\alpha(\Phi)$ solves $v''+(\Phi'^2{(1+c_{0\alpha}\Phi^{-2})}+\frac12\{\Phi,\vartheta\})v=0$ with the Schwarzian $\{\Phi,\vartheta\}=\Phi'''/\Phi'-\frac32(\Phi''/\Phi')^2$, that is, as $\Phi'^2=N^2+r+r^2/(4N^2)$,
\[
 v''+(N^2+c_{0\alpha}\vartheta^{-2}+r+\Sigma)v=0,\qquad
 \Sigma=\frac{r^2}{4N^2}+c_{0\alpha}\Bigl(\frac{\Phi'^2}{\Phi^2}-\frac1{\vartheta^2}\Bigr)+\frac12\{\Phi,\vartheta\}.
\]
As $\mathcal R''$ is odd, $\Phi-\vartheta\Phi'=-(2N)^{-1}\int_0^\vartheta s\mathcal R''(s)\dd s=O(\vartheta^3/N)$; with $\Phi''=r'/(2N)$, $\Phi'''=r''/(2N)$, $\Phi\asymp N\vartheta$ and $\Phi'\asymp N$, each term of $\Sigma$ is $O(N^{-2})$:
\begin{equation}\label{eq:zeros-resid}
 |\Sigma(\vartheta)|\le CN^{-2}\qquad(0<\vartheta\le3\pi/4).
\end{equation}

\emph{Bessel functions.} For $\alpha\ge0$ let $\varrho_\alpha>0$ and $\theta_\alpha$, $\theta_\alpha(0+)=-\pi/2$, be the modulus and phase of~\cite[(10.18.1), (10.18.3)]{DLMF}, so that $J_\alpha=\varrho_\alpha\cos\theta_\alpha$ and $Y_\alpha=\varrho_\alpha\sin\theta_\alpha$~\cite[(10.18.4)]{DLMF}; for $\alpha<0$, $\varrho_\alpha=\varrho_{-\alpha}$ and $\theta_\alpha=\theta_{-\alpha}-\alpha\pi$ give the same representation by~\cite[(10.4.3), (10.4.6)]{DLMF}. As $\varrho_\alpha^2\theta_\alpha'=2/(\pi x)$~\cite[(10.18.8)]{DLMF}, $\theta_\alpha$ increases from $\theta_\alpha(0+)\in[-\pi/2,\pi/2)$, so $\theta_\alpha(j_{\alpha,k})=(k-\frac12)\pi$. The expansions~\cite[(10.18.17)--(10.18.18)]{DLMF} for the order $|\alpha|$, where $(\mu-1)/(8x)=-c_{0\alpha}/(2x)$ for $\mu=4\alpha^2$, give $\theta_\alpha'\to1$ and, with continuity,
\begin{equation}\label{eq:zeros-theta}
 \theta_\alpha'(x)\le C,\qquad
 \Bigl|\theta_\alpha(x)-x+\Bigl(\frac\alpha2+\frac14\Bigr)\pi+\frac{c_{0\alpha}}{2x}\Bigr|\le\frac{C}{x^3}\qquad(x\ge j_{\alpha,1}).
\end{equation}
At $x=j_{\alpha,k}$, as $(k-\frac12+\frac\alpha2+\frac14)\pi=Nx_k\ge k\pi/4$, this gives $j_{\alpha,k}=Nx_k+c_{0\alpha}/(2j_{\alpha,k})+O(j_{\alpha,k}^{-3})$ with bounded last two terms, so $j_{\alpha,k}\asymp k$ and McMahon's expansion $j_{\alpha,k}=Nx_k+c_{0\alpha}/(2Nx_k)+O(k^{-3})$ holds for every $\alpha>-1$; \cite[(10.21.19)]{DLMF} states it for $\alpha\ge0$. As $\theta_\alpha(j_{\alpha,k+1})-\theta_\alpha(j_{\alpha,k})=\pi$, \eqref{eq:zeros-theta} gives $j_{\alpha,k+1}-j_{\alpha,k}\ge\pi/C$.

\emph{Two-sided comparison.} For $\nu\in[N-1,N+1]$ let $\Phi_\nu=\nu\vartheta+\mathcal R(\vartheta)/(2\nu)$, so that $\Phi_N=\Phi$, and $v_\nu=(\Phi_\nu/\Phi_\nu')^{1/2}J_\alpha(\Phi_\nu)$. With $\nu$ in place of $N$, the computation above gives $v_\nu''+(\nu^2+c_{0\alpha}\vartheta^{-2}+r+\Sigma_\nu)v_\nu=0$; as the terms of $\Sigma_\nu$ depend on $\nu$ only through the factors $\nu^{-1}$, $\nu^{-2}$ and through $\Phi_\nu\asymp\nu\vartheta$, $\Phi_\nu'\asymp\nu$, the bound \eqref{eq:zeros-resid} holds for $\Sigma_\nu$ in the form $|\Sigma_\nu|\le C_0N^{-2}$ on $(0,3\pi/4]$, with one constant $C_0>0$ depending only on $\alpha,\beta$, for all such $\nu$ and large $n$. Put $N_\pm=(N^2\pm2C_0N^{-2})^{1/2}\in[N-1,N+1]$, $v_\pm=v_{N_\pm}$, $Q=N^2+c_{0\alpha}\vartheta^{-2}+r$ and $Q_\pm=Q\pm2C_0N^{-2}+\Sigma_{N_\pm}$; then $v_\pm''+Q_\pm v_\pm=0$ and $Q_-<Q<Q_+$ on $(0,3\pi/4]$. This is the comparison of~\cite[Section~2]{Gat87} with $N$ replaced by $N_\pm$, which makes $Q_\pm-Q$ sign-definite for all $\alpha,\beta>-1$. Solutions of $f_i''+q_if_i=0$ ($i=1,2$) satisfy $(f_1'f_2-f_1f_2')'=(q_2-q_1)f_1f_2$. As $\Phi_\nu$ is odd and analytic and $x^{-\alpha}J_\alpha(x)$ is even and entire~\cite[(10.2.2)]{DLMF}, $v_\pm=\vartheta^{\alpha+1/2}g_\pm$ with $g_\pm$ even and analytic near zero and $g_\pm(0)>0$, like $u$. Since $\alpha>-1$, $u'v_\pm-uv_\pm'=\vartheta^{2\alpha+1}(g'g_\pm-gg_\pm')=O(\vartheta^{2\alpha+2})$ tends to $0$ as $\vartheta\downarrow0$, and $(Q_\pm-Q)uv_\pm=O(\vartheta^{2\alpha+1})$ is integrable at $0$. Let $(f_1,q_1,f_2,q_2)$ be $(u,Q,v_+,Q_+)$ or $(v_-,Q_-,u,Q)$, and let $a<b\le3\pi/4$ be consecutive zeros of $f_1$, or $a=0$ and $b$ the first zero. Then $f_2$ has a zero in $(a,b)$: otherwise, with signs such that $f_1,f_2>0$ on $(a,b)$, the identity gives $0<\int_a^b(q_2-q_1)f_1f_2=f_1'(b)f_2(b)-f_1'(a)f_2(a)\le0$, with $0$ for the last term if $a=0$. So $f_2$ has at least $k$ zeros in $(0,b)$ if $b\le3\pi/4$ is the $k$th zero of $f_1$. As $\Phi_{N_\pm}$ increases from $\Phi_{N_\pm}(0)=0$, the zeros of $v_\pm$ in $(0,3\pi/4]$ are the points $\Phi_{N_\pm}^{-1}(j_{\alpha,m})$, and $\Phi_{N_-}(3\pi/4)\ge3\pi N/4-C>j_{\alpha,\bar n+1}$ by McMahon's expansion. For $k\le\bar n+1$, the pair $(v_-,u)$ with $b=\Phi_{N_-}^{-1}(j_{\alpha,k})$ and then the pair $(u,v_+)$ with $b=\vartheta_{n,k}$ give
\[
 \Phi_{N_+}^{-1}(j_{\alpha,k})<\vartheta_{n,k}<\Phi_{N_-}^{-1}(j_{\alpha,k})<\frac{3\pi}4.
\]
As $N_\pm-N=O(N^{-3})$ and $\mathcal R(\vartheta)=O(\vartheta)$, $|\Phi_{N_\pm}-\Phi|\le C\vartheta N^{-3}$ on $[0,3\pi/4]$; as $\Phi_\nu\ge\nu\vartheta/2$ on $[0,3\pi/4]$ like $\Phi$, both ends of the bracket are at most $2j_{\alpha,k}/(N-1)\le Ck/N$, and this gives $\vartheta_{n,k}\le Ck/N$ and $|\Phi(\vartheta_{n,k})-j_{\alpha,k}|\le Ck/N^4$.

\emph{Proof of {\upshape(a)}.} Let $k\le\bar n+1$ and $y_k=\Phi(\vartheta_{n,k})$. By McMahon's expansion and $|y_k-j_{\alpha,k}|\le Ck/N^4$, $y_k=Nx_k+c_{0\alpha}/(2Nx_k)+O(k^{-3}+kN^{-4})$, so $y_k\asymp k$. Dividing $y_k=N\vartheta_{n,k}+\mathcal R(\vartheta_{n,k})/(2N)$ by $N$, $\vartheta_{n,k}=x_k+{(c_{0\alpha}x_k^{-1}-\mathcal R(\vartheta_{n,k}))}/(2N^2)+O(1/(Nk^3)+k/N^5)$. This gives first $|\vartheta_{n,k}-x_k|\le C/(Nk)$, as $k\le N$, and then $|\mathcal R(\vartheta_{n,k})-\mathcal R(x_k)|\le\sup_{[0,3\pi/4]}|r|\,|\vartheta_{n,k}-x_k|\le C/(Nk)$. Since $k/N^5\le1/(N^3k)$ and $c_{0\alpha}x^{-1}-\mathcal R(x)=\frac12c_{0\alpha}\cot\frac x2-\frac12c_{0\beta}\tan\frac x2$, (a) follows.

\emph{Proof of {\upshape(b)}.} Put $L_k=(c_{0\alpha}\cot\frac{x_k}2-c_{0\beta}\tan\frac{x_k}2)/(4N^2)$. By $\sin x\cot\frac x2=1+\cos x$ and $\sin x\tan\frac x2=1-\cos x$, $L_k\sin x_k=\cos x_k-\zeta_{n,k}^0$, so Taylor's formula, (a), $\sin x_k\le Ck/N$ and $|\vartheta_{n,k}-x_k|\le C/(Nk)$ give $|\zeta_{n,k}-\zeta_{n,k}^0|\le|\vartheta_{n,k}-x_k-L_k|\sin x_k+(\vartheta_{n,k}-x_k)^2/2\le C(N^{-2}k^{-2}+N^{-4})$.

\emph{Proof of {\upshape(c)}.} By the proof of (a), $ck/N\le2y_k/(3N)\le\vartheta_{n,k}\le2y_k/N\le Ck/N$, and $\pi-\vartheta_{n,k}\ge\pi/4$. As $j_{\alpha,k+1}-j_{\alpha,k}\ge\pi/C$ and $|y_\ell-j_{\alpha,\ell}|\le C/N^3$ for $\ell\le\bar n+1$, $y_{k+1}-y_k\ge c$ and $\vartheta_{n,k+1}-\vartheta_{n,k}\ge c/N$ by $\Phi'\le3N/2$. Reflection, which turns $(k,k+1)$ into the pair $(n-k,n+1-k)$ of $(\beta,\alpha)$, gives both claims for $k>\bar n$. Hence $\vartheta_{n,j}\ge cj/N$ and $\pi-\vartheta_{n,j}\ge c(n+1-j)/N$ for all $j$, and for $k<\ell$ the factors of $\zeta_{n,k}-\zeta_{n,\ell}=2\sin\frac{\vartheta_{n,k}+\vartheta_{n,\ell}}2\sin\frac{\vartheta_{n,\ell}-\vartheta_{n,k}}2$ are at least $cm_{k\ell}/N$ and $c(\ell-k)/N$, as $\sin y\ge\frac2\pi\min(y,\pi-y)$ on $[0,\pi]$. For $\zeta_{n,k}^0$ the same holds, as $\mathsf c_n\ge1/2$, $x_{j+1}-x_j=h$, $x_j\ge jh/4$ and $\pi-x_j\ge(n+1-j)h/4$ by $\gamma_\alpha,\gamma_\beta>1/4$.

\emph{Proof of {\upshape(d)}.} As $1-\mathsf c_n-\mathsf d_n=c_{0\alpha}/(2N^2)$, the affine function $X(x)=2N^2(1-x)-c_{0\alpha}$ satisfies $X(\mathsf c_n\cos\vartheta+\mathsf d_n)=4N^2\mathsf c_n\sin^2(\vartheta/2)$, and for $x=\mathsf c_n\cos\vartheta+\mathsf d_n$ it lies between $X(\zeta_{n,k}^0)=4N^2\mathsf c_n\sin^2(x_k/2)\asymp k^2$ and $X(\zeta_{n,k})=Y_k-c_{0\alpha}$, $Y_k=4N^2\sin^2(\vartheta_{n,k}/2)$. By (c), $ck^2\le Y_k\le Ck^2$; as $Y_k$ increases in $k$, $4\sin^2(\vartheta/2)\ge\vartheta^2(1-\vartheta^2/12)$ and $N\vartheta_{n,1}=y_1-\mathcal R(\vartheta_{n,1})/(2N)=j_{\alpha,1}+O(N^{-2})$, $Y_k\ge j_{\alpha,1}^2-o(1)$. By~\eqref{eq:edgedata}, $2/\sigma_1<M$, so $j_{\alpha,1}^2>4(\alpha+1)>c_{0\alpha}$, as $4(\alpha+1)-c_{0\alpha}=(\alpha+2)^2-\frac14$; hence $Y_k-c_{0\alpha}\ge cY_k$. So $\sin(\vartheta/2)\asymp k/N$. As $x_k\le x_{\bar n}\le\pi/2+C/N$ and $|\vartheta_{n,k}-x_k|\le C/N$, $x\ge-C/N$, so $\vartheta\le\pi/2+C/N$ and $\sin\vartheta\asymp\sin(\vartheta/2)\asymp k/n$, which is (d).
\end{proof}

For $|\alpha|,|\beta|\le1/2$ the second-order term of (a) is known on compact subintervals of $(0,\pi)$ from the expansion of Gatteschi and Pittaluga recalled in~\cite[Theorem~1.3]{Gat87} and up to the edge for $k\le cn$, $c<1$, with remainder $j_{\alpha,k}O(N^{-5})$~\cite[Theorem~1.1 and Remark, p.~220]{BG88}; the bounds of~\cite[Theorems~5.1 and~5.2]{BG88}, built on $\Phi$ and two-sided bounds on $\Sigma$~\cite[Theorem~2.1]{BG88}, give (a) there with McMahon's expansion, with sharper constants in~\cite[Theorem~4.2]{Gat94}. For $\alpha\ge0$, $\beta>-1$, Ma, Zhu and Li expand the zeros in $(0,\pi/2]$ about $j_{\alpha,k}/N$ to order $N^{-4}$, with remainder $|\delta_s|\le\delta^*/N^6$, $N\ge N_0$~\cite[Theorem~2]{MZL03}, which with McMahon's expansion gives (a) at the edge $x=1$, and by reflection at both edges for $\alpha,\beta\ge0$. Baratella and Gatteschi state for $\alpha>-1$, without proof, an expansion of $P_n^{(\alpha,\beta)}(\cos\vartheta)$~\cite[(1.1)--(1.3)]{BG88}; for $\alpha>-1$ and real $\beta$, an expansion in $J_\alpha(N\vartheta)$ and $J_{\alpha+1}(N\vartheta)$, uniform on $[0,\pi/2]$ with remainder $O(N^{-p})(|J_\alpha(N\vartheta)|+|J_{\alpha+1}(N\vartheta)|)$ and coefficients given by contour integrals, is proved in~\cite[Theorem~5.1 and Lemma~4.1]{WZ03}. For $\alpha,\beta>-1/2$, Frenzen and Wong~\cite[Corollary~2]{FW85}, assuming $\alpha>-1/2$, $\alpha+\beta\ge-1$ and $k\le cn$ with $c<1$, give (a) at both edges with the additional term $k^2/N^5$ from their remainder $t^2O(N^{-3})$, $t=j_{\alpha,k}/N$; for $\beta=-1/2<\alpha$ the identity $\vartheta_{n,k}(\alpha,-\frac12)=2\vartheta_{2n,k}(\alpha,\alpha)$, $k\le n$~\cite[(4.1.5)]{Sz}, reduces (a) to this case up to the middle zero, as $(2n;\alpha,\alpha)$ has $2N$, $x_k/2$ in place of $N$, $x_k$ and $\cot\frac x4-\tan\frac x4=2\cot\frac x2$ (reflection treats $\alpha=-1/2<\beta$, and $\vartheta_{n,k}=x_k$ if $\alpha=\beta=-1/2$). Expansions of the nodes without error bounds, in the interior and near the edges, are derived in~\cite[Sections~2.2.2 and~3.2]{GST19}, and the computation of Gauss--Jacobi nodes in~\cite[Section~3.3, (3.19)--(3.21)]{HT13} starts Newton's method from approximations of type (a), with error terms for restricted $\alpha,\beta$.

\section{Reconstruction and the finite limit}

Throughout this appendix $\gamma=\gamma_\alpha$, $c_0=c_{0\alpha}$, $\omega^2=z-c_0$ and $\varpi_k=\pi(k-1+\gamma)$, so that $\tau_k=\varpi_k^2+c_0$. Constants $C,c>0$ depend only on $\alpha$, $\beta$ and the parameters named with them; in statements for large $n$, $k$ or $m$, finitely many values only enlarge $C$. Reflection, which exchanges $\alpha$ and $\beta$, covers the second half of the vertices.

\subsection{Reference waves and norms}\label{app:reference}

Define
\begin{equation}\label{eq:f}
 f(t,z)=\frac{\Gamma(2\gamma)(\sin\pi t/\pi)^{1-\gamma}}{\Gamma(\gamma)^2}
 \int_0^t\biggl(\frac{\sin\pi t'\sin\pi(t-t')}{\pi^2}\biggr)^{\gamma-1}
 \cos((t-2t')\omega)\dd t'.
\end{equation}
\begin{lemma}[Reference data]\label{lem:f}
For real $\gamma>1/4$ this function is continuous on $[0,1/2]$ and entire in $\omega^2$; it solves the reference equation $-f''+q_\alpha f=zf$, and near $t=0$, $t^{-\gamma}f(t,z)$ is a holomorphic function of $(t^2,z)$ with value $1$ at $t=0$. The reference eigenfunctions form a complete orthogonal system on $(0,1)$, with
\begin{equation}\label{eq:reference-norm}
 \begin{gathered}
 f(t,\tau_k)=\pi^{-\gamma}\sin^\gamma(\pi t)
       \frac{C_{k-1}^{(\gamma)}(\cos\pi t)}{C_{k-1}^{(\gamma)}(1)},\qquad
 A(\gamma)=\frac{2^{1-2\gamma}\Gamma(2\gamma)^2}{\pi^{2\gamma}\Gamma(\gamma)^2},\\
 \frac1{c_k^0}=\int_0^1 f(t,\tau_k)^2\dd t
 =A(\gamma)\frac{\Gamma(k)}{(k-1+\gamma)\Gamma(k-1+2\gamma)},
 \end{gathered}
\end{equation}
and $c_k^0\sim A(\gamma)^{-1}k^{2\gamma}$. For $t\le1/2$, $|\Im\omega|\le b$ and, in the second inequality, $|\omega|\ge1$,
\begin{equation}\label{eq:reference-bounds}
 |f(t,z)|\le C_b\min(t^\gamma,|\omega|^{-\gamma}),\qquad
 |\partial_zf(t,z)|\le C_bt|\omega|^{-1}\min(t^\gamma,|\omega|^{-\gamma}).
\end{equation}
Moreover $|f(t,z)|\le f(t,c_0)e^{t|\Im\omega|}$ and $0\le f(t,c_0)\le Ct^\gamma$.
\end{lemma}
\begin{proof}
Mehler--Dirichlet~\cite[(14.12.1)]{DLMF}, with order $1/2-\gamma$, degree $\lambda-1/2$, $\lambda=\omega/\pi$, angle $\pi t$ and integration variable $\pi(t-2t')$, writes \eqref{eq:f} as $\Gamma(2\gamma)\Gamma(\gamma)^{-1}(2\pi)^{1/2-\gamma}(\sin\pi t)^{1/2}$ times the Ferrers function of the first kind of this order and degree at $\cos\pi t$. Its hypergeometric form~\cite[(14.3.1)]{DLMF}, Euler's transformation~\cite[(15.8.1)]{DLMF} and the duplication formula~\cite[(5.5.5)]{DLMF} give $f(t,z)=\pi^{-\gamma}\sin^\gamma(\pi t)\,{}_2F_1(\gamma+\lambda,\gamma-\lambda;\gamma+1/2;\sin^2(\pi t/2))$, and the hypergeometric equation gives the reference equation. At $z=\tau_k$, $\lambda=k-1+\gamma$, and~\cite[(4.7.3), (4.7.6)]{Sz} give the first formula of \eqref{eq:reference-norm}; Gegenbauer orthogonality and its norm formula~\cite[Tables~18.3.1 and~18.6.1]{DLMF} give the second; completeness follows by density of polynomials, and the gamma quotient gives $c_k^0\sim A(\gamma)^{-1}k^{2\gamma}$.

With $t'=tv$, $\operatorname{sinc}z=\sin z/z$ and $w_t=[\operatorname{sinc}(\pi tv)\operatorname{sinc}(\pi t(1-v))]^{\gamma-1}$,
\begin{equation}\label{eq:app-fresc}
 f(t,z)=\frac{\Gamma(2\gamma)t^\gamma\operatorname{sinc}(\pi t)^{1-\gamma}}{\Gamma(\gamma)^2}
 \int_0^1[v(1-v)]^{\gamma-1}w_t(v)
              \cos(t\omega(1-2v))\dd v.
\end{equation}
The base of $w_t$ lies in $[4/\pi^2,1]$, so $w_t$ is smooth with bounds uniform in $t\le1/2$; this gives holomorphy in $\omega$, continuity up to $t=0$, and, as prefactor and integrand are even and analytic in $t$, the local form. Each endpoint piece of the integral is $\int_0^1v^{\gamma-1}g(v)e^{\pm2\rI t\omega v}\dd v$ with $g$ smooth and zero near one; splitting at $v=|t\omega|^{-1}$ and integrating the rest by parts $m>\gamma$ times gives $O(|t\omega|^{-\gamma})$ in a bounded imaginary strip. Differentiating in $\omega$ inserts a smooth factor of size $t$, and division by $2\omega$ gives \eqref{eq:reference-bounds}. The last two bounds follow from the positive integrand.
\end{proof}

\emph{Inverse-square ends.} Let $q$ be continuous on $(0,t_1]$, $\gamma>1/4$, and let $u$ solve $-u''+qu=0$ with $u=t^\gamma(1+O(t))$ as $t\downarrow0$. Then $u$ has no zero on some $(0,t_1']$, and $v=u\int_t^{t_1'}u^{-2}$ for $\gamma\ge\frac12$, $v=u\int_0^tu^{-2}$ for $\gamma<\frac12$, is a second solution with $|W(u,v)|=1$ and $v(t)=t^{1-\gamma}(1+o(1))/|2\gamma-1|$ if $\gamma\ne1/2$, $v(t)=t^{1/2}\log(1/t)(1+o(1))$ if $\gamma=1/2$. As $\gamma+2>\max(\gamma,1-\gamma)$, a solution that is $O(t^{\gamma+2})$ vanishes; all solutions lie in $L^2$ near zero if and only if $\gamma<3/2$; and $\int_0^{t_1'}u^{-2}\dd t=\infty$ if and only if $\gamma\ge1/2$. By \cref{lem:f} this applies to $u=f(\cdot,z)$: a solution $t^\gamma(1+O(t^2))$ of the reference equation is $f(\cdot,z)$, and the local form gives $W(f(\cdot,z),f(\cdot,z'))=O(t^{2\gamma+1})$.

At negative energy \eqref{eq:app-fresc} also gives $0<f(t,c_0-y^2)\le Ce^{ty}\min(t^\gamma,y^{-\gamma})$, and, retaining $t'\le1/y$ in \eqref{eq:f}, $f(t,c_0-y^2)\ge c_ae^{ty}y^{-\gamma}$ for $a\le t\le1/2$ and $y\ge y_a$. The Phragm\'en--Lindel\"of principle~\cite[Section~5.61]{Tit}, applied in the quadrants of the $\omega$-plane to $(1+t\omega)^\gamma e^{\rI t\omega}I_t(t\omega)$, where $I_t$ is the even entire integral in \eqref{eq:app-fresc}, with the decay on the real axis and the negative-energy bound on the imaginary axis, extends the upper bound to $|f(t,z)|\le Ce^{t|\Im\omega|}\min(t^\gamma,|\omega|^{-\gamma})$ for all complex $\omega$.

With $a_0=f(1/2,z)$, $b_0=f_t(1/2,z)$ and $\lambda=\omega/\pi$, Gauss's second summation and duplication~\cite[(15.4.28), (5.5.5)]{DLMF} give
\begin{equation}
 \begin{gathered}
 a_0=\frac{\pi^{1/2-\gamma}\Gamma(\gamma+1/2)}
 {\Gamma((\gamma+1-\lambda)/2)\Gamma((\gamma+1+\lambda)/2)},\quad
 b_0=\frac{2\pi^{3/2-\gamma}\Gamma(\gamma+1/2)}
 {\Gamma((\gamma-\lambda)/2)\Gamma((\gamma+\lambda)/2)},\\
 2a_0b_0=2\pi^2A(\gamma)\Delta_\tau(z),\qquad
 \Delta_\tau(z)=\frac1{\Gamma(\gamma-\lambda)\Gamma(\gamma+\lambda)}.
 \end{gathered}
\end{equation}
The zeros of $a_0$ are the even $\tau_k$ and those of $b_0$ the odd ones; at $z=c_0-y^2$, $a_0>0$ and $b_0/a_0=y+O(y^{-1})$. As $q_\alpha$ is symmetric about $1/2$, $W(f(1-\cdot,z),f(\cdot,z))=2a_0b_0$, and for $z\notin\{\tau_k\}$ the reference resolvent kernel is
\begin{equation}\label{eq:app-refgreen}
 G_z^0(t,t')=\frac{f(t\wedge t',z)f(1-(t\vee t'),z)}{2\pi^2A(\gamma)\Delta_\tau(z)}:
\end{equation}
applied to $f(\cdot,\tau_k)$, it returns $f(\cdot,\tau_k)/(\tau_k-z)$, as their difference solves the homogeneous equation with vanishing Wronskians against $f(\cdot,z)$ at $0$ and $f(1-\cdot,z)$ at $1$. By completeness, for $z<\tau_1$ this operator is positive with eigenvalues $(\tau_k-z)^{-1}$, and, $G_z^0$ being continuous on $[0,1]^2$, its Mercer expansion $\sum_kc_k^0f(t,\tau_k)f(t',\tau_k)/(\tau_k-z)$ converges uniformly~\cite[Section~98]{RSN}.

\subsection{Reconstruction and midpoint closure}\label{app:closure}

\begin{proposition}[Spectral reconstruction]\label{prop:reconstruction}
Let $\alpha>-1$ and $F$ be as in \cref{sec:contpersym}. The series for $F$ converges uniformly on $[0,1/2]^2$, and $I+\cF_t\ge\nu_*I$ on $L^2((0,t),\dd t')$, $0<t\le1/2$, for one $\nu_*>0$. The solution $K$ of \eqref{eq:GL} is continuous, and $\mathsf k(t)=K(t,t)$ is continuous on $[0,1/2]$ and continuously differentiable on $(0,1/2]$, with $\mathsf k(0)=\mathsf k(1/2)=0$. The transformed waves $u=t^\gamma(1+O(t))$ solve $-u''+(q_\alpha+2\mathsf k')u=zu$, with the Neumann condition at $1/2$ at odd $\sigma_k$ and the Dirichlet condition at even $\sigma_k$; reflected with sign $(-1)^{k-1}$, the waves $\sqrt{c_k}u(\cdot,\sigma_k)$ form a complete orthonormal basis of $L^2((0,1),\dd t)$, bounded uniformly in $k$ and $t$, whose spectral operator is the positive self-adjoint $H_\alpha$ of \cref{thm:A}, with uniformly convergent Green series on $[0,1]^2$. Both endpoints of $H_\alpha$ are in the limit-circle case for $\alpha<3/2$ and in the limit-point case for $\alpha\ge3/2$, where the two conditions of \cref{thm:A} hold on the whole maximal domain. The branch $t^\gamma$ is principal, and $H_\alpha$ is the Friedrichs extension of the minimal operator, for $\alpha\ge-1/2$; the branch is nonprincipal for $-1<\alpha<-1/2$.
\end{proposition}

In \cref{lem:recon-waves} the regular Gel'fand--Levitan theory of~\cite[Chapter~2, Section~3]{Mar86} applies except at the inverse-square end.

\begin{lemma}[Data]\label{lem:recon-data}
Let $\delta_k=\sigma_k-\tau_k$, $\rho_k=c_k/c_k^0$ and $\Delta_\sigma(z)=2^{-1/2}\pi^\alpha z^{-\alpha/2}J_\alpha(\sqrt z)$, with the entire function $z^{-\alpha/2}J_\alpha(\sqrt z)$ given by its power series.
\begin{enumerate}[(a)]
\item The product in \eqref{eq:norming-main} converges absolutely, $\rho_k=1+O(k^{-2})$, $c_k$ has the closed form of \cref{thm:A}. The identities below hold, with the quotient taken where $\Delta_\sigma(z)\ne0$.
\[
 \frac{\Delta_\tau(z)}{\Delta_\sigma(z)}=\prod_{\ell\ge1}\frac{\tau_\ell-z}{\sigma_\ell-z},\qquad
 c_k=\frac{(-1)^k}{2\pi^2A(\gamma)\Delta_\sigma'(\sigma_k)},\qquad
 c_k^0=\frac{(-1)^k}{2\pi^2A(\gamma)\Delta_\tau'(\tau_k)}.
\]
\item The summands $F_k$ of \eqref{eq:F} satisfy $\sup_{[0,1/2]^2}|F_k|\le Ck^{-2}$.
\item There is $\nu_*>0$ with $I+\cF_t\ge\nu_*I$ on $L^2((0,t),\dd t')$ for $0<t\le1/2$. The unique solution of \eqref{eq:GL} is $K(t,\cdot)=-(I+\cF_t)^{-1}F(t,\cdot)$; it is continuous on $\{0\le t'\le t\le1/2\}$ and depends continuously on $F$ in the uniform norm, and $\mathsf k(0)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Both spectra have gaps at least $c|\ell^2-k^2|$ and $\delta_k=O(k^{-2})$; splitting the sum at $k/2$ and $2k$ gives
\begin{equation}\label{eq:app-rhohyp}
 \sum_{\ell\ne k}\frac{k^{-2}+\ell^{-2}}{|\ell^2-k^2|}=O(k^{-2}),
\end{equation}
so the product converges absolutely, is positive, and $\rho_k=1+O(k^{-2})$. Hadamard's theorem~\cite[Lecture~4, Section~4.2, Theorem~1]{Lev} for these entire functions of order $1/2$ in $z$, whose zeros are the simple $\tau_\ell$ (poles of the gamma factors) and $\sigma_\ell$~\cite[Section~10.21(i)]{DLMF}, gives the product for $\Delta_\tau/\Delta_\sigma$ up to a constant, which is one: at $z=-y^2$ the logarithm of the product is $O(y^{-2})$ and both functions are asymptotic to $\pi^\alpha y^{-\alpha-1/2}e^y/(2\sqrt\pi)$. Differentiating at the zeros, with $J_\alpha'(j)=-J_{\alpha+1}(j)$, gives $\rho_k=\Delta_\tau'(\tau_k)/\Delta_\sigma'(\sigma_k)$, the two signed forms, and $c_k=1/(2\pi^2A(\gamma)|\Delta_\sigma'(\sigma_k)|)$, which is the closed form by $\Delta_\sigma'(\sigma_k)=-2^{-3/2}\pi^\alpha j_{\alpha,k}^{-\alpha-1}J_{\alpha+1}(j_{\alpha,k})$ and $2\gamma=\alpha+3/2$.

(b) With $f_\sigma=f(\cdot,\sigma_k)$ and $f_\tau=f(\cdot,\tau_k)$, $F_k=c_k^0[(\rho_k-1)f_\sigma\otimes f_\sigma+(f_\sigma-f_\tau)\otimes f_\sigma+f_\tau\otimes{(f_\sigma-f_\tau)}]$. For large $k$ both frequencies are real and at least $ck$, so \eqref{eq:reference-bounds} gives $|f_\sigma|+|f_\tau|\le Ck^{-\gamma}$ and $|f_\sigma-f_\tau|\le Ck^{-3-\gamma}$ on $[0,1/2]$; with $c_k^0\le Ck^{2\gamma}$, $|F_k|\le Ck^{-2}$.

(c) For $v\in L^2((0,t),\dd t')$, extended by zero, put $Y_v(z)=\int_0^tv(t')f(t',z)\dd t'$. Parseval in the reference basis writes the form of $I+\cF_t$ at $v$ as $\sum_kc_kY_v(\sigma_k)^2$. If it vanishes, the even entire function $\omega\mapsto Y_v(c_0+\omega^2)$, of growth at most $Ce^{t|\omega|}$, vanishes at $\pm(\sigma_k-c_0)^{1/2}$, whose counting function is at least $2r/\pi-C$; Jensen's formula~\cite[Lecture~2, Section~2.3]{Lev} would give $2R/\pi-O(\log R)\le tR+O(\log R)$, impossible for $t\le1/2$. So $Y_v\equiv0$ and $v=0$ by completeness. Hence $I+\cF_{1/2}$ is a nonnegative injective compact perturbation of the identity, so $I+\cF_{1/2}\ge\nu_*$, and so is every compression $I+\cF_t$, which gives $K$. Extended by zero, sections and right sides are continuous in $t$ in Hilbert--Schmidt and $L^2$ norm, and the equation upgrades $L^2$ continuity of $K(t,\cdot)$ to continuity on the closed triangle; the same argument gives continuous dependence on $F$ in the uniform norm. Finally $|\mathsf k(t)|\le|F(t,t)|+\nrm K_\infty\int_0^t|F(r,t)|\dd r\to0$, as $F(0,0)=0$.
\end{proof}

\begin{lemma}[Transformed waves]\label{lem:recon-waves}
The function $\mathsf k$ is continuously differentiable on $(0,1/2]$. For every $z\in\C$ the wave $u(\cdot,z)$ of \eqref{eq:GL} is twice continuously differentiable on $(0,1/2]$, solves $-u''+(q_\alpha+2\mathsf k')u=zu$ and satisfies $u(t,z)=t^\gamma(1+O(t))$ as $t\downarrow0$; for $0<x\le1/2$ and $z,z'\in\C$,
\begin{equation}\label{eq:app-CD}
 (z-z')\int_0^x u(t,z)u(t,z')\dd t
 =u(x,z)u_t(x,z')-u_t(x,z)u(x,z').
\end{equation}
\end{lemma}
\begin{proof}
Fix $t_*\in(0,1/2)$; constants may depend on $t_*$. Let
\begin{equation}\label{eq:As-def}
 \mathfrak a_\alpha=\sum_k\delta_k .
\end{equation}
\emph{Wave derivatives.} For $t_*\le t\le1/2$, $|\Im\omega|\le b$ and $|\omega|\ge2/t_*$,
\begin{equation}\label{eq:app-wave-derivatives}
 |f_t(t,z)|\le C_b|\omega|^{1-\gamma},\qquad |f_{tz}(t,z)|\le C_b|\omega|^{-\gamma},
\end{equation}
by $|g'(t)|\le2\ell^{-1}\sup|g|+\frac\ell2\sup|g''|$ on $[t-\ell,t]$, $\ell=1/|\omega|$, for $g=f$, $g''=(q_\alpha-z)f$, and $g=\partial_zf$, $g''=(q_\alpha-z)g-f$, with \eqref{eq:reference-bounds} on $[t/2,1/2]$. Between $\tau_k$ and $\sigma_k$, $|\omega|\asymp k$, so $|f_t|\le Ck^{1-\gamma}$ and $|f_{tz}|\le Ck^{-\gamma}$.

\emph{The Green part.} By \eqref{eq:norming-main}, $\rho_k=\prod_{\ell\ne k}(1-x_\ell)$ with $x_\ell=(\delta_\ell-\delta_k)/(\sigma_\ell-\sigma_k)$. Let $D=\sup_\ell\ell^2|\delta_\ell|$, finite by McMahon's expansion, and $c_g>0$ with $\sigma_\ell-\sigma_k\ge c_g(\ell^2-k^2)$ for $\ell>k$. Then $\sum_\ell|x_\ell|\le CDk^{-2}$ by \eqref{eq:app-rhohyp}, $|\delta_\ell\sigma_\ell|\le CD$, $\sum_{\ell\ne k}|\sigma_\ell-\sigma_k|^{-1}\le C(1+\log k)/k$, and
\[
 -\sum_{\ell\ne k}x_\ell=\frac{\mathfrak a_\alpha-\delta_k}{\sigma_k}+\frac1{\sigma_k}\sum_{\ell\ne k}\frac{\delta_\ell\sigma_\ell}{\sigma_k-\sigma_\ell}+\delta_k\sum_{\ell\ne k}\frac1{\sigma_\ell-\sigma_k}.
\]
As $\rho_k=1-\sum_\ell x_\ell+O(D^2k^{-4})$ when $\sum_\ell|x_\ell|\le\frac12$, and $\mathfrak a_\alpha(\sigma_k^{-1}-\varpi_k^{-2})=-\mathfrak a_\alpha(c_0+\delta_k)/(\sigma_k\varpi_k^2)$ with $|\mathfrak a_\alpha|\le CD$, this gives
\begin{equation}\label{eq:rho-expansion}
 \rho_k=1+\mathfrak a_\alpha\varpi_k^{-2}+\chi_k,\qquad|\chi_k|\le CDk^{-3}(1+\log k)\qquad\Bigl(\sum_\ell|x_\ell|\le\tfrac12\Bigr),
\end{equation}
with $C$ depending only on $\gamma$, $c_g$ and an upper bound for $D+|c_0|$. The Mercer expansion of \eqref{eq:app-refgreen} is $G_{c_0}^0=\sum_kc_k^0f_\tau\otimes f_\tau/\varpi_k^2$, so $F=\mathfrak a_\alpha G_{c_0}^0+\sum_kP_k$ with
\[
 P_k=c_k^0\bigl[(\rho_k-1-\mathfrak a_\alpha\varpi_k^{-2})f_\sigma\otimes f_\sigma+(1+\mathfrak a_\alpha\varpi_k^{-2})\bigl((f_\sigma-f_\tau)\otimes f_\sigma+f_\tau\otimes{(f_\sigma-f_\tau)}\bigr)\bigr].
\]
With $c_k^0\le Ck^{2\gamma}$, the bounds on $f_\sigma,f_\tau$ in the proof of \cref{lem:recon-data}(b) and \eqref{eq:app-wave-derivatives}, $|\partial_tP_k|\le Ck^{-2}\log k$ on $[t_*,1/2]\times[0,1/2]$, so $\sum_kP_k$ has a continuous $t$-derivative there and, by symmetry, a continuous $t'$-derivative on $[0,1/2]\times[t_*,1/2]$. On either side of the diagonal $G_{c_0}^0$ is a product of reference solutions, smooth up to it for $t,t'>0$. Continued from $t'<t$, $\partial_tF$ is continuous on $T_*=\{t_*\le t\le1/2,\ 0\le t'\le t\}$.

\emph{The derivative of $K$.} For $t_*\le t<t+\varepsilon\le1/2$, $y_\varepsilon=\varepsilon^{-1}(K(t+\varepsilon,\cdot)-K(t,\cdot))$ solves $(I+\cF_t)y_\varepsilon=-\varepsilon^{-1}[F(t+\varepsilon,\cdot)-F(t,\cdot)]-\varepsilon^{-1}\int_t^{t+\varepsilon}K(t+\varepsilon,r)F(r,\cdot)\dd r$ on $(0,t)$, with right side tending to $-\partial_tF(t,\cdot)-\mathsf k(t)F(t,\cdot)$ uniformly, by the mean value theorem and the continuity of $\partial_tF$ on $T_*$ and of $K$. Section coercivity and the equation give $y_\varepsilon\to K_t(t,\cdot)$ uniformly, where
\begin{equation}\label{eq:app-Kt}
 K_t(t,t')+\int_0^tK_t(t,r)F(r,t')\dd r=-\partial_tF(t,t')-\mathsf k(t)F(t,t'),\qquad0\le t'\le t;
\end{equation}
$K_t$ is continuous on $T_*$, so it is the $t$-derivative of $K$ there. As $\partial_{t'}F(r,t')$ is bounded and continuous for $r\ne t'$, dominated convergence in \eqref{eq:GL} gives the continuous $K_{t'}(t,t')=-\partial_{t'}F(t,t')-\int_0^tK(t,r)\partial_{t'}F(r,t')\dd r$ for $t_*\le t'\le t$. As $\mathsf k(t+\varepsilon)-\mathsf k(t)=\varepsilon K_{t'}(t+\varepsilon,t'_\varepsilon)+\varepsilon K_t(t_\varepsilon,t)$ with $t'_\varepsilon,t_\varepsilon\in(t,t+\varepsilon)$, and likewise from the left, $\mathsf k\in C^1[t_*,1/2]$ and $\mathsf k'=K_t(t,t)+K_{t'}(t,t)$.

\emph{Finite spectral sums.} Put $F^{(L)}=\sum_{k\le L}F_k$. For large $L$, $\sup|F^{(L)}-F|\le\nu_*/2$, so its sections are at least $\nu_*/2$, \eqref{eq:GL} with $F^{(L)}$ has a unique continuous solution $K^{(L)}\to K$, and $\mathsf k^{(L)}(t)=K^{(L)}(t,t)$. With $\mathsf f=(\mathsf f_j)_{j\le L'}$, $\mathsf f_j=f(\cdot,z_j)$ over the distinct numbers $z_j$ among $\sigma_k,\tau_k$, $k\le L$, $F^{(L)}(t,t')=\mathsf f(t)^\top\mathsf C\mathsf f(t')$ with a real diagonal $\mathsf C$, and
\[
 K^{(L)}(t,t')=\mathsf f(t')^\top\mathsf a(t),\qquad \mathsf a=-\mathsf Z^{-1}\mathsf C\mathsf f,\qquad \mathsf Z(t)=I+\mathsf C\int_0^t\mathsf f(r)\mathsf f(r)^\top\dd r ;
\]
$\mathsf Z(t)\mathsf a=0$ makes $\mathsf f^\top\mathsf a$ a solution of $(I+\cF^{(L)}_t)v=0$, hence zero on $(0,t)$, and $\mathsf a=0$ as the $\mathsf f_j$, solutions of $-f''+q_\alpha f=z_jf$ with distinct $z_j$, are linearly independent. By the local form, $\mathsf a\in C^2(0,1/2]$, $\mathsf a=O(t^\gamma)$ and $\mathsf a'=O(t^{\gamma-1})$.

\emph{Regular Gel'fand--Levitan steps.} Here $K$, $\mathsf k$ and $u$ stand for $K^{(L)}$, $\mathsf k^{(L)}$ and $u^{(L)}(\cdot,z)=f+\int_0^tK(t,t')f(t',z)\dd t'$. As $\mathsf f_j''=(q_\alpha-z_j)\mathsf f_j$, $(\partial_t^2-q_\alpha(t))F^{(L)}$ equals $(\partial_{t'}^2-q_\alpha(t'))F^{(L)}$, the counterpart of $f_{xx}=f_{yy}$ in~\cite[(2.3.16)]{Mar86}, and $K$ is $C^2$ for $0<t'\le t\le1/2$. The proof of~\cite[Lemma~2.3.3]{Mar86}, with $\partial_x^2,\partial_y^2$ replaced by $\partial_t^2-q_\alpha(t)$, $\partial_{t'}^2-q_\alpha(t')$ (the potential terms cancel in each integration by parts), gives
\[
 \bigl(\partial_t^2-q_\alpha(t)-\partial_{t'}^2+q_\alpha(t')\bigr)K(t,t')=2\mathsf k'(t)K(t,t'),\qquad0<t'\le t\le1/2,
\]
and the computation in the proof of~\cite[Theorem~2.3.1]{Mar86}, with $\cos\lambda x$ replaced by $f(\cdot,z)$, gives $-u''+(q_\alpha+2\mathsf k')u=zu$ on $(0,1/2]$. Only the left end changes. There the boundary terms vanish by $f_x(0,y)=0$ and $K_y(x,0)=0$~\cite[(2.3.16), (2.3.17)]{Mar86}; here the boundary terms at $r_0>0$ are $\sum_{i,j}\mathsf a_i(t)\mathsf C_{jj}\mathsf f_j(t')W(\mathsf f_i,\mathsf f_j)(r_0)$ and $\sum_i\mathsf a_i(t)W(\mathsf f_i,f(\cdot,z))(r_0)$, which tend to zero as $r_0\downarrow0$ by the reference Wronskian bound $O(r_0^{2\gamma+1})$, while the integrands are $O(r^\gamma)$. In the uniqueness step of~\cite[Lemma~2.3.3]{Mar86}, $(\partial_t^2-q_\alpha(t)-\partial_{t'}^2+q_\alpha(t')-2\mathsf k'(t))K(t,\cdot)$ is $O(t'^\gamma)$ and solves the homogeneous section equation, so it is zero by coercivity. Finally $e=u-f=\mathsf a^\top\int_0^t\mathsf ff\dd t'=O(t^{3\gamma+1})$ and $e'=O(t^{3\gamma})$, so the Wronskian of two transformed waves is that of the reference waves plus $O(t^{4\gamma}+t^{6\gamma+1})$, hence $O(t^{2\gamma+1}+t^{4\gamma})$; with $W(u(\cdot,z),u(\cdot,z'))'=(z-z')u(\cdot,z)u(\cdot,z')$ this gives \eqref{eq:app-CD} for the finite sums.

\emph{The limit $L\to\infty$.} As $F_k=\mathfrak a_\alpha c_k^0\varpi_k^{-2}f_\tau\otimes f_\tau+P_k$, $F^{(L)}=\mathfrak a_\alpha G^{0,(L)}+\sum_{k\le L}P_k$ with the partial sums $G^{0,(L)}$ of the Mercer series of $G_{c_0}^0$. Differentiating $G_{c_0}^0f(\cdot,\tau_k)=\varpi_k^{-2}f(\cdot,\tau_k)$ in $t$ shows that, for $t\in[t_*,1/2]$, $\partial_tG^{0,(L)}(t,\cdot)$ is the partial sum of the expansion of the row $\partial_tG_{c_0}^0(t,\cdot)$ in the reference basis of $L^2((0,1),\dd t')$; as these rows are continuous in $t$ in $L^2$, the partial sums converge uniformly in $t$. With $|\partial_tP_k|\le Ck^{-2}\log k$, the rows $\partial_tF^{(L)}(t,\cdot)$ converge to $\partial_tF(t,\cdot)$ in $L^2$, uniformly in $t\in[t_*,1/2]$, and by \eqref{eq:app-Kt} for $K^{(L)}$ and $K$, with the common inverse bound, $(K^{(L)})_t\to K_t$ in $L^2$ rows, uniformly in $t$. Hence $(u^{(L)})'=f_t+\mathsf k^{(L)}f+\int_0^t(K^{(L)})_t(t,t')f(t',z)\dd t'\to u'$ uniformly on $[t_*,1/2]$, and the integrated identity $[u'-2\mathsf ku]_{t_0}^t=\int_{t_0}^t((q_\alpha-z)u-2\mathsf ku_t)\dd r$ passes to the limit. As $\mathsf k\in C^1$ locally, $u\in C^2$ solves $-u''+(q_\alpha+2\mathsf k')u=zu$; the transformation gives $u=t^\gamma(1+O(t))$, and the finite-sum identity \eqref{eq:app-CD} passes to the limit.
\end{proof}

\begin{lemma}[Parity splitting]\label{lem:parity}
For $0\le t',t\le1/2$, $\sum_k(-1)^kF_k(t,t')=0$; equivalently, the odd and the even summands of $F$ each sum to $F/2$.
\end{lemma}
\begin{proof}
Write $z=c_0+\omega^2$, $\lambda=\omega/\pi$ and $\bar\varpi_m=\pi(m+\gamma-1/2)$, so that $\varpi_m<\bar\varpi_m<\varpi_{m+1}$; bounds below are uniform in $m\ge m_0$ and $|z-c_0|=\bar\varpi_m^2$.

\emph{Levels.} $|\bar\varpi_m^2-\varpi_\ell^2|=\pi^2|m-\ell+\frac12|\,(m+\ell+2\gamma-\frac32)\ge\frac{\pi^2}8(|m-\ell|+1)(m+\ell)$, as $\gamma>1/4$. With $|\delta_\ell|\le C$, $\sigma_\ell-c_0$ lies on the same side of $\bar\varpi_m^2$ as $\varpi_\ell^2$, so the disk $|z-c_0|<\bar\varpi_m^2$ contains the levels with $k\le m$ and no others, and on its boundary $|\sigma_\ell-z|\ge\frac{\pi^2}{16}(|m-\ell|+1)(m+\ell)$. Splitting at $\ell=m/2$ and $2m$, $\sum_\ell|\delta_\ell|/|\sigma_\ell-z|\le Cm^{-2}$, and as $\tau_\ell-z=(\sigma_\ell-z)(1-\delta_\ell/(\sigma_\ell-z))$, the product of \cref{lem:recon-data}(a) gives $|\Delta_\tau(z)/\Delta_\sigma(z)-1|\le C\bar\varpi_m^{-2}$.

\emph{Reference denominator.} By the reflection formula~\cite[(5.5.3)]{DLMF}, $\Delta_\tau={\sin(\pi(\gamma-\lambda))}\Gamma{(1-\gamma+\lambda)}/(\pi\Gamma(\gamma+\lambda))$, even in $\lambda$; let $\Re\lambda\ge0$. Stirling's formula~\cite[Section~4.42, Example~(i)]{Tit} gives $\log\Gamma(\lambda+1-\gamma)-\log\Gamma(\lambda+\gamma)=(1-2\gamma)\log\lambda+O(|\lambda|^{-1})$, so the gamma quotient has modulus at least $c\bar\varpi_m^{1-2\gamma}$. With $\omega=a+\rI b$, $|\sin(\pi\gamma-\omega)|^2=\sin^2(\pi\gamma-a)+\sinh^2b$; this is at least $ce^{2|b|}$ for $|b|\ge1$, and for $|b|<1$, $a=\bar\varpi_m+O(\bar\varpi_m^{-1})$ gives $\sin^2(\pi\gamma-a)\ge\frac12$. Hence $|\Delta_\tau(z)|\ge c\bar\varpi_m^{1-2\gamma}e^{|\Im\omega|}$.

\emph{Residues.} By \cref{lem:recon-data}(a), the residues of $f(t,z)f(t',z)/\Delta_\sigma(z)$ at $\sigma_k$ and of $f(t,z)f(t',z)/\Delta_\tau(z)$ at $\tau_k$ are $(-1)^k2\pi^2A(\gamma)$ times $c_kf(t,\sigma_k)f(t',\sigma_k)$ and $c_k^0f(t,\tau_k)f(t',\tau_k)$. Hence, by the residue theorem,
\[
 2\pi^2A(\gamma)\sum_{k\le m}(-1)^kF_k(t,t')=\frac1{2\pi\rI}\oint_{|z-c_0|=\bar\varpi_m^2}f(t,z)f(t',z)\,\frac{\Delta_\tau(z)/\Delta_\sigma(z)-1}{\Delta_\tau(z)}\dd z.
\]
By the global wave bound of \cref{app:reference}, $|f(t,z)f(t',z)|\le C\bar\varpi_m^{-2\gamma}e^{(t+t')|\Im\omega|}$, so the integrand is at most $C\bar\varpi_m^{-3}e^{(t+t'-1)|\Im\omega|}\le C\bar\varpi_m^{-3}$ and the integral at most $C\bar\varpi_m^{-1}$. As $\sum_k(-1)^kF_k$ converges absolutely (\cref{lem:recon-data}(b)), $m\to\infty$ gives $0$.
\end{proof}

\begin{lemma}[Parity bases]\label{lem:parity-bases}
Over odd $k$, and over even $k$, the waves $\sqrt{2c_k}\,u(\cdot,\sigma_k)$ form an orthonormal basis of $L^2((0,1/2),\dd t)$.
\end{lemma}
\begin{proof}
By reflection parity and completeness, $\{\sqrt{2c_k^0}f(\cdot,\tau_k)\}$ over either parity is an orthonormal basis of $L^2((0,1/2),\dd t)$, so by \cref{lem:parity} $I+\cF_{1/2}=\sum2c_kf(\cdot,\sigma_k)\otimes f(\cdot,\sigma_k)$ over either parity. With $K$ also the Volterra operator of the kernel $K$, \eqref{eq:GL} says that $(I+K)(I+\cF_{1/2})-I$ has zero kernel below the diagonal, hence so has the self-adjoint Hilbert--Schmidt operator $(I+K)(I+\cF_{1/2})(I+K)^*-I$, which therefore vanishes; as $(I+K)f(\cdot,\sigma_k)=u(\cdot,\sigma_k)$, each parity system $\{\sqrt{2c_k}u(\cdot,\sigma_k)\}$ is a Parseval frame. By $\sqrt{c_k}-\sqrt{c_k^0}=\sqrt{c_k^0}O(k^{-2})$, $\nrm{f(\cdot,\tau_k)}_2^2\le1/c_k^0$ and $|f(t,\sigma_k)-f(t,\tau_k)|\le Ck^{-3-\gamma}$, $\sqrt{2c_k}f(\cdot,\sigma_k)$ lies within $Ck^{-2}$ of $\sqrt{2c_k^0}f(\cdot,\tau_k)$, so in the reference parity basis the synthesis operator $T$ has $T-I$ Hilbert--Schmidt. Then $(I+K)T$ is Fredholm of index zero, and the frame identity $(I+K)T((I+K)T)^*=I$ makes it surjective, hence injective and unitary.
\end{proof}

\begin{lemma}[Midpoint conditions]\label{lem:midpoint}
For odd $k$, $u_t(1/2,\sigma_k)=0$; for even $k$, $u(1/2,\sigma_k)=0$; and $\mathsf k(1/2)=0$.
\end{lemma}
\begin{proof}
The functions $a=u(1/2,\cdot)$ and $b=u_t(1/2,\cdot)$ are entire of order at most $1/2$, bounded by $C(1+|\omega|)e^{|\Im\omega|/2}$. In \eqref{eq:app-CD}, orthogonality within a parity class (\cref{lem:parity-bases}) gives real angles $\theta_\mathrm o$, $\theta_\mathrm e$ such that $S_\mathrm o=a\sin\theta_\mathrm o-b\cos\theta_\mathrm o$ vanishes on the odd levels and $S_\mathrm e={a\sin\theta_\mathrm e-b\cos\theta_\mathrm e}$ on the even ones; $(a,b)\ne0$ by uniqueness for the regular Cauchy problem at $1/2$. At any other zero of $S_\mathrm o$ or $S_\mathrm e$, \eqref{eq:app-CD} would make $u(\cdot,z)\ne0$ orthogonal to the parity basis; so these are all their zeros, and they are simple, since differentiating \eqref{eq:app-CD} at a level gives a nonzero squared norm.

At $z=c_0-y^2$ let $h_y=f(\cdot,z)/f(1/2,z)$ and $I_y=\int_0^{1/2}h_y\dd t'$. The Laplace asymptotic in \eqref{eq:f} and the negative-energy bounds give $h_y(\frac12-\frac vy)\to e^{-v}$ locally uniformly, $h_y(t')\le Ce^{-y(1/2-t')}$ for $t'\ge1/4$ and $h_y(t')\le Cy^\gamma e^{-y/4}$ for $t'\le1/4$; hence $I_y\sim y^{-1}$. By \eqref{eq:GL}, $a/a_0-1-\mathsf k(1/2)I_y=\int_0^{1/2}(K(1/2,t')-\mathsf k(1/2))h_y(t')\dd t'$, which for $\varepsilon\in(0,1/4)$ is at most $\sup_{[1/2-\varepsilon,1/2]}|K(1/2,\cdot)-\mathsf k(1/2)|\,I_y+Ce^{-\varepsilon y}/y+Cy^\gamma e^{-y/4}$, so $a/a_0=1+\mathsf k(1/2)I_y+o(I_y)$ (let $y\to\infty$, then $\varepsilon\downarrow0$). Similarly $b=f_t(1/2,z)+\mathsf k(1/2)f(1/2,z)+\int_0^{1/2}K_t(1/2,t')f(t',z)\dd t'$ with bounded $K_t(1/2,\cdot)$, so, by $b_0/a_0=y+O(y^{-1})$, $b/a_0=b_0/a_0+\mathsf k(1/2)+O(y^{-1})$ and $b/a=y+o(1)$.

$S_\mathrm o$ and $b_0$ are entire of order at most $1/2$ in $z$ with the simple zeros $\sigma_k$ and $\tau_k$, $k$ odd, and no others; by Hadamard's theorem~\cite[Lecture~4, Section~4.2, Theorem~1]{Lev}, $S_\mathrm o/b_0=C_1\prod_{k\text{ odd}}(\sigma_k-z)/(\tau_k-z)$ with $C_1\ne0$, and likewise $S_\mathrm e/a_0=C_2\prod_{k\text{ even}}(\sigma_k-z)/(\tau_k-z)$. At $z=c_0-y^2$ the logarithms of both products are $\sum_kO(k^{-2}(k^2+y^2)^{-1})=O(y^{-2})$. Division by $a$, which is nonzero for large $y$, gives
\[
 \sin\theta_\mathrm e-\frac ba\cos\theta_\mathrm e=C_2\frac{a_0}a\bigl(1+O(y^{-2})\bigr),\qquad
 \sin\theta_\mathrm o-\frac ba\cos\theta_\mathrm o=C_1\frac{b_0}{a_0}\,\frac{a_0}a\bigl(1+O(y^{-2})\bigr).
\]
\emph{Even levels.} The first right side is bounded, while $b/a=y+o(1)$; so $\cos\theta_\mathrm e=0$, $S_\mathrm e=\pm a$, and the even levels are Dirichlet; the identity becomes $a/a_0=\pm C_2(1+O(y^{-2}))$, and $a/a_0\to1$ gives $a/a_0=1+O(y^{-2})$. Comparison with $a/a_0=1+\mathsf k(1/2)I_y+o(I_y)$ gives $\mathsf k(1/2)=0$. \emph{Odd levels.} As $a_0/a=1+O(y^{-2})$, the second right side is $C_1y+O(y^{-1})$ and the left side $\sin\theta_\mathrm o-(y+o(1))\cos\theta_\mathrm o$; the coefficients of $y$ give $\cos\theta_\mathrm o=-C_1$, the bounded terms $\sin\theta_\mathrm o=0$. Hence $S_\mathrm o=\pm b$, and the odd levels are Neumann.
\end{proof}

\begin{lemma}[Ends and branch]\label{lem:branch}
Let $V$ be real, continuous on $(0,1)$ and symmetric about $1/2$, and let $u_0=t^\gamma(1+O(t))$, $\gamma>1/4$, solve $-u''+Vu=0$ near $0$. The restriction $H$ of the maximal operator of $-\partial_t^2+V$ by $\lim_{t\downarrow0}W(v,u_0)(t)=\lim_{t\uparrow1}W(v,u_0(1-\cdot))(t)=0$ is self-adjoint; both endpoints are in the limit-circle case for $\gamma<3/2$, and in the limit-point case, where the two conditions hold on the whole maximal domain, for $\gamma\ge3/2$. Let $H\ge c>0$. For $\gamma\ge1/2$, $u_0$ is the principal solution at $0$ and $H$ is the Friedrichs extension of the minimal operator; for $1/4<\gamma<1/2$, $u_0$ is nonprincipal and $H$ is a self-adjoint extension other than the Friedrichs extension.
\end{lemma}
\begin{proof}
Let $u_1$ be the second solution of the inverse-square paragraph of \cref{app:reference}, of order $t^{1-\gamma}$, or $t^{1/2}\log(1/t)$ for $\gamma=1/2$; reflection treats the end $1$. As $u_0$ and $u_1$ are square integrable near $0$ if and only if $\gamma<3/2$, Weyl's alternative, the vanishing of Wronskians at limit-point ends and the description of separated self-adjoint conditions by real solutions~\cite[Theorems~3.6, 3.8(i) and~3.10, Definition~3.7]{GLN20} give the first part. If $H\ge c>0$, the equation at $\lambda=0<c$ is nonoscillatory at both ends~\cite[Corollary~2.1]{NZ92}, and a solution without zeros near $0$ is principal there if and only if its inverse square is not integrable at $0$~\cite[Definition~2.1 and Theorem~2.2(i)]{NZ92}, \cite[Definition~4.3 and Theorem~4.2]{GLN20}: this is $u_0$ for $\gamma\ge1/2$ and $u_1$ for $\gamma<1/2$. The Friedrichs extension is the restriction by Wronskians with the principal solutions, equivalently by $w/\tilde u\to0$ at $0$ for a nonprincipal $\tilde u$, and likewise at $1$~\cite[Theorem~4.2 and Corollary~4.1]{NZ92}, \cite[Theorem~4.7]{GLN20}. For $\gamma\ge1/2$ this is $H$. For $\gamma<1/2$ take $\tilde u=u_0$: a function $w$ equal to $u_0$ near $0$ and to $0$ near $1$ lies in the domain of $H$, while $w/u_0\to1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:reconstruction}]\refstepcounter{prooflink}\label{proof:prop:reconstruction}
\Cref{lem:recon-data,lem:recon-waves,lem:midpoint} give the assertions on $F$, $\cF_t$, $K$, $\mathsf k$ and the transformed waves. Reflect $V_\alpha=q_\alpha+2\mathsf k'$ and $\upsilon_k=\sqrt{c_k}u(\cdot,\sigma_k)$ with sign $(-1)^{k-1}$; by \cref{lem:midpoint} the $\upsilon_k$ are $C^2$ across $1/2$, and by \cref{lem:parity-bases} they form an orthonormal basis of $L^2((0,1),\dd t)$. \Cref{lem:branch} for $V_\alpha$ and $u_0=u(\cdot,0)$ classifies the ends and makes $H_\alpha$ self-adjoint. By \eqref{eq:app-CD}, $W(u(\cdot,z),u(\cdot,z'))(x)\to0$ as $x\downarrow0$, and reflection gives the condition at $1$; so $\upsilon_k\in D(H_\alpha)$ and $H_\alpha\upsilon_k=\sigma_k\upsilon_k$. As $\ip{H_\alpha v}{\upsilon_k}=\sigma_k\ip v{\upsilon_k}$ for $v\in D(H_\alpha)$, $H_\alpha$ is contained in the spectral operator of the basis; both are self-adjoint, hence equal, and $H_\alpha$ is positive with the simple eigenvalues $\sigma_k$. \Cref{lem:branch} with $c=\sigma_1$ gives the branch and the Friedrichs extension. For large $k$, $\sqrt{c_k}|f(t,\sigma_k)|\le C$ by $c_k\le Ck^{2\gamma}$ and the proof of \cref{lem:recon-data}(b), and \eqref{eq:GL} gives $|\upsilon_k(t)|\le\sqrt{c_k}\bigl(|f(t,\sigma_k)|+\nrm K_\infty\int_0^{1/2}|f(t',\sigma_k)|\dd t'\bigr)\le C$; each $\upsilon_k$ is bounded, so $\sup_{k,t}|\upsilon_k(t)|<\infty$, and as $\sum_k\sigma_k^{-1}<\infty$ the Green series converges uniformly on $[0,1]^2$.
\end{proof}

\subsection{A comparison chain with uniform control}\label{app:aw}
\refstepcounter{prooflink}\label{proof:lem:aw-limit}%

Use the two-edge notation of \cref{app:edge}. The comparison chain is the persymmetric singular truncation of the Askey--Wilson recurrence~\cite[(1.24)--(1.27)]{AW85}, \cite[(14.1.4)--(14.1.5)]{KLS} with parameters $(a,ae^{\rI h},c,ce^{\rI h})$, $a=e^{\rI\gamma_\alpha h}$, $c=-e^{\rI\gamma_\beta h}$ and base $q=e^{2\rI h}$~\cite[(2.7)--(2.8), (2.12)]{LVZ18}. After cancellation of common factors, its coefficients are
\begin{equation}\label{eq:chain-coefficients}
 \begin{aligned}
 \chi_m^+&=\frac{\sin((m+\gamma_\alpha+1/2)h)\sin((m+2\bar\gamma)h)}
 {\sin((m+\bar\gamma)h)\sin((m+\bar\gamma+1/2)h)},\\
 \chi_m^-&=\frac{\sin(mh)\sin((m+\gamma_\beta-1/2)h)}
 {\sin((m+\bar\gamma-1/2)h)\sin((m+\bar\gamma)h)},\\
 a_m&=\tfrac12\sqrt{\chi_{m-1}^+\chi_m^-},\qquad
 b_m=\cos(\gamma_\alpha h)-\tfrac12(\chi_m^++\chi_m^-),
 \end{aligned}
\end{equation}
where $\chi_{n-1}^+=\chi_0^-=0$ and the quotients define $\chi_m^+$ for $0\le m<n-1$ and $\chi_m^-$ for $1\le m<n$. Let $Q_n$ have these entries, $J_n^0=\mathsf c_nQ_n+\mathsf d_nI$, and let $\psi_m$ and $\psi_{n,m}^0(x)=\psi_m((x-\mathsf d_n)/\mathsf c_n)$ be their orthonormal polynomials.

All sine arguments lie in $(0,\pi)$, so the couplings are positive, and $\chi_{n-1-m}^+=\chi_m^-$ makes the chain persymmetric. For $X\in\R^{(n-1)\times n}$ with $X_{m,m}=\sqrt{\chi_m^+/2}$, $X_{m,m+1}=-\sqrt{\chi_{m+1}^-/2}$,
\begin{equation}\label{eq:darboux}
 X^\top X=y_1I-Q_n(\alpha,\beta),\quad
 XX^\top=y_1I-Q_{n-1}(\alpha+2,\beta),\quad
 y_1=\cos(\gamma_\alpha h),
\end{equation}
where the chain of size $n-1$ has the same $N$ and $h$ and right exponent $\gamma_\alpha+1$, hence nodes $\cos x_{k+1}$, $k\le n-1$. The entries of $X^\top X$ and the off-diagonal entries of $XX^\top$ follow from \eqref{eq:chain-coefficients} by cancellation, and sine addition gives the diagonal of $XX^\top$, which reduces to
\[
 \chi_m^+(\alpha,\beta)+\chi_{m+1}^-(\alpha,\beta)
 =\chi_m^+(\alpha+2,\beta)+\chi_m^-(\alpha+2,\beta)+2\cos(\gamma_\alpha h)-2\cos((\gamma_\alpha+1)h).
\] As $X$ has positive diagonal, it has rank $n-1$, and $X^\top X$, $XX^\top$ share their nonzero eigenvalues; so $\spec Q_n(\alpha,\beta)=\{y_1\}\cup\spec Q_{n-1}(\alpha+2,\beta)$, and induction from $Q_1(\alpha,\beta)=(\cos(\gamma_\alpha h))$ gives $\spec Q_n(\alpha,\beta)=\{\cos x_k\}_{k=1}^n$ for all $\alpha,\beta>-1$. With $D_\pm=\diag((-1)^m)$, $-D_\pm Q_n(\alpha,\beta)D_\pm$ is persymmetric with positive couplings and spectrum $\{-\cos x_k\}=\spec Q_n(\beta,\alpha)$, as $\pi-x_k=(n-k+\gamma_\beta)h$; persymmetric uniqueness gives $Q_n(\beta,\alpha)=-D_\pm Q_n(\alpha,\beta)D_\pm$, and, as $\mathsf d_n$ changes sign under $\alpha\leftrightarrow\beta$, $J_n^0(\beta,\alpha)=-D_\pm J_n^0(\alpha,\beta)D_\pm$. As $\psi_m(J)\mathbf e_0=\mathbf e_m$, $\psi_{n,m}^{0,(\alpha,\beta)}(-x)=(-1)^m\psi_{n,m}^{0,(\beta,\alpha)}(x)$; the same argument, with $\zeta_{n,n+1-k}(\alpha,\beta)=-\zeta_{n,k}(\beta,\alpha)$, gives $J_n^*(\beta,\alpha)=-D_\pm J_n^*(\alpha,\beta)D_\pm$ and the same identity for its polynomials; and $w_{n,n+1-k}^0(\alpha,\beta)=w_{n,k}^0(\beta,\alpha)$, $w_{n,n+1-k}^*(\alpha,\beta)=w_{n,k}^*(\beta,\alpha)$.

\emph{Products and the top wave.} As $y_1\in\spec Q_n$, \eqref{eq:darboux} gives $X^\top X\psi(y_1)=0$ for $\psi(y_1)=(\psi_m(y_1))_{m<n}$, so $X\psi(y_1)=0$, that is, $\sqrt{\chi_m^+}\psi_m(y_1)=\sqrt{\chi_{m+1}^-}\psi_{m+1}(y_1)$ and $\psi_{m+1}(y_1)^2/\psi_m(y_1)^2=\chi_m^+/\chi_{m+1}^-$. As $\psi_0=1$, the $\psi_m(y_1)$ are positive and
\begin{equation}
 \begin{gathered}
 \psi_m(y_1)^2=\frac{\prod_{j<m}\chi_j^+}{\prod_{j=1}^m\chi_j^-}
 =\frac{\sin((m+\bar\gamma)h)}{\sin(\bar\gamma h)}
   \frac{\Pi_m(\gamma_\alpha+1/2)}{\Pi_m(\gamma_\beta+1/2)}\Pi_m(2\bar\gamma),\\
 \Pi_r(a)=\prod_{\ell=0}^{r-1}\frac{\sin((\ell+a)h)}{\sin((\ell+1)h)}.
 \end{gathered}
\end{equation}
For fixed $a>0$ and $0\le r\le n/2+3$, $\Pi_r(a)=\frac{\Gamma(r+a)}{\Gamma(a)\Gamma(r+1)}\operatorname{sinc}(rh)^{a-1}(1+O(h))$, as the sum over $\ell<r$ of $g((\ell+a)h)-g((\ell+1)h)$, $g=\log\operatorname{sinc}$, is $(a-1)g(rh)+O(h)$ by Taylor's formula and a Riemann sum. So $c(r+1)^{a-1}\le\Pi_r(a)\le C(r+1)^{a-1}$, also with step $h/2$ and $r\le n+3$, and $n^{1-a}\Pi_{r_n}(a)\to(\sin\pi t/\pi)^{a-1}/\Gamma(a)$ for $r_n/n\to t\in(0,1/2]$. Hence $c(m+1)^\gamma\le\psi_m(y_1)\le C(m+1)^\gamma$ and, uniformly for $m\le n/2$, $n^{-\gamma}\psi_m(y_1)\to U(m/n)$ with $U(t)=\kappa_U\sin^\gamma\pi t$ for a constant $\kappa_U>0$. For $1\le m\le n/2+3$ and $-1/4\le a\le2\bar\gamma+1/2$, $\log\sin((m+a)h)-\log\sin(mh)=ah\cot(mh)+O(m^{-2})$, as the second $a$-derivative is $-h^2/\sin^2((m+a)h)=O(m^{-2})$. The shifts in \eqref{eq:chain-coefficients} add up to $\gamma_\alpha$ for $\chi_m^+$ and to $-\gamma_\alpha$ for $\chi_m^-$, so $\log\chi_m^\pm=\pm\gamma_\alpha h\cot(mh)+O(m^{-2})$; the $m^{-1}$ terms cancel in $\chi_m^++\chi_m^-$ and, as $h|\cot((m-1)h)-\cot(mh)|\le Cm^{-2}$, in $\chi_{m-1}^+\chi_m^-$; with $\cos(\gamma_\alpha h)=1+O(N^{-2})$, $|a_m-1/2|+|b_m|\le Cm^{-2}$ on $1\le m\le n/2+3$. Coefficients with fixed $m$ have positive limits, so $a_m\ge c$ and the diagonal entry at $m=0$ is bounded. As $\psi_{m+1}(y_1)^2/\psi_m(y_1)^2=\chi_m^+/\chi_{m+1}^-=1+O(m^{-1})$, $\Delta\psi_m=\psi_{m+1}-\psi_m$ satisfies $|\Delta\psi_m(y_1)|\le C(m+1)^{\gamma-1}$.

\emph{One Volterra equation and its envelope.} Reduction of order in the recurrence gives
\begin{equation}\label{eq:volt}
 \begin{aligned}
 \psi_m(y)&=\psi_m(y_1)+(y-y_1)\sum_{j<m}\mathcal V(m,j)\psi_j(y),\\
 \mathcal V(m,j)&=\psi_m(y_1)\psi_j(y_1)\sum_{\ell=j}^{m-1}\frac1{a_{\ell+1}\psi_\ell(y_1)\psi_{\ell+1}(y_1)}.
 \end{aligned}
\end{equation}
Set $\mathcal V(m,j)=0$ for $j\ge m$ and $(\mathcal Vv)_m=\sum_{j<m}\mathcal V(m,j)v_j$. The kernel is nonnegative, and the bounds on $\psi_m(y_1)$ and $a_m$ give
\begin{equation}\label{eq:Gbd}
 \mathcal V(m,j)\le C_{\mathcal V}(m+1)^\gamma(j+1)^\gamma
                 \sum_{\ell=j}^{m-1}(\ell+1)^{-2\gamma}.
\end{equation}
As $(\mathcal V^k\psi(y_1))_m=0$ for $m<k$, interchanging the sums in \eqref{eq:Gbd} and comparing power sums over $k\le j\le\ell<m$ with integrals give by induction $(\mathcal V^k\psi(y_1))_m\le CC_1^k(m+1)^{\gamma+2k}/(2k)!$ with $C_1$ independent of $k$. As $\mathcal V(m+1,j)-\mathcal V(m,j)=\Delta\psi_m(y_1)\mathcal V(m,j)/\psi_m(y_1)+\psi_j(y_1)/(a_{m+1}\psi_m(y_1))$, for $k\ge1$ the first differences of $\mathcal V^k\psi(y_1)$ obey the same bound with the factor $2k/(m+1)$. The term $k=0$ cancels in the differences between $y$ and $y_1$. Summing the Neumann series of \eqref{eq:volt}, with $\varepsilon=|y-y_1|(m+1)^2$,
\[
 \begin{gathered}
 |\psi_m(y)|+\varepsilon^{-1}|\psi_m(y)-\psi_m(y_1)|\le C(m+1)^\gamma\cosh\sqrt{C_1\varepsilon},\\
 |\Delta\psi_m(y)-\Delta\psi_m(y_1)|\le C\varepsilon(m+1)^{\gamma-1}\cosh\sqrt{C_1\varepsilon},
 \end{gathered}
\]
for complex $y$ as well.

\begin{lemma}[Envelope]\label{lem:envelope}
For every $b>0$ there are $n_0$ and $C_b$ such that for $n\ge n_0$, $|\Re\theta|\le4\pi/5$, $|\Im\theta|\le b/N$ and $0\le m\le n/2+1$,
\begin{equation}\label{eq:envelope}
 |\psi_m(\cos\theta)|\le C_b\min((m+1)^\gamma,|\theta|^{-\gamma}).
\end{equation}
\end{lemma}
\begin{proof}
Put $x=\cos\theta$ and $\varepsilon_m=|x-y_1|(m+1)^2\le C(|\theta|^2+N^{-2})(m+1)^2$. If $|\theta|\le8/N$, then $\varepsilon_m\le C$ and $(m+1)|\theta|\le C$, and the Volterra bound is \eqref{eq:envelope}. Let $|\theta|>8/N$ and $m_0=\lfloor|\theta|^{-1}\rfloor<N/8$. For $m\le m_0+1$, $\varepsilon_m\le C$, so $|\psi_m(x)|\le C(m+1)^\gamma\le C\min((m+1)^\gamma,|\theta|^{-\gamma})$, and, by the Volterra bound and $|\Delta\psi_{m_0}(y_1)|\le C(m_0+1)^{\gamma-1}$, $|\Delta\psi_{m_0}(x)|\le C|\theta|^{1-\gamma}$.

For $m\ge m_0$ put $v_m^\pm=\psi_{m+1}(x)-e^{\pm\rI\theta}\psi_m(x)$ and $|v_m|=|v_m^+|+|v_m^-|$. The recurrence reads $\psi_{m+2}=2x\psi_{m+1}-\psi_m+e_m$ with
\[
 e_m=\Bigl(\frac1{a_{m+2}}-2\Bigr)x\psi_{m+1}-\frac{b_{m+1}}{a_{m+2}}\psi_{m+1}+\frac{a_{m+2}-a_{m+1}}{a_{m+2}}\psi_m,
\]
so $|e_m|\le C(m+2)^{-2}(|\psi_m|+|\psi_{m+1}|)$ by the coefficient bounds, and $v_{m+1}^\pm=e^{\mp\rI\theta}v_m^\pm+e_m$, $v_m^+-v_m^-=-2\rI\sin\theta\,\psi_m$. As $|\Re\theta|\le4\pi/5$, $|\sin\theta|\ge c|\theta|$, so $|\psi_m|+|\psi_{m+1}|\le C|\theta|^{-1}|v_m|$ and
\[
 |v_{m+1}|\le e^{|\Im\theta|}\bigl(1+C|\theta|^{-1}(m+2)^{-2}\bigr)|v_m| .
\]
Initially $|v_{m_0}|\le C|\theta|^{1-\gamma}$, and as $\sum_{j\ge m_0+2}j^{-2}<|\theta|$ and $e^{n|\Im\theta|/2}\le e^b$, the factors up to $m\le n/2$ multiply to at most $e^{b+C}$. Hence $|\psi_m|\le C|\theta|^{-\gamma}$ for $m_0\le m\le n/2+1$, which is \eqref{eq:envelope} for $m>m_0$.
\end{proof}
Cauchy's formula on radius $1/N$ gives $|\partial_\theta\psi_m(\cos\theta)|\le C_bN\min((m+1)^\gamma,|\theta|^{-\gamma})$ for $|\Re\theta|\le3\pi/4$.

\emph{The limit of the comparison waves.} The continuum form of \eqref{eq:volt} is $V=U-(z-\gamma^2\pi^2)\int_0^tU(t)U(t')\bigl(\int_{t'}^tU(r)^{-2}\dd r\bigr)V(t')\dd t'$, which iteration, with $\int_0^t t'^{2\gamma+2k}\int_{t'}^t r^{-2\gamma}\dd r\dd t'=t^{2k+2}/((2k+2)(2\gamma+2k+1))$, solves uniquely by a factorially convergent series $V=O(t^\gamma)$. As $U=\kappa_U\pi^\gamma f(\cdot,\tau_1)$ solves the reference equation at $\tau_1=\gamma^2\pi^2+c_0$, differentiating twice shows that $V$ solves it at $z+c_0$, and $V-U$, $U-\kappa_U\pi^\gamma f(\cdot,z+c_0)$ are $O(t^{\gamma+2})$; so $V=\kappa_U\pi^\gamma f(\cdot,z+c_0)$ by the inverse-square paragraph of \cref{app:reference}.

For $z_n\to z$ put $y_n=1-z_n/(2N^2)$, $z_{1,n}=2N^2(1-y_1)\to\gamma^2\pi^2$, $V_{n,m}=n^{-\gamma}\psi_m(y_n)$ and $U_{n,m}=n^{-\gamma}\psi_m(y_1)$. By \eqref{eq:volt}, $V_{n,m}=U_{n,m}-{(z_n-z_{1,n})}(2N^2)^{-1}\sum_{j<m}\mathcal V(m,j)V_{n,j}$ is a Riemann sum for the continuum equation: $\mathcal V(m,j)/n\to2U(t)U(t')\int_{t'}^tU(r)^{-2}\dd r$ for $m/n\to t$, $j/n\to t'>0$, and $\mathcal V(m,j){(j+1)}^\gamma\le Cn(m+1)^\gamma$ by \eqref{eq:Gbd}. In the norm $\max_m|V_m|/((m+1)/n)^\gamma$, the part $j<t_0n$ is $O(t_0)$, and on $t'\ge t_0$ the Riemann sums converge; the discrete Gronwall inequality gives $|V_{n,m}-V(m/n)|\le C(o(1)+t_0)((m+1)/n)^\gamma$ for $t_0n\le m\le n/2$, while near zero both waves are $O((t_0+n^{-1})^\gamma)$. Letting $n\to\infty$ and then $t_0\downarrow0$,
\begin{equation}\label{eq:comparison-limit}
 \sup_{m\le n/2}\bigl|n^{-\gamma}\psi_m(y_n)-\kappa_U\pi^\gamma
                  f(m/n,z+c_0)\bigr|\longrightarrow0.
\end{equation}
By the definitions of $\mathsf c_n,\mathsf d_n$, $2N^2(1-(x-\mathsf d_n)/\mathsf c_n)=(2N^2(1-x)-c_0)/\mathsf c_n$, and $2N^2{(1-\cos x_k)}\to\tau_k-c_0$, so $2N^2{(1-\zeta_{n,k}^0)}\to\tau_k$. For the weights fix $k$; then $\psi_{n,m}^0(\zeta_{n,k}^0)=\psi_m(\cos x_k)$, and by persymmetry and \eqref{eq:eigvec}, $1/w_{n,k}^0=\sum_{m<n}\psi_m(\cos x_k)^2$ is twice the sum over $m<(n-1)/2$ plus, for odd $n$, a middle term. By \eqref{eq:comparison-limit} with $z=\tau_k-c_0$ and $f(1-t,\tau_k)^2=f(t,\tau_k)^2$ (\eqref{eq:reference-norm} and~\cite[Table~18.6.1]{DLMF}), $n^{-1-2\gamma}/w_{n,k}^0$ is a Riemann sum converging to $2\kappa_U^2\pi^{2\gamma}\int_0^{1/2}f(t,\tau_k)^2\dd t=\kappa_U^2\pi^{2\gamma}/c_k^0$; hence $n^{1+2\gamma}w_{n,k}^0\to c_k^0/(\kappa_U^2\pi^{2\gamma})$.

For all nodes, the reciprocal-derivative rule \eqref{lem:persym} with telescoping cosine differences gives, with $Z_n>0$ normalizing the weights,
\[
 w_{n,k}^0=Z_n^{-1}\sin x_k\prod_{j=0}^{k-2}
 \frac{\sin((j+2\gamma_\alpha)h/2)\cos((j+2\bar\gamma)h/2)}
      {\sin((j+1)h/2)\cos((j+1+\gamma_\alpha-\gamma_\beta)h/2)}.
\]
For $k\le\bar n$ the cosine product lies between positive constants, as its arguments are below $\pi/4+Ch$ and differ by $(2\gamma_\beta-1)h/2$, and the sine product is $\Pi_{k-1}(2\gamma_\alpha)$ with step $h/2$; so $w_{n,k}^0\asymp Z_n^{-1}n^{-1}k^{2\gamma_\alpha}$. Reflection gives the form with $\gamma_\beta$ at the other edge, the two forms agree at $k=\bar n$, and $\sum_kw_{n,k}^0=1$ gives $Z_n\asymp n^{2\gamma_\alpha}$. Hence $w_{n,k}^0\asymp n^{-1}(\hat d_k/n)^{2\gamma_{(k)}}$. For $k\le\bar n$ and $x=\mathsf c_n\cos\theta+\mathsf d_n$ between $\zeta_{n,k}^0$ and $\zeta_{n,k}$, $\theta\asymp k/n$ by \cref{prop:zeros}(d), so \eqref{eq:envelope} gives $|\psi_{n,i}^0(x)|\le C(k/n)^{-\gamma}$ for $i\le n/2$, and $\partial_x=-(\mathsf c_n\sin\theta)^{-1}\partial_\theta$ with the Cauchy bound adds the factor $Cn^2/k$; with the weight bound this is \cref{lem:aw-limit}(b) for $k\le\bar n$, and for $k>\bar n$ the reflection identities reduce it to this case with $\gamma_\beta$.

\begin{proof}[Proof of \cref{lem:aw-limit}]
Persymmetry and the spectrum $\zeta_{n,k}^0=\mathsf c_n\cos x_k+\mathsf d_n$ are \eqref{eq:darboux} and the induction after it, and (b) is the preceding paragraph. For (a) let $y_n=(x_n-\mathsf d_n)/\mathsf c_n$; then $\psi_{n,i}^0(x_n)=\psi_i(y_n)$ and $2N^2(1-y_n)\to z-c_0$. By \eqref{eq:comparison-limit}, $n^{-\gamma}\psi_{n,i}^0(x_n)\to\kappa_U\pi^\gamma f(i/n,z)$ uniformly in $i\le n/2$, and multiplication by $\sqrt{n^{1+2\gamma}w_{n,k}^0}\to\sqrt{c_k^0}/(\kappa_U\pi^\gamma)$ gives (a).
\end{proof}

\subsection{The Gram datum}\label{app:gram}

\begin{proof}[Proof of \cref{lem:gram-data}]\refstepcounter{prooflink}\label{proof:lem:gram-data}
\emph{Weight ratios.} By \eqref{lem:persym} for $J_n^*$ and $J_n^0$, $w_{n,k}^*/w_{n,k}^0=\rho_{n,k}/\bar\rho_n$ with $\rho_{n,k}=\prod_{\ell\ne k}|\zeta_{n,k}^0-\zeta_{n,\ell}^0|/|\zeta_{n,k}-\zeta_{n,\ell}|$ and $\bar\rho_n=\sum_kw_{n,k}^0\rho_{n,k}$. By \cref{prop:zeros}(b),(c) and $|\zeta_{n,k}^0-\zeta_{n,\ell}^0|=2\mathsf c_n\sin\frac{x_k+x_\ell}2\sin\frac{|x_k-x_\ell|}2$, both node differences are comparable to ${|k-\ell|}m_{k\ell}/N^2$, so the factor at $\ell$ is $1+y_{k\ell}$, bounded away from $0$ and $\infty$, with $|y_{k\ell}|\le C{(\hat d_k^{-2}+\hat d_\ell^{-2}+(\hat d_k+\hat d_\ell)N^{-2})}/(|k-\ell|m_{k\ell})$. Let $k\le\bar n$. For $\ell\le\bar n$, $|k-\ell|m_{k\ell}=|k^2-\ell^2|$, and \eqref{eq:app-rhohyp} bounds these terms by $C(k^{-2}+N^{-2}\log n)$; for $\ell>\bar n$ and $\ell'=n+1-\ell$, $m_{k\ell}\ge n/2$ and $|k-\ell|=n+1-k-\ell'$, and these terms sum to ${O(n^{-1}k^{-2}\log n+n^{-2}\log n)}$. By reflection, $|\log \rho_{n,k}|\le C{(\hat d_k^{-2}+n^{-2}\log n)}$ for all $k$, and \cref{lem:aw-limit}(b) gives $|\bar\rho_n-1|\le C\sum_{k\le\bar n}n^{-1}(k/n)^{2\gamma}{(k^{-2}+n^{-2}\log n)}$ plus the same sum with $\gamma_\beta$, which is $O({(n^{-1-2\gamma}+n^{-1-2\gamma_\beta}+n^{-2})}\log n)=o(n^{-1})$, as $\gamma,\gamma_\beta>1/4$. Hence $|w_{n,k}^*/w_{n,k}^0-1|\le C\hat d_k^{-2}+o(n^{-1})$, with the last term independent of $k$. For fixed $k,\ell$ the factor tends to $(\tau_\ell-\tau_k)/(\sigma_\ell-\sigma_k)$, as $2N^2(1-\zeta_{n,\ell})\to\sigma_\ell$ (Mehler--Heine, proof of \cref{lem:spec}) and $2N^2(1-\zeta_{n,\ell}^0)\to\tau_\ell$; beyond $\ell=L$ the right-edge logarithms are $O_k(L^{-1})+O(n^{-2}\log n)$ and the opposite-edge ones $O_k(n^{-1}\log n)$. So $\rho_{n,k}\to\rho_k$ by \eqref{eq:norming-main}, and $w_{n,k}^*/w_{n,k}^0\to c_k/c_k^0$.

\emph{The two-edge Gram limit.} As the $\psi_{n,i}^0$ are orthonormal in the spectral measure of $J_n^0$, $(B_n)_{ij}=\sum_kT_k$ with $T_k=w_{n,k}^*\psi_{n,i}^0(\zeta_{n,k})\psi_{n,j}^0(\zeta_{n,k})-w_{n,k}^0\psi_{n,i}^0(\zeta_{n,k}^0)\psi_{n,j}^0(\zeta_{n,k}^0)$; let $i,j\in I_n$. For $k\le\bar n$ write $\psi_i=\psi_{n,i}^0$ and
\[
 \begin{aligned}
 T_k={}&(w_{n,k}^\ast-w_{n,k}^0)\psi_i(\zeta_{n,k})\psi_j(\zeta_{n,k})
 +w_{n,k}^0[\psi_i(\zeta_{n,k})-\psi_i(\zeta_{n,k}^0)]\psi_j(\zeta_{n,k})\\
 &+w_{n,k}^0\psi_i(\zeta_{n,k}^0)[\psi_j(\zeta_{n,k})-\psi_j(\zeta_{n,k}^0)].
 \end{aligned}
\]
By the weight-ratio bound and \cref{lem:aw-limit}(b), the first term is at most $(C\hat d_k^{-2}+o(n^{-1}))/n$; by the mean value theorem, \cref{lem:aw-limit}(b) and $|\zeta_{n,k}-\zeta_{n,k}^0|\le C(N^{-2}\hat d_k^{-2}+N^{-4}\hat d_k)$ (\cref{prop:zeros}(b)), the other two are at most $C(\hat d_k^{-3}+n^{-2})/n$. So $n|T_k|\le C\hat d_k^{-2}+o(n^{-1})$, uniformly. The reflection identities of \cref{app:aw} give $T_{n+1-k}(\alpha,\beta)=(-1)^{i+j}T_k(\beta,\alpha)$, which covers the left-edge nodes. For each fixed $k\le\bar n$, \cref{lem:aw-limit}(a) at $x_n=\zeta_{n,k}$, $z=\sigma_k$ and at $x_n=\zeta_{n,k}^0$, $z=\tau_k$, with $w_{n,k}^*/w_{n,k}^0\to\rho_k$, gives $nT_k\to F_{\alpha,k}(t_i,t_j)$, the $k$th summand of $F_\alpha$, uniformly in $i,j\in I_n$, and the node $n+1-k$ gives $(-1)^{i+j}F_{\beta,k}(t_i,t_j)$. As at most two nodes share a value of $\hat d_k$, $\sum_{\hat d_k>L}n|T_k|\le2C/L+o(1)$, and \cref{lem:recon-data}(b) bounds the tails of $F_\alpha$ and $F_\beta$ in the same way; the $2L$ remaining nodes converge termwise, which gives \eqref{eq:gram-limit}.
\end{proof}

\subsection{Discrete Gel'fand--Levitan stability}\label{app:dgl}

\begin{proof}[Proof of \cref{lem:dgl-stability}]\refstepcounter{prooflink}\label{proof:lem:dgl-stability}
By \cref{prop:reconstruction} for $\alpha$ and $\beta$, $F_\alpha,F_\beta$ are continuous on $[0,1/2]^2$, $K_\alpha,K_\beta$ on the closed triangle, and the sections at $1/2$ are at least $\nu_*$. Constants depend on these kernels and on $\nu_*$; $o(1)$ tends to zero uniformly in all indices and in $v$. Changing the arguments of $F_\alpha,F_\beta,K_\alpha,K_\beta$ by at most $4/n$ changes their values by $o(1)$, and $|B_{ij}|\le C/n$.

\emph{Riemann and alternating sums.} If $m\le n/2+1$ and $|Y|\le A_0$ on $[0,t_m]$, $|Y(r)-Y(r')|\le A_1$ for $|r-r'|\le1/n$, then, comparing each term with the integral over $[t_\ell,t_{\ell+1}]$ and pairing the terms $\ell=2p,2p+1$,
\begin{equation}\label{eq:app-alternating}
 \Bigl|\frac1n\sum_{\ell<m}Y(t_\ell)-\int_0^{t_m}Y(r)\dd r\Bigr|\le A_1,\qquad
 \Bigl|\frac1n\sum_{\ell<m}(-1)^\ell Y(t_\ell)\Bigr|\le\frac{A_1}2+\frac{A_0}n.
\end{equation}

\emph{(a)} Let $v\in\R^{I_n}$, padded by $v_{\lfloor n/2\rfloor+1}=0$ if $\lfloor n/2\rfloor$ is even, so that its indices split into pairs $\{2\ell,2\ell+1\}$, $0\le\ell\le\ell_n$, $2\ell_n\le\lfloor n/2\rfloor$. Put $v_\ell^\pm=v_{2\ell}\pm v_{2\ell+1}$ and let $S_\pm v$ equal $\sqrt{n+4}\,v_\ell^\pm/2$ on $[2\ell/(n+4),(2\ell+2)/(n+4))$ and zero elsewhere; these cells lie in $[0,1/2]$, and $\nrm{S_+v}_2^2+\nrm{S_-v}_2^2=\nrm v^2$. By Cauchy--Schwarz, $n^{-1}(\sum_i|v_i|)^2\le\nrm v^2$ and ${(n+4)}^{-1}(\sum_\ell|v_\ell^\pm|)^2\le\frac12\sum_\ell(v_\ell^\pm)^2$. So, up to $o(1)\nrm v^2$: $\sum_{i,j}B_{ij}v_iv_j$ equals $n^{-1}\sum_{i,j}[F_\alpha(t_i,t_j)+(-1)^{i+j}F_\beta(t_i,t_j)]v_iv_j$ by hypothesis; replacing $(t_i,t_j)$ by $(t_{2\ell},t_{2\ell'})$ on pairs $\ell,\ell'$ turns this into $n^{-1}\sum_{\ell,\ell'}[F_\alpha(t_{2\ell},t_{2\ell'})v_\ell^+v_{\ell'}^++F_\beta(t_{2\ell},t_{2\ell'})v_\ell^-v_{\ell'}^-]$; and as each point of the $\ell$th cell is within $4/n$ of $t_{2\ell}$, this is $\ip{\cF_{\alpha,1/2}S_+v}{S_+v}+\ip{\cF_{\beta,1/2}S_-v}{S_-v}$. Hence $\ip{(I+B)v}{v}\ge\nu_*\nrm v^2-o(1)\nrm v^2\ge\frac12\nu_*\nrm v^2$ for large $n$.

Every leading principal section of $I+B$, on $0,\ldots,i-1$ with $i\in I_n$, inherits this bound. With $B_<$ this section of $B$ and $B_{i,<}$ the part of row $i$ before the diagonal, $c_{i,<}=(c_{ij})_{j<i}=-B_{i,<}(I+B_<)^{-1}$ uniquely solves the first relation of \eqref{eq:dgl}, and $\Psi_i=1+B_{ii}-B_{i,<}{(I+B_<)}^{-1}B_{i,<}^\top\ge\nu_*/2$ is a Schur complement. As $\nrm{(I+B_<)^{-1}}\le2/\nu_*$ and $\nrm{B_{i,<}}\le Cn^{-1/2}$, $\nrm{c_{i,<}}\le Cn^{-1/2}$, so $\sum_{j<i}|c_{ij}|\le C$, $|\Psi_i-1|\le C/n$, and, by \eqref{eq:dgl}, $|c_{ij}|\le C/n$.

\emph{(b)} Let $x_{ij}=nc_{ij}-K_\alpha(t_i,t_j)-(-1)^{i+j}K_\beta(t_i,t_j)$, $j<i$. By \eqref{eq:dgl}, $x_{ij}+\sum_{\ell<i}x_{i\ell}B_{\ell j}=-r_{ij}$ with $r_{ij}=K_\alpha(t_i,t_j)+(-1)^{i+j}K_\beta(t_i,t_j)+nB_{ij}+n^{-1}\sum_{\ell<i}{\bigl(K_\alpha(t_i,t_\ell)+(-1)^{i+\ell}K_\beta(t_i,t_\ell)\bigr)}nB_{\ell j}$. Replacing $nB_{\ell j}$ by $F_\alpha(t_\ell,t_j)+(-1)^{\ell+j}F_\beta(t_\ell,t_j)$ changes $r_{ij}$ by $o(1)$ and leaves Riemann sums of $K_\alpha F_\alpha$, $(-1)^{i+j}K_\beta F_\beta$ and alternating sums of $K_\alpha F_\beta$, $K_\beta F_\alpha$; by \eqref{eq:app-alternating} and \eqref{eq:GL} for $K_\alpha,K_\beta$, $\nrm r_\infty=o(1)$. As $x_{i,<}(I+B_<)=-r_{i,<}$, $\nrm{x_{i,<}}\le(2/\nu_*)\sqrt n\nrm r_\infty$ and $|x_{ij}|\le|r_{ij}|+(C/n)\sqrt n\nrm{x_{i,<}}\le C\nrm r_\infty$.

\emph{(c)} By (a) and (b), $\sum_{j<i}c_{ij}y_n(j)=n^{-1}\sum_{j<i}{\bigl(K_\alpha(t_i,t_j)+(-1)^{i+j}K_\beta(t_i,t_j)\bigr)}y(t_j)+o(1)$, which is $\int_0^{t_i}K_\alpha(t_i,t')y(t')\dd t'+o(1)$ by \eqref{eq:app-alternating}; with $y_n(i)=y(t_i)+o(1)$ and $\Psi_i^{-1/2}=1+O(n^{-1})$ this is (c).
\end{proof}

\subsection{Finite waves}\label{app:finite-waves}

\begin{proof}[Proof of \cref{prop:finite-limit}]\refstepcounter{prooflink}\label{proof:prop:finite-limit}
By \cref{lem:gram-data}, \cref{lem:dgl-stability} applies to the restriction of $B_n$ to $I_n$, which alone determines $c_{n,ij}$ and $\Psi_{n,i}$ for $i\in I_n$.

\emph{(a)} Fix $k$ and put $y_n(j)=\sqrt{nw_{n,k}^*}\,\psi_{n,j}^0(\zeta_{n,k})$. As $2n^2(1-\zeta_{n,k})\to\sigma_k$ (Mehler--Heine, proof of \cref{lem:spec}), \cref{lem:aw-limit}(a) and $w_{n,k}^*/w_{n,k}^0\to\rho_k$ give $\sup_{j\in I_n}{|y_n(j)-\sqrt{c_k}f(t_j,\sigma_k)|}\to0$. By \eqref{eq:eigvec} and \eqref{eq:cholesky}, $\sqrt n\varphi_{n,k}^*(i)=\Psi_{n,i}^{-1/2}{\bigl(y_n(i)+\sum_{j<i}c_{n,ij}y_n(j)\bigr)}$, so \cref{lem:dgl-stability}(c) and \eqref{eq:GL} give $\sqrt n\varphi_{n,k}^*(i)-\upsilon_k(t_i)\to0$ uniformly in $i\in I_n$. For $i\notin I_n$, $\varphi_{n,k}^*(i)=(-1)^{k-1}\varphi_{n,k}^*(n-1-i)$, $\upsilon_k(1-t)=(-1)^{k-1}\upsilon_k(t)$ and $|(n-1-i)/n-(1-i/n)|=1/n$, so the uniform continuity of $\upsilon_k$ covers all $i$.

\emph{(b)} By the reflection identities of \cref{app:aw} and \eqref{eq:eigvec}, $\varphi_{n,n+1-k}^*(\alpha,\beta)(i)=(-1)^i\varphi_{n,k}^*(\beta,\alpha)(i)$; with persymmetry it suffices to bound $\sqrt n|\varphi_{n,k}^*(i)|$ for large $n$, $k\le\bar n$ and $i\in I_n$, for all $\alpha,\beta>-1$. By \eqref{eq:eigvec} and \eqref{eq:cholesky}, $\sqrt n|\varphi_{n,k}^*(i)|\le\Psi_{n,i}^{-1/2}(w_{n,k}^*/w_{n,k}^0)^{1/2}\sqrt{nw_{n,k}^0}\,\bigl(|\psi_{n,i}^0(\zeta_{n,k})|+\sum_{j<i}|c_{n,ij}||\psi_{n,j}^0(\zeta_{n,k})|\bigr)\le C$ by \cref{lem:dgl-stability}(a), \cref{lem:gram-data} and \cref{lem:aw-limit}(b). Then \eqref{eq:eigvec}, \eqref{eq:energy} and the trace formula of \cref{ss:fiber} give $d_i(J_n^*)/n=\sum_kr_{n,k}\,n\varphi_{n,k}^*(i)^2\le C\sum_kr_{n,k}=Cn^{-2}p'(1)/p(1)=C(n+\alpha+\beta+1)/(2n(\alpha+1))$ for $p=P_n^{(\alpha,\beta)}$.
\end{proof}

\subsection{The Green coordinate}\label{app:green}

\begin{proof}[Proof of \cref{prop:green-coordinate}]\refstepcounter{prooflink}\label{proof:prop:green-coordinate}
Let $h_\pm$ be as in the statement. The operator $H_\alpha$ is that of~\cite[Theorem~9.6]{Tes09} with $p=r=1$, $q=V_\alpha$ and boundary functions $h_-$ near $0$ and $h_+$ near $1$, and $0$ is in its resolvent set, as $H_\alpha\ge\sigma_1>0$. Up to constant factors, $h_-$ is the only solution of $-h''+V_\alpha h=0$ that is square integrable near $0$ and satisfies the boundary condition there: for $\gamma<3/2$, $W(h,u_0)$ is constant and vanishes only for $h\in\R u_0$, and for $\gamma\ge3/2$ no other solution is square integrable near $0$ (\cref{app:reference}); likewise $h_+$ at $1$. So~\cite[Lemma~9.7, (9.28)]{Tes09} gives $G_\alpha(t,t')=h_-(t\wedge t')h_+(t\vee t')/W(h_+,h_-)$, the Wronskian being a nonzero constant.

\emph{Positivity.} The Green series gives $G_\alpha(t,t)=\sum_k\upsilon_k(t)^2/\sigma_k\ge0$. If $G_\alpha(t_0,t_0)=0$ for some $t_0\in(0,1)$, every $\upsilon_k(t_0)$ vanishes, so $G_\alpha(\cdot,t_0)\equiv0$; as $h_-$ has no zero near $0$ and $h_+$ none near $1$, the factorization gives $h_+(t_0)=h_-(t_0)=0$, hence $W(h_+,h_-)(t_0)=0$, which is impossible. So $h_-h_+/W(h_+,h_-)>0$ on $(0,1)$; $h_-,h_+$ have no zero there and are positive, $W(h_+,h_-)>0$, and $G_\alpha>0$ on $(0,1)^2$. Hence $x_\alpha=\tfrac12\log(h_-/h_+)+\text{constant}$ has derivative $1/\phi_\alpha$, which proves \eqref{eq:green-density-kernel}. The unitary map $f\mapsto\phi_\alpha^{-1/2}f\circ x_\alpha$ from $L^2(X_\alpha,\dd x)$ to $L^2((0,1),\dd t)$ conjugates the restriction of $\sK_{m_\alpha}$ to $2H_\alpha^{-1}$, and $\sK_{m_\alpha}$ vanishes on $L^2(\R\setminus X_\alpha,\dd x)$, so its nonzero spectrum is $\Lambda$. By \eqref{eq:Km-Am}, the nonzero eigenvalues of $A_{m_\alpha}$ are the simple numbers $\Lambda_k/2=\sigma_k^{-1}$, and $u\mapsto\sqrt{m_\alpha}\,u$ maps eigenvectors of $A_{m_\alpha}$ with eigenvalue $\mu>0$ onto those of $\sK_{m_\alpha}$ with eigenvalue $2\mu$. The conjugation sends $\sqrt{m_\alpha}\,e$ to $\phi_\alpha^{1/2}(e\circ x_\alpha)$, an eigenfunction of $H_\alpha^{-1}$ with eigenvalue $\mu=\sigma_k^{-1}$; so $\phi_\alpha^{1/2}(e\circ x_\alpha)=c\,\upsilon_k$ with $c^2=\int_\R m_\alpha e^2\dd x=\mu\nrm e_{H^1}^2=\sigma_k^{-1}$ for a unit eigenvector. The substitution $\dd x=\dd t/\phi_\alpha$ gives the three integrals, with $\int_0^1\phi_\alpha\dd t=2\tr H_\alpha^{-1}=M$.
\end{proof}

\endgroup

\section{Packing and the second moment}

\subsection{Operator model and convolution}\label{app:foundation}

\emph{Exponential Green coordinates.} Let $J$ be a Jacobi matrix with positive links $a_i$ and $\nrm J<1$, and $R=(I-J)^{-1}$. For $i\le j$ the cofactor formula gives $R_{ij}={a_{i+1}\cdots a_j\det(I-J)_{<i}\det(I-J)_{>j}/\det(I-J)}>0$, where $(I-J)_{<i}$ and $(I-J)_{>j}$ are the principal sections on the indices below $i$ and above $j$; hence $R_{ij}R_{j\ell}=R_{i\ell}R_{jj}$ for $i\le j\le\ell$, the single-pair form~\cite[Section~3, 4$^\circ$, p.~459]{GK37}, and $R_{i,i+1}^2<d_id_{i+1}$ as $R$ is positive definite. So $R_{ij}/\sqrt{d_id_j}$ is multiplicative along the chain, and, with points $X_0<\cdots<X_{n-1}$ unique up to translation,
\[
 R_{ij}=\sqrt{d_id_j}e^{-|X_i-X_j|},\qquad
 X_{i+1}-X_i=\tfrac12\log\frac{d_id_{i+1}}{R_{i,i+1}^2}>0 .
\]
We call the $X_i$ the exponential Green coordinates of $J$.

\emph{The operator model.} Equip $H^1(\R)$, whose elements we take continuous, with $\ip{u}{w}_{H^1}=\int_\R(u'w'+uw)\dd x$. Put $v_x(y)=2^{-1/2}e^{-|y-x|}$ and $(v\otimes w)u=\ip{u}{w}_{H^1}v$, and for real $f\in L^1(\R,\dd x)$ let $A_f=\frac12\int_\R f(x)(v_x\otimes v_x)\dd x$. Then
\begin{equation}\label{eq:features}
 \begin{gathered}
 \ip u{v_x}_{H^1}=\sqrt2u(x),\quad
 \ip{v_x}{v_y}_{H^1}=e^{-|x-y|},\quad \nrm{v_x-v_y}_{H^1}^2\le2|x-y|,\\
 \ip{A_f u}{w}_{H^1}=\int_\R fuw\dd x,\quad
 \nrm{A_f}\le\nrm{A_f}_1\le\tfrac12\nrm f_1,\quad \tr A_f=\tfrac12\int_\R f\dd x.
 \end{gathered}
\end{equation}
Integration by parts with $-v_x''+v_x=\sqrt2\delta_x$ gives the first relation, hence the next two; so $\nrm{v_x\otimes v_x}_1=1$ and $\nrm{v_x\otimes v_x-v_y\otimes v_y}_1\le2\nrm{v_x-v_y}_{H^1}$, $A_f$ is a Bochner integral in trace norm, and the first relation gives the second line. For a density $m$, the multiplication operator $\mathsf M_{\sqrt{2m}}$ is bounded from $H^1(\R)$ to $L^2(\R,\dd x)$, as $|u(x)|\le2^{-1/2}\nrm u_{H^1}$; the first line of \eqref{eq:features} gives $\mathsf M_{\sqrt{2m}}^*\mathsf M_{\sqrt{2m}}=2A_m$ and $\mathsf M_{\sqrt{2m}}^*h=\int_\R h(x)\sqrt{m(x)}\,v_x\dd x$, so $\mathsf M_{\sqrt{2m}}\mathsf M_{\sqrt{2m}}^*=\sK_m$. Hence $\sK_m$ and $2A_m$ are positive trace-class operators with the same nonzero eigenvalues and multiplicities~\cite[(1.3), p.~3]{Sim05}, the eigenvectors corresponding under $u\mapsto\sqrt m\,u$, and
\begin{equation}\label{eq:Km-Am}
 \lambda(\sK_m)=2\lambda(A_m),\qquad \tr\sK_m=\nrm m_1,\qquad T_2(m)=\tr\sK_m^2=4\tr A_m^2 .
\end{equation}

For real $f\in L^{3/2}(\R)$ let $A_f$ be the bounded operator with $\ip v{A_fw}=\int_\R fvw\dd x$, the operator of \eqref{eq:features} for integrable $f$; the form is bounded on $H^1(\R)$, as $\nrm v_6^6\le\nrm v_\infty^4\nrm v_2^2\le\frac14\nrm v_{H^1}^6$.

\begin{lemma}[Density trace ideal]\label{lem:density-trace-ideal}
For real $f\in L^{3/2}(\R)$, $\nrm{A_f}_{\mathfrak S_{3/2}}\le\pi^{-2/3}\nrm f_{3/2}$, with $\tr A_f^{3/2}\le\pi^{-1}\int_\R f^{3/2}\dd x$ if $f\ge0$, and
\begin{equation}\label{eq:density-HS}
 \nrm{A_f}_{\mathfrak S_2}^2=\tfrac14\int_\R\int_\R f(x)e^{-2|x-x'|}f(x')\dd x\dd x'.
\end{equation}
In particular $T_2(m)=4\tr A_m^2=4\sum_n\mu_n(m)^2$ for every $m\ge0$ in $L^{3/2}(\R)$.
\end{lemma}
\begin{proof}
The map $U=(1-\partial_x^2)^{1/2}$ is unitary from $H^1(\R)$ onto $L^2(\R)$, with inverse $B_0=b(-\rI\partial_x)$, $b(\xi)=(1+\xi^2)^{-1/2}$, and $UA_fU^{-1}=Y^*\mathsf M_{\operatorname{sgn}f}Y$ for $Y=\mathsf M_{|f|^{1/2}}B_0$, as $\ip{Uv}{Y^*\mathsf M_{\operatorname{sgn}f}YUw}_{L^2}=\int_\R fvw\dd x$. The Kato--Seiler--Simon inequality~\cite[Theorem~4.1, (4.4), p.~37]{Sim05} with $p=3$ in dimension one gives $\nrm Y_{\mathfrak S_3}^3\le(2\pi)^{-1}\int_\R|f|^{3/2}\dd x\int_\R{(1+\xi^2)}^{-3/2}\dd\xi=\pi^{-1}\int_\R|f|^{3/2}\dd x$; H\"older's inequality~\cite[Theorem~2.8, (2.5b), p.~21]{Sim05} gives the norm bound, and $\tr A_f^{3/2}=\nrm Y_{\mathfrak S_3}^3$ for $f\ge0$. By~\cite[Corollary~3.8, p.~35]{Sim05}, $\nrm{A_f}_{\mathfrak S_2}^2=\tr X^2$ for $X=\mathsf M_{\operatorname{sgn}f}YY^*$, whose kernel $\frac12\operatorname{sgn}f(x)|f(x)|^{1/2}e^{-|x-x'|}|f(x')|^{1/2}$ ($B_0^2=\frac12e^{-|\cdot|}*$~\cite[Theorem~6.23(vi) and (8), p.~164]{LL01}) is square integrable by Young's inequality $\nrm{e^{-2|\cdot|}*|f|}_3\le\nrm{e^{-2|\cdot|}}_{3/2}\nrm f_{3/2}$; and~\cite[Theorem~2.11, (2.7), p.~23]{Sim05}, polarized, gives $\tr X^2=\int\!\!\int X(x,x')X(x',x)\dd x\dd x'$, which is \eqref{eq:density-HS}.
\end{proof}

\emph{Convolution.} For integrable $h$ put $\Xi=e^{-2|\cdot|}*h=\Xi_-+\Xi_+$, $\Xi_\mp(x)=\int_0^\infty e^{-2v}h(x\mp v)\dd v$. As $\Xi_\mp'=\mp2\Xi_\mp\pm h$, $\Xi$ is $C^1$, and $\Xi'=2(\Xi_+-\Xi_-)$ is absolutely continuous with $\Xi''=4\Xi-4h$; $\Xi$ and $\Xi'$ are bounded by $2\nrm h_1$, integrable, and vanish at infinity by dominated convergence.

\subsection{Packing}\label{app:packing}

\begin{proof}[Proof of \Cref{prop:packing}]\refstepcounter{prooflink}\label{proof:prop:packing}
\emph{Centering lift.} Put $R=(I-J)^{-1}$ and $d_i=R_{ii}$. As $\Sigma=(I+J)/2$ is tridiagonal with $0\prec\Sigma\prec I$, its Cholesky factor $\Sigma=BB^\top$ is lower bidiagonal, with positive diagonal and subdiagonal $B_{i+1,i}=J_{i,i+1}/(2B_{ii})>0$. The symmetric $\widehat J$ on $0,\ldots,2n-1$ with $\widehat J_{2i,2j+1}=B_{ij}$ and zero equal-parity entries is tridiagonal, with zero diagonal and positive links $\widehat J_{2i,2i+1}=B_{ii}$, $\widehat J_{2i+1,2i+2}=B_{i+1,i}$. Its square is $BB^\top\oplus B^\top B$ in the parity blocks, so $\nrm{\widehat J}<1$; and $(I-\widehat J)(u,v)=(f,0)$ means $v=B^\top u$ and $(I-\Sigma)u=f$, so, as $I-\Sigma=(I-J)/2$, $Q=(I-\widehat J)^{-1}$ has $Q_{2i,2j}=2R_{ij}$.

\emph{Coordinates of the lift.} Let $x_0=0<x_1<\cdots<x_{2n-1}$ be the exponential Green coordinates of $\widehat J$ (\cref{app:foundation}): $Q_{k\ell}=\sqrt{D_kD_\ell}e^{-|x_k-x_\ell|}$ with $D_k=Q_{kk}$. Put $t_k=\widehat J_{k,k+1}Q_{k,k+1}$ for $0\le k\le2n-2$, and $t_{-1}=t_{2n-1}=0$. Deleting the indices $k,k+1$ from $I-\widehat J$ leaves two blocks coupled only to $k$ and to $k+1$, respectively, so the Schur complement of $I-\widehat J$ on $\{k,k+1\}$ is positive definite with off-diagonal entry $-\widehat J_{k,k+1}$, and its inverse is $Q_{k:k+1}$. Hence $t_k>0$ and $D_kD_{k+1}-Q_{k,k+1}^2=Q_{k,k+1}/\widehat J_{k,k+1}$, that is, $e^{-2(x_{k+1}-x_k)}=t_k/(1+t_k)$, or $\coth(x_{k+1}-x_k)=1+2t_k$; and the diagonal of $(I-\widehat J)Q=I$ gives $D_k=1+t_{k-1}+t_k$.

\emph{Intervals.} Put $y_i=x_{2i}$. As $Q_{2i,2j}=2R_{ij}$, $d_i=(1+t_{2i-1}+t_{2i})/2$ and $R_{ij}=\sqrt{d_id_j}\,e^{-|y_i-y_j|}$. Let $Z_i$ extend from $y_i$ by $h_i^-=(1+2t_{2i})/(4d_i^2)$ to the left and by $h_i^+=(1+2t_{2i-1})/(4d_i^2)$ to the right, so that $|Z_i|=1/d_i$. As $16d_i^2=(2+2t_{2i-1}+2t_{2i})^2\ge4(1+2t_{2i-1})(1+2t_{2i})$, $h_i^-\le1/(1+2t_{2i-1})=\tanh(x_{2i}-x_{2i-1})\le x_{2i}-x_{2i-1}$ for $i\ge1$, and $h_i^+\le1/(1+2t_{2i})\le x_{2i+1}-x_{2i}$. Thus $Z_0\subseteq(-\infty,x_1]$ and $Z_i\subseteq[x_{2i-1},x_{2i+1}]$, $i\ge1$, have disjoint interiors.

\emph{Integrals and spectral error.} The density $m_J$ has mass $\sum_in^{-2}d_i^2|Z_i|=n^{-2}\tr R=M_J$ and energy $\sum_in^{-3}d_i^3|Z_i|=n^{-3}\Energy(J)$. By \eqref{eq:features}, the vectors $n^{-1}\sqrt{d_i}\,v_{y_i}$ have the Gram matrix $n^{-2}R$, so $X=\sum_i(d_i/n^2)v_{y_i}\otimes v_{y_i}$ has the nonzero eigenvalues of $n^{-2}R$, with multiplicities. As $2A_{m_J}=\sum_in^{-2}d_i^2\int_{Z_i}v_x\otimes v_x\dd x$, the bound $\nrm{v_x\otimes v_x-v_{y_i}\otimes v_{y_i}}_1\le2\sqrt{2|x-y_i|}$, $\int_{Z_i}|x-y_i|\dd x\le|Z_i|^2/2=1/(2d_i^2)$ and Cauchy--Schwarz, first on $Z_i$ and then over $i$, give $\nrm{2A_{m_J}-X}_1\le2n^{-2}\sum_i\sqrt{d_i}\le2n^{-2}(n\sum_id_i)^{1/2}=2\sqrt{M_J/n}$. As the ordered eigenvalues of two positive compact operators differ in $\ell^1$ by at most the trace norm of their difference~\cite[Theorem~1.20(a) and (1.22), pp.~13--14]{Sim05} ($p=1$), \eqref{eq:Km-Am} gives the last relation of \eqref{eq:packing-main}.
\end{proof}

\subsection{The sharp second-moment inequality}\label{app:moment}

Write $\nrm w_A^2=\int_\R(w'^2+4w^2)\dd x$ on $H^1(\R)$ and $S=4/C_\mathrm{SN}=6(16/15)^{1/3}$. For real $w\in H^1(\R)$ let $(\mathcal Tw)(y)=|y|^{-2}w(\log|y|)$, $y\in\R^6\setminus\{0\}$, be the Emden--Fowler map. With $t=\log|y|$, $\partial_{|y|}\mathcal Tw=|y|^{-3}(w'-2w)$, so, as $|S^5|=\pi^3$ and $\int_\R(w^2)'\dd t=0$,
\begin{equation}\label{eq:emden-fowler}
 \int_{\R^6}|\nabla\mathcal Tw|^2\dd y=\pi^3\nrm w_A^2,\qquad\int_{\R^6}|\mathcal Tw|^3\dd y=\pi^3\nrm w_3^3 .
\end{equation}
As $\mathcal T$ maps $C_c^\infty(\R)$ into $C_c^\infty(\R^6\setminus\{0\})$ and $\nrm\cdot_A$ is equivalent to the norm of $H^1(\R)$, by density $\mathcal Tw$ belongs to the space $D^1(\R^6)$ of~\cite[Section~8.2, p.~201]{LL01} and \eqref{eq:emden-fowler} holds for every real $w\in H^1(\R)$. As $4(1+r^2)^{-2}=r^{-2}\sech^2\log r$,
\begin{equation}\label{eq:emden-fowler-bubble}
 \mathcal T\bigl(b\sech^2(\cdot-x_0)\bigr)(y)=\frac{4be^{2x_0}}{(e^{2x_0}+|y|^2)^2}\qquad(b,x_0\in\R).
\end{equation}

\begin{lemma}[Sharp Gagliardo--Nirenberg inequality]\label{lem:sharp-GN}
Every real $w\in H^1(\R)$ satisfies
\begin{equation}\label{eq:sharp-GN}
 \nrm w_A^2\ge S\nrm w_3^2,
\end{equation}
and equality holds if and only if $w=b\sech^2(\cdot-x_0)$ with $b,x_0\in\R$.
\end{lemma}
\begin{proof}
By~\cite[Theorem~8.3, (1)--(2), p.~202]{LL01} with $n=6$, $q=3$ and $|S^6|=16\pi^3/15$, every $f\in D^1(\R^6)$ satisfies $\nrm{\nabla f}_2^2\ge\pi S\nrm f_3^2$, with equality if and only if $f$ is a multiple of $(\mu^2+|y-a|^2)^{-2}$, $\mu>0$, $a\in\R^6$. For $f=\mathcal Tw$, \eqref{eq:emden-fowler} turns this into \eqref{eq:sharp-GN}. If $w\ne0$ gives equality, then $\mathcal Tw$ is such a multiple and radial, so $a=0$, and \eqref{eq:emden-fowler-bubble} gives $w=b\sech^2(\cdot-\log\mu)$; conversely these $w$ give equality.
\end{proof}

For a nonnegative $m\in L^{3/2}(\R)$ put $\Xi=e^{-2|\cdot|}*m$, so that $T_2(m)=\int_\R m\Xi\dd x\in[0,\infty]$ by Tonelli's theorem. If $m$ is also integrable, then $-\Xi''+4\Xi=4m$, with $\Xi,\Xi'$ integrable, bounded and vanishing at infinity (\cref{app:foundation}); integration by parts, H\"older's inequality and \eqref{eq:sharp-GN} give
\begin{equation}\label{eq:moment-chain}
 \nrm{\Xi}_A^2=4T_2(m),\quad
 T_2(m)=\int_\R m\Xi\dd x\le\nrm m_{3/2}\nrm{\Xi}_3,\quad
 \nrm{\Xi}_3^2\le C_\mathrm{SN}T_2(m),
\end{equation}
hence $T_2(m)\le C_\mathrm{SN}\nrm m_{3/2}^2=C_\mathrm{SN}E(m)^{4/3}$, which is \eqref{eq:sharp-main}. For general $m$, the truncations $m_R=\min\{m,R\}\ind_{[-R,R]}$ increase to $m$, and monotone convergence gives \eqref{eq:sharp-main}. For $R>R'$, $\nrm{\Xi_R-\Xi_{R'}}_A^2=4T_2(m_R-m_{R'})\le4T_2(m_R)-4T_2(m_{R'})$, the cross term being nonnegative, and $T_2(m_R)$ increases to the finite $T_2(m)$; so $\Xi_R$ converges to $\Xi$ in $H^1(\R)$ and uniformly, and \eqref{eq:moment-chain} holds for every nonnegative $m\in L^{3/2}(\R)$.

If $m\ne0$ gives equality in \eqref{eq:sharp-main}, both inequalities of \eqref{eq:moment-chain} are equalities, so $m$ is a positive multiple of $\Xi^2$~\cite[Theorem~2.3(iia), pp.~45--46]{LL01} and $\Xi=b\sech^2(\cdot-x_0)$ by \cref{lem:sharp-GN}: $m=c\sech^4(\cdot-x_0)$. Conversely $(-\partial_x^2+4)\sech^2=6\sech^4$ and $e^{-2|\cdot|}*=4(-\partial_x^2+4)^{-1}$~\cite[Theorem~6.23(vi) and (8), p.~164]{LL01} give $e^{-2|\cdot|}*\sech^4=\tfrac23\sech^2$, an optimizer of \eqref{eq:sharp-GN} with square proportional to $\sech^4$; so these $m$ give equality.
\section{Proof of the key estimate}\label{app:key}

Throughout, $|s|<r_K$, where $r_K\in(0,1/8]$ is small enough for the finitely many smallness conditions below, and $c,C$ depend only on $r_K$. We write $\gamma=1+s/2$, $\nu=\gamma-\frac12$, $c_0=-s(1+s)$, $c_\gamma=(2\gamma-1)^{-1}$, $\varpi_n=\pi(n-1+\gamma)$, $\tau_n=\varpi_n^2+c_0$, $k_n=j_{\alpha,n}$, $\sigma_n=k_n^2$, $\mu_n=\sigma_n^{-1}$, $\delta_n=\sigma_n-\tau_n$, $\rho_n=c_n/c_n^0$, $f_n(t,z)=\sqrt{c_n^0}f(t,z)$, $f_n=f_n(\cdot,\tau_n)$ and $h_{1/4}(v)=\min(v^{-1/4},v^{-1})$.

\subsection{Levels and reference waves}\label{ss:key-waves}

\begin{lemma}[Levels]\label{lem:levels}
Let $|s|\le\frac18$. There are absolute constants $0<c_L\le C_L$ such that for $n\ge1$ and $1\le k<l$
\begin{gather}
 |k_n-\varpi_n|\le\frac{C|s|}n,\qquad|\delta_n|\le\frac{C|s|}{n^2},\qquad2n\le k_n\le4n,\qquad5\le\frac{\sigma_l-\sigma_k}{l^2-k^2}\le14,\label{eq:levels-shift}\\
 c_L\bigl(k^{-2}-l^{-2}\bigr)\le\mu_k-\mu_l\le C_L\bigl(k^{-2}-l^{-2}\bigr)\quad\text{also for }l=\infty,\ \mu_\infty=\infty^{-2}=0.\label{eq:levels-mu}
\end{gather}
\end{lemma}

\begin{proof}
The Bessel phase $\theta_\alpha$ of the proof of \cref{prop:zeros} satisfies $\theta_\alpha(k_n)=(n-\frac12)\pi$. For $0<x\le2$ the series~\cite[(10.2.2)]{DLMF} of $(x/2)^{-\alpha}J_\alpha(x)$ alternates with decreasing terms, so $k_1>2$. By~\cite[(10.18.18)]{DLMF} and the remainder bound stated after~\cite[(10.18.21)]{DLMF} ($|\alpha|\le\frac32$), $\theta_\alpha(x)=x-(\frac\alpha2+\frac14)\pi-c_0/(2x)+R(x)$ with $|R(x)|\le|(4\alpha^2-1)(4\alpha^2-25)|/(384x^3)\le|c_0|/(3x^3)$, as $4\alpha^2-1=-4c_0$. As $\varpi_n-(\frac\alpha2+\frac14)\pi=(n-\frac12)\pi$, $x=k_n$ gives $k_n-\varpi_n=c_0/(2k_n)-R(k_n)$ and $\delta_n=-2k_nR(k_n)-(k_n-\varpi_n)^2$. As $k_n>2$ and $|c_0|\le9/64$, $|k_n-\varpi_n|<\frac18$; with $|\varpi_n-\pi n|\le\pi/16$ this gives $2n\le k_n\le4n$, then the first two bounds of \eqref{eq:levels-shift}, and $(\pi-\frac14)(l-k)\le k_l-k_k\le(\pi+\frac14)(l-k)$, hence the last. Finally $\mu_k-\mu_l=(\sigma_l-\sigma_k)\mu_k\mu_l$ and $4k^2\le\sigma_k\le16k^2$ give \eqref{eq:levels-mu}.
\end{proof}

By Schur's test with weights $n^{-1/2}$, $t^{-1/2}$ ($\sum_nh_{1/4}(nt)n^{-1/2}\le Ct^{-1/2}$, $\int_0^{1/2}h_{1/4}(nt)t^{-1/2}\dd t\le Cn^{-1/2}$; split at $nt=1$), every sequence $b$ satisfies the \emph{Schur bound} $\nrm{\sum_nb_nh_{1/4}(nt)}_{L^2(0,1/2)}\le C\nrm b_2$.

\begin{lemma}[Reference waves]\label{lem:wave-expansion}
There are $c,C>0$ such that the following holds for $n\ge1$, $0<t\le\frac12$ and $|\gamma-1|\le\frac1{16}$. Let either (I) $\gamma$ be real and $|z-\tau_n|\le cn$, or (II) $\gamma$ be complex and $z=\tau_n$, with $f$ defined by \eqref{eq:f} (real logarithms of positive bases) and $c_n^0=(2\int_0^{1/2}f(t,\tau_n)^2\dd t)^{-1}$. Let $\omega=\sqrt{z-c_0}$, $\Re\omega>0$, $\theta_t=\omega t-\frac\pi2(\gamma-1)$, and $\mathcal A_n(\omega)=(c_n^0)^{1/2}2^{\frac12-\gamma}\Gamma(2\gamma)/(\Gamma(\gamma)\omega^\gamma)$ (any square root in case (II)), $\mathcal A_n=\mathcal A_n(\varpi_n)$.
\begin{enumerate}[(a)]
\item $|\mathcal A_n(\omega)|\le C$; for $nt\ge1$, $f_n(t,z)=\sqrt2\,\mathcal A_n(\omega)\sin\theta_t+R_n(t,z)$ with $|\partial_t^jR_n|\le Cn^j(nt)^{-1}$ $(j\le2)$, and for $nt\le1$, $|\partial_t^jf_n|\le Cn^j(nt)^{\Re\gamma-j}$ $(j\le2)$; in case (I), on $|z-\tau_n|\le cn/2$, each $z$-derivative divides these bounds by $n$.
\item $|\mathcal A_n^2-1|\le C(1+\log n)/n$ and, with $\theta_n=\varpi_nt-\frac\pi2(\gamma-1)$,
\begin{equation}\label{eq:wave-square}
 n^{-j}\bigl|\partial_t^j\bigl(c_n^0f(t,\tau_n)^2-2\mathcal A_n^2\sin^2\theta_n\bigr)\bigr|\le Ch_{1/4}(nt)\qquad(j=0;\ j\le2\text{ in case (I)}).
\end{equation}
\item In case (I), for $|z_n-\tau_n|\le cn$,
\[
 \nrm{\textstyle\sum a_nf_n(\cdot,z_n)}_{L^2(0,1/2)}\le C\nrm a_2,\qquad\nrm{\textstyle\sum a_nf_n(\cdot,z_n)^2}_{H^2(0,1/2)}\le C\nrm{(n^2a_n)}_2;
\]
and, dually, $\sum_n|\int_0^{1/2}vf_n(\cdot,z_n)\dd t|^2\le C\nrm v_2^2$.
\item At $\gamma=1$, $c_n^0f(t,\tau_n)^2=2\sin^2\pi nt$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Norming constants.} For real $\gamma$, $c_n^0$ is that of \eqref{eq:norming-main} by the reflection parity in \eqref{eq:reference-norm}, so $c_n^0=(n-1+\gamma)\Gamma(n-1+2\gamma)/(A(\gamma)\Gamma(n))$, hence for complex $\gamma$ by the identity theorem, as \eqref{eq:f} and \eqref{eq:app-fresc} define $f$ holomorphic in $\gamma$ and locally bounded, and $A(\gamma)\ne0$. H\"older's inequality in Euler's integral gives $\Gamma(n+a)\le n^a\Gamma(n)$, $0\le a\le1$, and $|\Gamma(w)|\le\Gamma(\Re w)$; with $\Gamma(w+1)=w\Gamma(w)$ and $2\Re\gamma-1\in[\frac78,\frac98]$ this gives $|c_n^0|\le Cn^{2\Re\gamma}$.

\emph{Endpoint integrals.} Let $I_t(\Omega)$, $\Omega=t\omega$, be the integral in \eqref{eq:app-fresc}. With $\chi_0\in C^\infty[0,1]$, $\chi_0=1$ on $[0,\frac13]$, $\chi_0(v)+\chi_0(1-v)=1$, the symmetry $v\mapsto1-v$ gives $I_t(\Omega)=\sum_\pm e^{\pm\rI\Omega}\Phi_t(\pm2\Omega)$, $\Phi_t(x)=\int_0^1v^{\gamma-1}g_t(v)e^{-\rI xv}\dd v$, with $g_t=\chi_0(1-v)^{\gamma-1}w_t$ extended by zero; its derivatives are bounded uniformly, and $g_t(0)=\operatorname{sinc}(\pi t)^{\gamma-1}$. For $|\Im x|\le b$, $|x|\ge1$, $\Re x\ne0$,
\begin{equation}\label{eq:endpoint-one-term}
 \Phi_t(x)=g_t(0)\Gamma(\gamma)(\rI x)^{-\gamma}+E_t(x),\qquad|\partial_t^i\partial_x^lE_t(x)|\le C_b|x|^{-\Re\gamma-1-l}\quad(i,l\le2).
\end{equation}
With $b_1=2b+2$ write $g_t=g_t(0)e^{-b_1v}+vq_t$, $q_t$ smooth and $O(e^{-b_1v})$ with its derivatives for $v\ge\frac23$. Euler's integral gives $\Gamma(\gamma)(b_1+\rI x)^{-\gamma}$ for the first part, and $(b_1+\rI x)^{-\gamma}-(\rI x)^{-\gamma}=-\gamma\int_0^{b_1}(u+\rI x)^{-\gamma-1}\dd u$ for $|x|\ge2b_1$ (for $|x|\le2b_1$ all terms are bounded), so $E_t(x)=g_t(0)\Gamma(\gamma)[(b_1+\rI x)^{-\gamma}-(\rI x)^{-\gamma}]+\int_0^\infty v^\gamma q_t(v)e^{-\rI xv}\dd v$ with the bracket $O(|x|^{-\Re\gamma-1})$. In $\int_0^\infty v^\gamma q_te^{-\rI xv}\dd v$ the part with a cutoff $\chi_1(|x|v)$, $\chi_1=1$ on $[0,1]$, $0$ on $[2,\infty)$, is $O(|x|^{-\Re\gamma-1})$, and five integrations by parts in the rest give $O(|x|^{-5}(|x|^{4-\Re\gamma}+1))$, as $|e^{-\rI xv}|\le e^{bv}$. An $x$-derivative inserts $-\rI v$; $t$-derivatives act on $g_t(0)$ and $q_t$.

\emph{The wave.} For $c$ small, $\omega-\varpi_n=(z-\tau_n)/(\omega+\varpi_n)$ is bounded, so $|\Im\omega|\le b$ and $c'n\le|\omega|\le C'n$. As $\Re\Omega>0$, $(\pm2\rI\Omega)^{-\gamma}=(2\Omega)^{-\gamma}e^{\mp\rI\pi\gamma/2}$ and $\Omega-\frac\pi2\gamma=\theta_t-\frac\pi2$; so \eqref{eq:endpoint-one-term} and the prefactor of \eqref{eq:app-fresc} give, for $|t\omega|\ge\frac12$,
\[
 f=L+E_n,\qquad L=\frac{2^{1-\gamma}\Gamma(2\gamma)\sin\theta_t}{\Gamma(\gamma)\omega^\gamma},\qquad
 E_n=\frac{\Gamma(2\gamma)t^\gamma\operatorname{sinc}(\pi t)^{1-\gamma}}{\Gamma(\gamma)^2}\sum_\pm e^{\pm\rI t\omega}E_t(\pm2t\omega),
\]
$c_n^0L^2=2\mathcal A_n(\omega)^2\sin^2\theta_t$, and $|\partial_t^jE_n|\le Cn^{j-\Re\gamma}(nt)^{-1}$ for $nt\ge1$, $j\le2$, as each $t$-derivative costs at most $Cn$ by \eqref{eq:endpoint-one-term} (if $|t\omega|<\frac12\le nt$, $nt$ is bounded and the low-region bound applies). So $R_n=\sqrt{c_n^0}E_n$ and $|\mathcal A_n(\omega)|\le C|c_n^0|^{1/2}|\omega|^{-\Re\gamma}\le C$. For $nt\le1$, $f=\Gamma(2\gamma)\Gamma(\gamma)^{-2}t^\gamma\operatorname{sinc}(\pi t)^{1-\gamma}I_t(t\omega)$ with $I_t$ smooth on $|\Omega|\le C'$, so $|\partial_t^jf|\le Cn^jt^{\Re\gamma}(nt)^{-j}$. In case (I), Cauchy's formula on circles of radius $cn/2$ gives the $z$-derivatives.

\emph{Squares.} For $nt\ge1$, $c_n^0f^2-c_n^0L^2=c_n^0E_n(2L+E_n)=O((nt)^{-1})$, each $t$-derivative costing $Cn$; for $nt\le1$ both terms have $j$th derivatives $O(n^j(1+(nt)^{2\Re\gamma-j}))$, and $2\Re\gamma-2\ge-\frac14$. This is \eqref{eq:wave-square}. As $1=2c_n^0\int_0^{1/2}f^2\dd t$, $\int_0^{1/2}2\sin^2\theta_n\dd t=\frac12+O(\frac1n)$ and $\int_0^{1/2}h_{1/4}(nt)\dd t\le C(1+\log n)/n$, \eqref{eq:wave-square} gives $1=\mathcal A_n^2(1+O(\frac1n))+O(\frac{1+\log n}n)$.

\emph{Synthesis.} The analysis map is the transpose of the synthesis map. Write $\omega_n=\sqrt{z_n-c_0}$. By (a), $|f_n(t,z_n)-\sqrt2\,\mathcal A_n(\omega_n)\sin\theta_t|\le Ch_{1/4}(nt)$, with $\theta_t$ taken at $z=z_n$, and by the Schur bound it remains to bound $\sum_na_n\mathcal A_n(\omega_n)e^{\pm\rI\omega_nt}=e^{\pm\rI\pi(\gamma-1)t}\sum_{l\ge0}\frac{(\pm\rI t)^l}{l!}\sum_na_n\mathcal A_n(\omega_n)(\omega_n-\varpi_n)^le^{\pm\rI\pi nt}$, which is at most $Ce^{C_1/2}\nrm a_2$ by orthogonality of $e^{\rI\pi nt}$ on $(0,2)$ and $|\omega_n-\varpi_n|\le C_1$. For the squares, $f_n(t,z_n)^2$ differs from $\mathcal A_n(\omega_n)^2(1-\cos2\theta_t)$ by a function whose $j$th $t$-derivatives, $j\le2$, are at most $Cn^jh_{1/4}(nt)$, as for \eqref{eq:wave-square}; $\partial_t^j\sum a_n\mathcal A_n(\omega_n)^2\cos2\theta_t$ is a sum of the same kind with coefficients $O(n^j|a_n|)$; and $|\sum a_n\mathcal A_n(\omega_n)^2|\le C\nrm{(n^2a_n)}_2$. At $\gamma=1$, $w_t\equiv1$ and \eqref{eq:f} gives (d).
\end{proof}

\subsection{The Gel'fand--Levitan potential}\label{ss:key-gl}

\begin{lemma}[Spectral data and eigenfunction envelope]\label{lem:gl-data}\label{lem:eigen-envelope}
\begin{enumerate}[(a)]
\item The constant $\mathfrak a_\alpha$ of \eqref{eq:As-def} satisfies $|\mathfrak a_\alpha|\le C|s|$, and $\rho_n=1+\mathfrak a_\alpha\varpi_n^{-2}+\chi_n$ with $|\chi_n|\le C|s|n^{-3}(1+\log n)$; so $|\rho_n-1|\le C|s|n^{-2}$.
\item $\nrm F_{C([0,\frac12]^2)}\le C|s|$; $I+\cF_t\ge\frac12$ on $L^2((0,t),\dd r)$, $0<t\le\frac12$, and $|K(t,r)|\le C|s|$.
\item There is $C_U$ with $|\upsilon_n(t)|\le C_U\min(1,n\min(t,1-t))^\gamma$ for $0<t<1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:levels}, $D=\sup_\ell\ell^2|\delta_\ell|\le C|s|$, $c_g=5$ and $|c_0|\le2|s|$, so $|\mathfrak a_\alpha|\le\sum_\ell|\delta_\ell|\le C|s|$ and $\sum_\ell|x_\ell|\le C|s|n^{-2}\le\frac12$ for all $n$ once $r_K$ is small; \eqref{eq:rho-expansion} gives the expansion of $\rho_n$. (b) The $n$th summand of \eqref{eq:F} is $(\rho_n-1)f_n(t,\sigma_n)f_n(r,\sigma_n)+{[f_n(t,\sigma_n)f_n(r,\sigma_n)-f_n(t)f_n(r)]}=O(|s|n^{-2})$, as $|f_n(\cdot,z)|\le C$, $|\partial_zf_n|\le C/n$ for $|z-\tau_n|\le|\delta_n|\le cn/2$ (\cref{lem:wave-expansion}(a)). The self-adjoint $\cF_t$ has Hilbert--Schmidt norm at most $t\nrm F_\infty\le\frac12$; then $\nrm{K(t,\cdot)}_{L^2(0,t)}\le2t^{1/2}\nrm F_\infty$ and \eqref{eq:GL} give $|K|\le\nrm F_\infty+2t\nrm F_\infty^2$. (c) On $(0,\frac12]$, $\upsilon_n=\sqrt{\rho_n}{[f_n(t,\sigma_n)+\int_0^tK(t,r)f_n(r,\sigma_n)\dd r]}$, $|f_n(r,\sigma_n)|\le C\min(1,nr)^\gamma$ is nondecreasing in $r$, and $\rho_n\le2$; the reflection is that of \cref{prop:reconstruction}.
\end{proof}

\begin{lemma}[Gel'fand--Levitan potential and Green diagonal]\label{lem:k-small}\label{lem:green-expansion}
\begin{enumerate}[(a)]
\item Let $|\gamma-1|\le\frac14$ be real, $\gamma_\pm=\frac12\pm(\gamma-\frac12)$, and $V=\gamma(\gamma-1)t^{-2}+\widetilde V$ on $(0,\frac12]$ with $\widetilde V$ measurable and $\nrm{\widetilde V}_\infty\le b$. Solutions are taken with locally absolutely continuous first derivatives. The equation and the second-derivative bounds in (a) hold almost everywhere, and hold classically in the interior if $\widetilde V$ is continuous. Then $y''=Vy$ has solutions $y_\pm=t^{\gamma_\pm}(1+\varepsilon_\pm)$ with $|\varepsilon_\pm|\le C_bbt^2$, $|\varepsilon_\pm'|\le C_bbt$, $|\varepsilon_\pm''|\le C_bb$, where $C_b$ depends only on an upper bound for $b$. If $b\le b_0$, $b_0$ small, and $v$ solves $y''=Vy$ with $W(v,y_+)\ne0$, then $g=y_+v/W(v,y_+)$ satisfies, on $(0,\frac12]$,
\begin{equation}\label{eq:critical-green-expansion}
 \begin{gathered}
 g=c_\gamma t+\Theta t^{2\gamma}+R,\qquad\Theta=\frac{g(\frac12)-c_\gamma y_+(\frac12)y_-(\frac12)}{y_+(\frac12)^2},\\
 |R^{(j)}|\le C(1+|\Theta|)bt^{3-j}\quad(j\le2).
 \end{gathered}
\end{equation}
\item $\mathsf k'\in H^1(0,\frac12)$ and
\begin{equation}\label{eq:recon-kprime}
 \nrm{\mathsf k}_{L^\infty(0,1/2)}+\nrm{\mathsf k'}_{L^\infty(0,1/2)}+\nrm{\mathsf k''}_{L^2(0,1/2)}\le C|s|;
\end{equation}
hence $\widetilde V_s=V_\alpha-\gamma(\gamma-1)t^{-2}=\gamma(\gamma-1)(\pi^2\csc^2\pi t-t^{-2})+c_0+2\mathsf k'$ on $(0,\frac12]$ satisfies $\nrm{\widetilde V_s}_{L^\infty(0,1/2)}+\nrm{\widetilde V_s'}_{L^2(0,1/2)}\le C|s|$.
\item $g_\alpha$ is symmetric about $\frac12$ and has the form \eqref{eq:critical-green-expansion} with $\widetilde V=\widetilde V_s$, $b\le C|s|$, $\Theta=\Theta_s$, $R=R_s$, where $|\Theta_s+1|\le C|s|$ and $|R_s^{(j)}|\le C|s|t^{3-j}$ $(j\le2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With the Volterra kernel $\Psi_0(t,\tau)=(t^\gamma\tau^{1-\gamma}-t^{1-\gamma}\tau^\gamma)/(2\gamma-1)$ of $\partial_t^2-\gamma(\gamma-1)t^{-2}$, $y_\pm$ solves $y''=Vy$ when $\varepsilon_\pm=\int_0^t(\tau/t)^{\gamma_\pm}\Psi_0(t,\tau)\widetilde V(1+\varepsilon_\pm)\dd\tau$. Here $|(\tau/t)^{\gamma_+}\Psi_0|\le C\tau$, $|(\tau/t)^{\gamma_-}\Psi_0|\le C\tau(t/\tau)^{2\gamma-1}$, and their $t$-derivatives $(\tau/t)^{2\gamma}$, $(t/\tau)^{2\gamma-2}$ have integrals $O(t)$; so the $m$th iterate of $1$ is at most $(Cbt^2)^m/m!$, which gives the bounds on $\varepsilon_\pm$, the second derivative by $\varepsilon''+2\gamma_\pm\varepsilon'/t=\widetilde V(1+\varepsilon)$. As $W(y_-,y_+)=2\gamma-1$, $v=a_-y_-+a_+y_+$ gives $g=c_\gamma y_+y_-+\Theta y_+^2$, $\Theta=c_\gamma a_+/a_-$, and $R=c_\gamma t(\varepsilon_++\varepsilon_-+\varepsilon_+\varepsilon_-)+\Theta t^{2\gamma}(2\varepsilon_++\varepsilon_+^2)$.

(b) Rows are taken in $L^2((0,t),\dd r)$, $0<t\le\frac12$; $F_d(t)=F(t,t)$, and $F_t^+$, $F_{tt}^+$ are the $t$-derivatives of $F(t,r)$ for $r<t$, continued to $r=t$.

\emph{Waves and data.} By \cref{lem:wave-expansion}(a) and $\gamma\ge\frac78$, for $|z-\tau_n|\le cn/2$ and $i,j\le2$, $|\partial_z^i\partial_t^jf_n(t,z)|\le Cn^{j-i}\min(nt,1)^{7/8-j}$, and Cauchy's formula on circles of radius $cn/2$ about $z_n=\tau_n+x\delta_n$, $0\le x\le1$, with \cref{lem:wave-expansion}(c) gives
\begin{equation}\label{eq:GL-variable-wave-derivative}
 \nrm{\sum a_nn\partial_zf_n(\cdot,z_n)}_2\le C\nrm a_2,\qquad\nrm{\sum a_n\partial_z[f_n(\cdot,z_n)^2]}_{H^2}\le C\nrm{(na_n)}_2.
\end{equation}
By \cref{lem:gl-data}(a) and the Mercer expansion $\sum_nf_n\otimes f_n/\varpi_n^2$ of $G^0=G^0_{c_0}$ in \eqref{eq:app-refgreen}, $F=\mathfrak a_\alpha G^0+F^\chi+F^\delta$ with $F^\chi=\sum_n\chi_nf_n\otimes f_n$ and $F^\delta=\sum_n\rho_n(f_n(\cdot,\sigma_n)^{\otimes2}-f_n^{\otimes2})$, whose $n$th term is $\rho_n\delta_n\int_0^1\partial_z[f_n(t,z)f_n(r,z)]_{z=\tau_n+x\delta_n}\dd x$. By \eqref{eq:app-refgreen}, $G^0(t,r)=y(r)v(t)/W(v,y)$ for $r\le t$, with $y=f(\cdot,c_0)\le Ct^\gamma$ (\cref{lem:f}) and $v=f(1-\cdot,c_0)$, and (a) for $y''=\gamma(\gamma-1)\pi^2\csc^2(\pi t)y$ gives $|v|\le Ct^{1-\gamma}$, $|v'|\le Ct^{-\gamma}$ and $\nrm{G^0(t,t)}_{H^2}\le C$. By \cref{lem:gl-data}(a) and $|f_n(t,\sigma_n)-f_n(t)|\le C|s|n^{-3}\min(nt,1)^{7/8}$, the $n$th term of \eqref{eq:F} is at most $C|s|n^{-2}\min(nt,1)^{7/8}\min(nr,1)^{7/8}$, and splitting the sum at $n=1/t$ and $n=1/r$ gives the first bound of \eqref{eq:GL-pointwise} below. As $\int_0^tr^{7/4}t^{1/4}\dd r\le t^3$, it gives $\nrm{F(t,\cdot)}_2\le C|s|t^{3/2}$, and $K(t,\cdot)=-(I+\cF_t)^{-1}F(t,\cdot)$ with $\nrm{(I+\cF_t)^{-1}}\le2$ (\cref{lem:gl-data}(b)) gives $\nrm{K(t,\cdot)}_2\le2\nrm{F(t,\cdot)}_2$; then \eqref{eq:GL} at $r=t$ bounds $\mathsf k$. So, for $0<r\le t\le\frac12$,
\begin{equation}\label{eq:GL-pointwise}
 \begin{gathered}
 |F(t,r)|\le C|s|r^{7/8}t^{1/8},\qquad\nrm{F(t,\cdot)}_2+\nrm{K(t,\cdot)}_2\le C|s|t^{3/2},\\
 |\mathsf k(t)|\le|F_d(t)|+\nrm{F(t,\cdot)}_2\nrm{K(t,\cdot)}_2\le C|s|t.
 \end{gathered}
\end{equation}

\emph{Rows.} As $(I+\cF_t)K_t(t,\cdot)=-F_t^+(t,\cdot)-\mathsf k(t)F(t,\cdot)$ \eqref{eq:app-Kt}, again with $\nrm{(I+\cF_t)^{-1}}\le2$,
\begin{equation}\label{eq:GL-small-row}
 \nrm{F_t^+(t,\cdot)}_2+\nrm{K_t(t,\cdot)}_2\le C|s|t^{-1/8}.
\end{equation}
Here $F_t^+=\mathfrak a_\alpha\partial_tG^0+F^\chi_t+F^\delta_t$, where $|\mathfrak a_\alpha\partial_tG^0(t,r)|\le C|s|r^\gamma t^{-\gamma}$; $F^\chi_t(t,\cdot)$ is a synthesis with coefficients $\chi_nf_n'(t)$; and $F^\delta_t(t,\cdot)$ is a synthesis at $z_n=\sigma_n$ with coefficients $\rho_n(\partial_tf_n(t,\sigma_n)-f_n'(t))$ plus syntheses \eqref{eq:GL-variable-wave-derivative} with coefficients $\rho_nf_n'(t)\delta_n/n$. All these coefficients are $O(|s|n^{-2}{(1+\log n)}\max((nt)^{-1/8},1))$, so \cref{lem:wave-expansion}(c) and \eqref{eq:GL-variable-wave-derivative} give $\nrm{\mathfrak a_\alpha\partial_tG^0(t,\cdot)}_2\le C|s|t^{1/2}$ and
\[
 \nrm{F^\chi_t(t,\cdot)+F^\delta_t(t,\cdot)}_2^2\le Cs^2\sum_n\frac{(1+\log n)^2}{n^4}\max\bigl((nt)^{-\frac14},1\bigr)\le Cs^2t^{-\frac14};
\]
for $K_t$ add $|\mathsf k(t)|\nrm{F(t,\cdot)}_2\le Cs^2t^{5/2}$.

\emph{Diagonal and second row.} By \cref{lem:wave-expansion}(c) and \eqref{eq:GL-variable-wave-derivative}, $\nrm{\sum\chi_nf_n^2}_{H^2}\le C\nrm{(n^2\chi_n)}_2$ and $\sum\rho_n(f_n(\cdot,\sigma_n)^2-f_n^2)=\int_0^1\sum\rho_n\delta_n\partial_z[f_n(\cdot,\tau_n+x\delta_n)^2]\dd x$ has $H^2$ norm at most $C\nrm{(n\delta_n)}_2$; as these two norms are $O(|s|)$ (\cref{lem:gl-data}(a), \cref{lem:levels}) and $\nrm{G^0(t,t)}_{H^2}\le C$, $\nrm{F_d}_{H^2(0,\frac12)}\le C|s|$. As $\partial_tG^0$ jumps by $-1$ at the diagonal while $F^\chi,F^\delta$ are symmetric and $C^1$ on $(0,\frac12]^2$, $F_t^+(t,t)=\frac12(F_d'(t)-\mathfrak a_\alpha)$. For $r<t$, $\partial_t^2G^0(t,r)=(q_\alpha(t)-c_0)G^0(t,r)$ and $\partial_t^2f_n(t,z)=(q_\alpha(t)-z)f_n(t,z)$, so
\begin{multline*}
 F_{tt}^+=q_\alpha F-c_0\mathfrak a_\alpha G^0-\sum\nolimits_n\bigl[(\tau_n\chi_n+\rho_n\delta_n)f_n(t)+\rho_n\sigma_n(f_n(t,\sigma_n)-f_n(t))\bigr]f_n\\
 -\sum\nolimits_n\rho_n\sigma_nf_n(t,\sigma_n)(f_n(\cdot,\sigma_n)-f_n).
\end{multline*}
The first sum is a synthesis with coefficients $O(|s|n^{-1}(1+\log n))$, the second a synthesis \eqref{eq:GL-variable-wave-derivative} with coefficients $\rho_n\sigma_nf_n(t,\sigma_n)\delta_n/n=O(|s|n^{-1})$, and $|q_\alpha(t)-c_0|\le C|s|t^{-2}$, $|c_0\mathfrak a_\alpha|\le Cs^2$. With \eqref{eq:GL-pointwise} and \eqref{eq:GL-small-row} this gives
\begin{equation}\label{eq:GL-second-row}
 \nrm{F_d}_{H^2(0,\frac12)}+|F_t^+(t,t)|\le C|s|,\qquad\nrm{F_{tt}^+(t,\cdot)}_2\le C|s|(1+|s|t^{-1/2}).
\end{equation}
Termwise differentiation of the rows is justified by uniform convergence in $L^2((0,\frac12),\dd r)$ for $t\in[t_0,\frac12]$, $t_0>0$.

\emph{One Schur pairing.} By \eqref{eq:GL} at $r=t$, $\mathsf k+F_d=-\ip{F(t,\cdot)}{K(t,\cdot)}$. As $\ip F{K_t}=-\ip{{(I+\cF_t)}K}{K_t}=\ip K{F_t^++\mathsf kF}$, differentiation gives
\[
 (\mathsf k+F_d)'=-2\ip{F_t^+}K+\mathsf k^2,\qquad
 (\mathsf k+F_d)''=-2F_t^+(t,t)\mathsf k-2\ip{F_{tt}^+}K-2\ip{F_t^+}{K_t}+2\mathsf k\mathsf k'.
\]
By \eqref{eq:GL-pointwise}--\eqref{eq:GL-second-row}, $|(\mathsf k+F_d)'|\le Cs^2t^{11/8}$, so $\mathsf k'=(\mathsf k+F_d)'-F_d'=O(|s|)$, and the four terms of $(\mathsf k+F_d)''$ are $O(s^2t)$, $O(s^2t)$, $O(s^2t^{-1/4})$, $O(s^2t)$; as $t^{-1/4}\in L^2(0,\frac12)$, $\nrm{(\mathsf k+F_d)''}_2\le Cs^2$, and $\mathsf k''=(\mathsf k+F_d)''-F_d''$.

(c) By (b), $b\le C|s|$. As $u_0=u(\cdot,0)$ and $u_0(1-\cdot)$ satisfy the boundary conditions of \cref{thm:A} at $0$ and $1$ and $H_\alpha>0$, the Green kernel of $H_\alpha$ is $u_0(t\wedge t')u_0(1-(t\vee t'))/W(u_0(1-\cdot),u_0)$, and $u_0$ is a multiple of $y_+$, as its difference from the multiple with the same leading coefficient is $o(t^\gamma)$ and $1-\gamma<\gamma$; so $g_\alpha=y_+v/W(v,y_+)$, $v=u_0(1-\cdot)$. At $t=\frac12$, $W(v,y_+)=2u_0u_0'$, so $g_\alpha(\frac12)=y_+/(2y_+')=\frac1{4\gamma}+O(b)$, and $\Theta_s=2^{2\gamma}(\frac1{4\gamma}-\frac{c_\gamma}2)+O(b)$, a smooth function of $\gamma$ equal to $-1$ at $\gamma=1$, plus $O(b)$. On the diagonal the Green kernel is $u_0(t)u_0(1-t)/W(u_0(1-\cdot),u_0)$, so $g_\alpha$ is symmetric.
\end{proof}

\subsection{Squared eigenfunctions and the normal source}\label{ss:key-source}

Let $X\subset L^2(0,1)$ be the functions symmetric about $\frac12$ with mean zero, with orthonormal basis $\sqrt2\cos2\pi nt$, let $\Upsilon_sa=\sum_na_n(\upsilon_n^2-1)$, $a\in\ell^2$, and $\mathcal D_V=\partial_t^3-4V_\alpha\partial_t-2V_\alpha'$. A product $y_1y_2$ of solutions of $y''=(V_\alpha-z)y$ satisfies $(y_1y_2)''=2y_1'y_2'+2(V_\alpha-z)y_1y_2$ and $\mathcal D_V(y_1y_2)=-4z(y_1y_2)'$; $\mathcal D_V=-2L_V$ for the operator $L_V$ of~\cite[Chapter~1, Theorem~7(b)]{PT87}. Parts (a), (b) extend~\cite[Chapter~2, Theorems~8 and~9]{PT87} (regular case) and~\cite[Proposition~2.3]{Ser07} (one integer-index end) to two inverse-square ends.

\begin{lemma}[Squared eigenfunctions and the normal source]\label{lem:squared}
\begin{enumerate}[(a)]
\item $\Upsilon_s$ is an isomorphism of $\ell^2$ onto $X$, $\Upsilon_0a=-\sum a_n\cos2\pi nt$, and $\nrm{\Upsilon_s-\Upsilon_0}_{\ell^2\to L^2(0,1)}\le C|s|$.
\item The solution $y_n$ of $y''=(V_\alpha-\sigma_n)y$ with $W(\upsilon_n,y_n)=1$ and $y_n(1-t)=(-1)^ny_n(t)$ is unique; $\Pi_n=\upsilon_ny_n$ is odd about $\frac12$, continuous on $[0,1]$, zero at $0$ and $1$, $\Pi_n'\in L^\infty$, and
\begin{equation}\label{eq:squared-biorthogonal}
 \int_0^1\Pi_n'\dd t=0,\qquad\int_0^1\upsilon_m^2\Pi_n'\dd t=\tfrac12\delta_{mn}\quad(m,n\ge1).
\end{equation}
\item $a_s=\Upsilon_s^{-1}(6g_\alpha^2-6\int_0^1g_\alpha^2\dd t)$ is real and $a_{s,n}=12\int_0^1g_\alpha^2\Pi_n'\dd t$.
\item With $\eta_n=a_{s,n}/\mu_n-18\mu_n$ and the odd function $U=6\mathcal D_V(g_\alpha^2)+72g_\alpha'$,
\begin{equation}\label{eq:normal-source}
 \eta_n=\int_0^{1/2}U\Pi_n\dd t,\qquad\Bigl\|U+\frac{24\gamma(\gamma-1)c_\gamma^2}t\Bigr\|_{L^2(0,\frac12)}\le C|s|.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On $(0,\frac12)$, $\upsilon_n=\sqrt{\rho_n}(I+K)f_n(\cdot,\sigma_n)$, $K$ also denoting the Volterra operator with kernel $K$, so $(\Upsilon_s-\Upsilon_0)a=\sum_na_n(\upsilon_n^2-2\sin^2\pi nt)$ is the sum of the first, the second, twice the third and the fourth of the following sums, which for finitely supported $a$ satisfy (the last three at every $t\in(0,\frac12]$)
\begin{gather*}
 \nrm{\textstyle\sum a_n(f_n^2-2\sin^2\pi nt)}_{L^2(0,\frac12)}\le C|s|\nrm a_2,\quad
 |\textstyle\sum a_n(\rho_nf_n(\cdot,\sigma_n)^2-f_n^2)|\le C|s|\nrm a_2,\\
 |\textstyle\sum a_n\rho_nf_n(\cdot,\sigma_n)Kf_n(\cdot,\sigma_n)|\le C|s|t^{3/2}\nrm a_2,\quad
 |\textstyle\sum a_n\rho_n(Kf_n(\cdot,\sigma_n))^2|\le Cs^2t^3\nrm a_2.
\end{gather*}
(i) For complex $|\gamma-1|\le\frac1{16}$ and $v\in L^2(0,\frac12)$ let $\Phi(\gamma)=\int_0^{1/2}\sum a_n{(c_n^0f(t,\tau_n)^2-2\sin^2\pi nt)}v\dd t$. With $2\theta_n=2\pi nt+\varphi$, $\varphi=2\pi(\gamma-1)(t-\frac12)$, $c_n^0f^2-2\sin^2\pi nt={(c_n^0f^2-2\mathcal A_n^2\sin^2\theta_n)}+(\mathcal A_n^2-1)(1-\cos2\theta_n)+(\cos2\pi nt-\cos2\theta_n)$; by \cref{lem:wave-expansion}(b), the Schur bound and $\sum b_n\cos2\theta_n=\cos\varphi\sum b_n\cos2\pi nt-\sin\varphi\sum b_n\sin2\pi nt$, $|\Phi(\gamma)|\le C_\Phi\nrm a_2\nrm v_2$ on this disc. For finitely supported $a$, $\Phi$ is holomorphic there (proof of \cref{lem:wave-expansion}) with $\Phi(1)=0$ (\cref{lem:wave-expansion}(d)), so Schwarz's lemma for $w\mapsto\Phi(1+w/16)/(C_\Phi\nrm a_2\nrm v_2)$, a holomorphic self-map of the unit disc vanishing at $0$, gives $|\Phi(\gamma)|\le16C_\Phi|\gamma-1|\nrm a_2\nrm v_2$ for $|\gamma-1|\le\frac1{16}$, so at $\gamma=1+s/2$ the first bound holds, and it extends to $a\in\ell^2$ by density. (ii) $|\rho_n-1|\le C|s|n^{-2}$ and $|f_n(t,\sigma_n)^2-f_n(t)^2|\le C|s|n^{-3}$. (iii) The third sum is $\int_0^tK(t,r)\sum_na_n\rho_nf_n(t,\sigma_n)f_n(r,\sigma_n)\dd r$, at most $C\nrm{K(t,\cdot)}_2\nrm a_2$ by \cref{lem:wave-expansion}(c). (iv) By the dual form in \cref{lem:wave-expansion}(c), $\sum_n|(Kf_n(\cdot,\sigma_n))(t)|^2\le C\nrm{K(t,\cdot)}_2^2$. With \eqref{eq:GL-small-row} and the symmetry about $\frac12$ this gives the bound in (a); as $\upsilon_n^2$ is symmetric with $\int_0^1\upsilon_n^2=1$ and $\nrm{\Upsilon_0^{-1}}=\sqrt2$, the Neumann series makes $\Upsilon_s$ an isomorphism onto $X$.

(b) If $W(\upsilon_n,y)=1$, then $W(\upsilon_n,y(1-\cdot))=(-1)^n$, so $y_n=\frac12(y+(-1)^ny(1-\cdot))$, and two such solutions differ by a multiple of $\upsilon_n$ of the wrong parity. By \cref{lem:green-expansion}(a) for $V_\alpha-\sigma_n$, near $0$ $\upsilon_n$ is a multiple of $y_+$ and, as $W(y_+,y_-)=-(2\gamma-1)$, $\Pi_n=-c_\gamma y_+y_-+\text{const}\cdot y_+^2$; so $\Pi_n=O(t)$, $\Pi_n'=2\upsilon_n'y_n+1=O(1)$, $\Pi_n''=O(t^{2\gamma-2}+1)$, and likewise at $1$. For $f,h\in C^2$ with $f'',h''$ absolutely continuous, integration by parts gives
\begin{equation}\label{eq:skew-green}
 \int_{t_1}^{t_2}(f\mathcal D_Vh+h\mathcal D_Vf)\dd t=\bigl[fh''+hf''-f'h'-4V_\alpha fh\bigr]_{t_1}^{t_2}.
\end{equation}
With $f=\upsilon_m^2$, $h=\Pi_n$ the left side is $4(\sigma_m-\sigma_n)\int_{t_1}^{t_2}\upsilon_m^2\Pi_n'-4\sigma_m[\Pi_n\upsilon_m^2]_{t_1}^{t_2}$, and all endpoint terms are $O(t^{2\gamma-1})$; this gives \eqref{eq:squared-biorthogonal} for $m\ne n$, and for $m=n$, $\upsilon_n^2\Pi_n'=\frac12(\upsilon_n^3y_n)'+\frac12\upsilon_n^2$ with $\upsilon_n^3y_n=O(t^{2\gamma+1})$.

(c) Pair $\sum_ma_{s,m}(\upsilon_m^2-1)=6g_\alpha^2-6\int g_\alpha^2$ with $\Pi_n'$.

(d) Write $g=g_\alpha$, $V=V_\alpha$. As $\mathcal D_Vg=0$, $\mathcal D_V(g^2)=6g'g''+2V'g^2$, and $U$ is odd. As $\Pi_n$ is a product of solutions at $\sigma_n$, $\mathcal D_V\Pi_n=-4\sigma_n\Pi_n'$; with (c) and \eqref{eq:skew-green} for $f=g^2$, $h=\Pi_n$, whose endpoint terms are $O(t)$ by \cref{lem:green-expansion}(c) and part (b), $a_{s,n}=3\mu_n\int_0^1\Pi_n\mathcal D_V(g^2)=6\mu_n\int_0^{1/2}\Pi_n\mathcal D_V(g^2)$. The Green series $g=\sum_m\mu_m\upsilon_m^2$ (\cref{prop:reconstruction}) converges uniformly by \cref{lem:levels} and \cref{lem:eigen-envelope}(c), so \eqref{eq:squared-biorthogonal} gives $\int_0^1g'\Pi_n=-\int_0^1g\Pi_n'=-\mu_n/2$, so $-18\mu_n=72\int_0^{1/2}g'\Pi_n$ and $\eta_n=\int_0^{1/2}U\Pi_n$. By \cref{lem:green-expansion}(c), on $(0,\frac12]$, $g=g_m+R_s$, $g_m=c_\gamma t+\Theta_st^{2\gamma}$, and $V=V_m+\widetilde V_s$, $V_m=\gamma(\gamma-1)t^{-2}$; with $2\gamma-2=s$, direct differentiation gives for $U_m=36g_m'g_m''+12V_m'g_m^2+72g_m'$
\[
 U_m=-24\gamma(\gamma-1)c_\gamma^2t^{-1}+K_1(t^s-1)+K_2+144\gamma\Theta_s(t^{1+s}-t^{1+2s})+K_3t^{1+2s}
\]
with $K_1=72\gamma\Theta_s-48c_\gamma\gamma(\gamma-1)\Theta_s$, $K_2=K_1+72c_\gamma$ and $K_3=144\gamma\Theta_s+{[144\gamma^2(2\gamma-1)-24\gamma(\gamma-1)]}\Theta_s^2$. $K_2$ and $K_3$ vanish at $(\gamma,\Theta_s)=(1,-1)$, so they are $O(|s|)$, and $|t^a-t^b|\le|a-b||\log t|t^{\min(a,b)}$ gives
\[
 \bigl|U_m+24\gamma(\gamma-1)c_\gamma^2t^{-1}\bigr|\le C|s|(1+|\log t|)t^{-|s|}\qquad(0<t\le\tfrac12).
\]
Finally $U-U_m=36(R_s'g_m''+g_m'R_s''+R_s'R_s'')+12V_m'(2g_mR_s+R_s^2)+12\widetilde V_s'g^2+72R_s'$; by $|R_s^{(j)}|\le C|s|t^{3-j}$, $|g_m'|+t^{|s|}|g_m''|\le C$, $|V_m'|\le C|s|t^{-3}$ and $|g_m|\le Ct$, $|U-U_m-12\widetilde V_s'g^2|\le C|s|t$, and $\nrm{\widetilde V_s'g^2}_{L^2(0,\frac12)}\le C|s|$ by \cref{lem:k-small}(b) and $|g|\le Ct$. This is \eqref{eq:normal-source}.
\end{proof}

\subsection{Companion products}\label{ss:key-companion}

Let $Z(x)=\sqrt{\pi x}H_\nu^{(1)}(x)$, so $\Re Z=\sqrt{\pi x}J_\nu$, $\Im Z=\sqrt{\pi x}Y_\nu$~\cite[(10.4.3)]{DLMF}, and for $k\ge2$ let $u^0(t)=\Re Z(kt)$, $h^0(t)=\Im Z(kt)$; they solve $y''=(\gamma(\gamma-1)t^{-2}-k^2)y$, as $\nu^2-\frac14=\gamma(\gamma-1)$ (substitute in~\cite[(10.2.1)]{DLMF}), and $W(u^0,h^0)=2k$~\cite[(10.5.2)]{DLMF}. With $\Psi_k(t,\tau)=(u^0(\tau)h^0(t)-u^0(t)h^0(\tau))/(2k)$, let $y=y^0+\int_0^t\Psi_k(t,\tau)\widetilde V_s(\tau)y(\tau)\dd\tau$ define $u,h$ from $y^0=u^0,h^0$; they solve $y''=(V_\alpha-k^2)y$ on $(0,\frac12]$. Put $\Pi^0(k,t)=\frac\pi2tJ_\nu(kt)Y_\nu(kt)=u^0h^0/(2k)$.

\begin{lemma}[Companion products]\label{lem:companion}
\begin{enumerate}[(a)]
\item For $x\ge1$, $|J_\nu Y_\nu(x)+\cos(2x-\nu\pi)/(\pi x)|\le Cx^{-2}$; $|J_\nu Y_\nu|\le C$ on $(0,1]$; $|\int_{x_0}^\infty J_\nu Y_\nu\dd x|\le C/x_0$ for $x_0\ge1$; and $I(\nu)=\int_0^\infty J_\nu Y_\nu\dd x=-\frac12$.
\item For $k=k_n$, $\sup_{(0,1/2]}|\Pi_n-\Pi^0(k_n,\cdot)|\le C|s|k_n^{-2}$ and $\int_0^{1/2}|\Pi_n-\Pi^0(k_n,t)|\dd t/t\le C|s|k_n^{-2}(1+\log k_n)$.
\item For every $v\in L^2(0,\frac12)$, $\sum_nk_n^2|\int_0^{1/2}v\Pi_n\dd t|^2\le C\nrm v_2^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Bessel model.} By~\cite[(10.2.2), (10.2.3)]{DLMF}, $|\Re Z|\le Cx^\gamma$ and $|\Im Z|\le Cx^{1-\gamma}$ for $x\le1$. By~\cite[(10.17.5)]{DLMF} and the remainder bound of~\cite[Section~10.17(iii)]{DLMF} for one term, $Z=\sqrt2e^{\rI(x-\nu\pi/2-\pi/4)}(1+R)$, $|R|\le|\nu^2-\frac14|/(2x)$. As $J_\nu Y_\nu=\Im(Z^2)/(2\pi x)$ and $\Im(2e^{\rI(2x-\nu\pi-\pi/2)})=-2\cos(2x-\nu\pi)$, this gives the first three bounds of (a), with one integration by parts in $\int_{x_0}^{x_1}\cos(2x-\nu\pi)x^{-1}\dd x$. As $Z''=-(1-(\nu^2-\frac14)x^{-2})Z$, $a=Z^2+Z'^2$ and $b=|Z|^2+|Z'|^2$ satisfy $a'=(\nu^2-\frac14)x^{-2}(Z^2)'$, $b'=(\nu^2-\frac14)x^{-2}(|Z|^2)'$; one integration by parts gives limits $a_\infty,b_\infty$ with $|a-a_\infty|+|b-b_\infty|\le C|s|x^{-2}$ on $x\ge1$, and $|Z'|^2\le b\le C$. As $x\to\infty$, $|Z'|^2=b-|Z|^2\to b_\infty-2$ and $|Z'|^2=|a-Z^2|=|a_\infty+2\rI e^{\rI(2x-\nu\pi)}|+o(1)$, while $e^{\rI(2x-\nu\pi)}$ runs through the unit circle; so $a_\infty=0$, $b_\infty=4$, and for $x\ge1$ the \emph{Gram bound} $|\Re Z\Im Z+(\Re Z)'(\Im Z)'|+|(\Re Z)^2+(\Re Z)'^2-2|=\frac12|\Im a|+\frac12|b-4+\Re a|\le C|s|x^{-2}$ holds.

\emph{The integral $I(\nu)$.} For $\frac7{16}\le\nu\le\frac9{16}$ with $\nu\ne\frac12$, and $0<\varepsilon<1$, \cite[(10.22.57)]{DLMF} with $a=1$ and the orders $\pm\nu$, $\nu$ gives the absolutely convergent integrals
\[
 \int_0^\infty\frac{J_{\pm\nu}(x)J_\nu(x)}{x^\varepsilon}\dd x=\frac{2^{-\varepsilon}\Gamma(\varepsilon)\Gamma(\frac{1-\varepsilon}2+\frac{\nu\pm\nu}2)}{\Gamma(\frac{1+\varepsilon}2+\frac{\nu\mp\nu}2)\Gamma(\frac{1+\varepsilon}2-\frac{\nu\mp\nu}2)\Gamma(\frac{1+\varepsilon}2+\frac{\nu\pm\nu}2)},
\]
and $\sin(\nu\pi)Y_\nu=\cos(\nu\pi)J_\nu-J_{-\nu}$~\cite[(10.2.3)]{DLMF}. For the upper and the lower sign the right side is $\Gamma(\varepsilon)$ times a function holomorphic at $\varepsilon=0$ with value $\frac1\pi$, respectively $\frac{\cos\nu\pi}\pi$ (as $\Gamma(\frac12+\nu)\Gamma(\frac12-\nu)=\pi/\cos\nu\pi$~\cite[(5.5.3)]{DLMF}), and logarithmic derivative $-\log2-\psi(\frac12)-\psi(\frac12+\nu)$, respectively $-\log2-\psi(\frac12)-\frac12\psi(\frac12+\nu)-\frac12\psi(\frac12-\nu)$, at $\varepsilon=0$. As $\varepsilon\Gamma(\varepsilon)\to1$, the poles cancel, and $\sin(\nu\pi)\int_0^\infty J_\nu Y_\nu x^{-\varepsilon}\dd x$ tends to $\frac{\cos\nu\pi}{2\pi}(\psi(\frac12-\nu)-\psi(\frac12+\nu))=-\frac12\sin\nu\pi$ as $\varepsilon\downarrow0$, by $\psi(\frac12-\nu)-\psi(\frac12+\nu)=-\pi\tan\nu\pi$~\cite[(5.5.4)]{DLMF}. The limit is $\sin(\nu\pi)I(\nu)$: on $(0,1]$ by dominated convergence, and on $[1,\infty)$ because integration by parts gives $\int_1^\infty J_\nu Y_\nu x^{-\varepsilon}\dd x=\int_1^\infty J_\nu Y_\nu\dd x-\varepsilon\int_1^\infty x^{-1-\varepsilon}\int_x^\infty J_\nu Y_\nu\dd y\dd x$, where the inner integral is $O(1/x)$. So $I(\nu)=-\frac12$. At $\nu=\frac12$, the identity $J_{1/2}(x)Y_{1/2}(x)=-\sin(2x)/(\pi x)$ and the Dirichlet integral give $I(\frac12)=-\frac12$ as well.

\emph{Product envelopes.} So $|u^0|\le C\min(kt,1)^\gamma$, $|h^0|\le C\min(kt,1)^{1-\gamma}$, and $|(u^0)'|+|(h^0)'|\le Ck$ for $kt\ge1$, uniformly in $\frac7{16}\le\nu\le\frac9{16}$, as in the Bessel model ($\sin\nu\pi\ge\sin\frac{7\pi}{16}$ in~\cite[(10.2.3)]{DLMF}). In $\Psi_k(t,\tau)=(u^0(\tau)h^0(t)-u^0(t)h^0(\tau))/(2k)$ they give, for $\tau\le t\le1/k$, $|\Psi_k(t,\tau)|\le C(\tau^\gamma t^{1-\gamma}+t^\gamma\tau^{1-\gamma})\le2C\tau(t/\tau)^\gamma$, as $(\tau/t)^{2\gamma-1}\le1$, and, for $\tau\le t$ and $kt\ge1$, $|\Psi_k(t,\tau)|\le Ck^{-1}(1+\min(k\tau,1)^{1-\gamma})$. Let $(y,y^0,\gamma_y)$ be $(u,u^0,\gamma)$ or $(h,h^0,1-\gamma)$, and recall $\nrm{\widetilde V_s}_\infty\le C|s|$. For $\tau\le t\le1/k$, $\int_0^t\tau(t/\tau)^\gamma(k\tau)^{\gamma_y}\tau^{2m}\dd\tau=(kt)^{\gamma_y}t^{2m+2}/(2m+2-\gamma+\gamma_y)$, so the Volterra series gives $|y-y^0|\le C|s|t^2(kt)^{\gamma_y}$ for $kt\le1$. For $kt\ge1$, splitting at $\tau=1/k$ gives $|y-y^0|\le C|s|k^{-2}+C|s|tk^{-1}\sup_{[1/k,1/2]}|y|$, hence $\sup|y|\le C$ and $|y-y^0|\le C|s|t/k$. Thus, for $0<t\le\frac12$,
\begin{equation}\label{eq:companion-envelopes}
 |uh-u^0h^0|\le C|s|\min(kt^3,t/k),\qquad|u|\le C\min(kt,1)^\gamma.
\end{equation}
The equation reads $y=y^0+\Phi_1(y)h^0-\Phi_2(y)u^0$ with $\Phi_1(y)=\frac1{2k}\int_0^tu^0\widetilde V_sy\dd\tau$, $\Phi_2(y)=\frac1{2k}\int_0^th^0\widetilde V_sy\dd\tau$, and $y'=(y^0)'+\Phi_1(y)(h^0)'-\Phi_2(y)(u^0)'$. So $W(u,h)=[{(1-\Phi_2(u))}{(1+\Phi_1(h))}+\Phi_1(u)\Phi_2(h)]W(u^0,h^0)$ tends to $2k$ as $t\downarrow0$, hence $W(u,h)=2k$; and at $t=\frac12$, $|\Phi_1(y)|+|\Phi_2(y)|\le C|s|/k$, so $|u'-(u^0)'|+|h'-(h^0)'|\le C|s|$.

\emph{Comparison.} Let $k=k_n$. On $(0,\frac12]$, $\upsilon_n$ is a multiple of $u$ (both of order $t^\gamma$ at $0$), so $\Pi_n=uy$ for the multiple $y$ of $y_n$ with $W(u,y)=1$, and by the parities in \cref{lem:squared}(b), $k^2uy+u'y'=0$ at $\frac12$. As $W(u,h/(2k))=1$, $y=h/(2k)-G_{12}u/(2kG_{11})$ with $G_{12}=uh+u'h'/k^2$, $G_{11}=u^2+u'^2/k^2$ at $\frac12$. By the bounds at $\frac12$ and the Gram bound at $x=k/2\ge1$, $|G_{12}|\le C|s|/k$ and $G_{11}\ge1$. So $\Pi_n-\Pi^0(k_n,\cdot)=(uh-u^0h^0)/(2k)-G_{12}u^2/(2kG_{11})$, and \eqref{eq:companion-envelopes} with $\int_0^{1/2}\min(kt,1)^{2\gamma}t^{-1}\dd t\le C(1+\log k)$ gives (b).

\emph{Bessel inequality.} By (b), $\sum_nk_n^2|\int_0^{1/2}v(\Pi_n-\Pi^0(k_n,\cdot))|^2\le C\sum_nk_n^{-2}\nrm v_1^2$. By (a), $k_n\Pi^0(k_n,t)=\frac\pi2xJ_\nu Y_\nu(x)|_{x=k_nt}$ differs from $-\frac12\cos(2k_nt-\nu\pi)$ by at most $C\min(1,x^{-1})\le Ch_{1/4}(nt)$, as $k_n\ge2n$; the analysis map of these differences, the transpose of a synthesis bounded by the Schur bound, is bounded. Next, $|\cos(2k_nt-\nu\pi)-{\cos(2\varpi_nt-\nu\pi)}|\le2t|k_n-\varpi_n|\le C/n$ (\cref{lem:levels}), a Hilbert--Schmidt part. Finally ${\cos(2\varpi_nt-\nu\pi)}=\Re[e^{\rI(2\pi(\gamma-1)t-\nu\pi)}e^{2\pi\rI nt}]$, and Bessel's inequality for $\{e^{2\pi\rI nt}\}$ in $L^2(0,1)$, applied to $v\ind_{(0,1/2)}e^{\pm\rI(2\pi(\gamma-1)t-\nu\pi)}$, bounds the last part by $\nrm v_2^2$.
\end{proof}

\subsection{Proof of the key estimate}\label{ss:key-proof}

\begin{proof}[Proof of \cref{prop:key}]\refstepcounter{prooflink}\label{proof:prop:key}
Let $a_{s,n}$, $\eta_n$ be as in \cref{lem:squared}(c), (d). As $\gamma(\gamma-1)=s(2+s)/4$ and $c_\gamma=(1+s)^{-1}$, the coefficient of \cref{prop:key} is $\lambda_s=6\pi\gamma(\gamma-1)c_\gamma^2=-12\pi\gamma(\gamma-1)c_\gamma^2I(\nu)$ by \cref{lem:companion}(a); it has the sign of $s$, and, as $(2+s)/(1+s)^2$ decreases, $|\lambda_s|\le\frac{180\pi}{49}|s|\le12|s|$ for $|s|\le\frac18$. \emph{Part (ii).} Put $v=U+24\gamma(\gamma-1)c_\gamma^2t^{-1}$, so $\nrm v_2\le C|s|$ by \eqref{eq:normal-source}. As $\int_0^{1/2}\Pi^0(k_n,t)\dd t/t=\frac\pi{2k_n}\int_0^{k_n/2}J_\nu Y_\nu\dd x$ and $I(\nu)=-\frac12$, \eqref{eq:normal-source} gives
\[
 \eta_n-\lambda_s\sqrt{\mu_n}=-24\gamma(\gamma-1)c_\gamma^2\Bigl(\int_0^{1/2}\frac{\Pi_n-\Pi^0(k_n,t)}t\dd t-\frac\pi{2k_n}\int_{k_n/2}^\infty J_\nu Y_\nu\dd x\Bigr)+\int_0^{1/2}v\Pi_n\dd t,
\]
and by \cref{lem:companion}(a), (b), $k_n\ge2n$ and $|\gamma(\gamma-1)|\le|s|$, the first term is at most $C|s|n^{-2}{(1+\log n)}$. As $n\le k_n/2$, \cref{lem:companion}(c) gives $\sum_nn^2|\int_0^{1/2}v\Pi_n\dd t|^2\le Cs^2$; with the first term this gives \eqref{eq:key-split}. \emph{Part (iii).} By (ii) and $1/n\le c_L^{-1/2}\sqrt{\mu_n}$ (\cref{lem:levels}), $|\eta_n-\lambda_s\sqrt{\mu_n}|\le C|s|\sqrt{\mu_n}$; with $|\lambda_s|\le12|s|$ this gives \eqref{eq:key-value}, and $|a_{s,n}|=\mu_n|18\mu_n+\eta_n|\le Cn^{-3}$. \emph{Part (i).} By (iii) and \cref{lem:eigen-envelope}(c), $\sum_na_{s,n}\upsilon_n^2$ converges absolutely and uniformly on $[0,1]$; by the definition of $a_s$ it differs from $6g_\alpha^2$ by a constant, which is zero as $g_\alpha(0)=\upsilon_n(0)=0$. This is \eqref{eq:recon-gradient}.
\end{proof}

For $p>\frac12$ the kernel $\sum_n\mu_n^p\upsilon_n(t)\upsilon_n(u)$ of $H_\alpha^{-p}$ converges uniformly on $[0,1]^2$ by \cref{lem:levels} and \cref{lem:eigen-envelope}(c); let $\operatorname{diag}H_\alpha^{-p}(t)=\sum_n\mu_n^p\upsilon_n(t)^2$ be its diagonal.

\begin{corollary}[Coefficient-level identity]\label{cor:key-identity}
For real $s$, $|s|<r_K$, and $\lambda_s$ of \cref{prop:key}, uniformly on $[0,1]$,
\[
 6g_\alpha^2=18\operatorname{diag}H_\alpha^{-2}+\lambda_s\operatorname{diag}H_\alpha^{-3/2}+Q_s,\qquad Q_s=\sum_n\mu_n\bigl(\eta_n-\lambda_s\sqrt{\mu_n}\bigr)\upsilon_n^2,
\]
and $Q_0=0$; at $s=0$ it reads $G_{1/2}(t,t)^2=3\int_0^1G_{1/2}(t,u)^2\dd u$ for $G_{1/2}(t,u)=(t\wedge u)(1-t\vee u)$.
\end{corollary}
\begin{proof}
By \eqref{eq:key-value} and $|\lambda_s|\le12|s|$, $\mu_n|\eta_n-\lambda_s\sqrt{\mu_n}|\le C|s|\mu_n^{3/2}$, so the series $Q_s$ converges uniformly, and $a_{s,n}=18\mu_n^2+\lambda_s\mu_n^{3/2}+\mu_n(\eta_n-\lambda_s\sqrt{\mu_n})$ in \eqref{eq:recon-gradient} gives the identity. At $s=0$, $\lambda_0=0$ and $\eta_n=0$ by \eqref{eq:key-value}, so $Q_0=0$; there $H_{1/2}$ is the Dirichlet Laplacian with Green kernel $G_{1/2}$ (\cref{ss:limit}), $g_{1/2}(t)=G_{1/2}(t,t)$, and the kernel of $H_{1/2}^{-2}$ is $\int_0^1G_{1/2}(t,u)G_{1/2}(u,t')\dd u$; both sides equal $t^2(1-t)^2$.
\end{proof}
\section{Proof of local optimality}\label{app:local}

Throughout, $t_\alpha$ is the inverse of the Green coordinate $x_\alpha$ of \eqref{eq:xpic}, $H_D=H_{1/2}$ is the Dirichlet Laplacian on $(0,1)$ (\cref{ss:limit}), $a_\alpha=\frac43u_\alpha^{1/3}$, inner products of vectors are those of $H^1(\R)$, and constants do not depend on $s$ or $m$.

\subsection{Preliminaries and the canonical geometry}\label{sec:geometry}

The following facts, stated for complex Hilbert spaces~\cite[Section~1.1, p.~1]{Sim05}, hold on the real space $H^1(\R)$ by complexification, which preserves eigenvalues, singular values, Schatten norms and positivity. (O1) If $0\le Z_1\le Z_2$ are compact, then $\lambda_k(Z_1)\le\lambda_k(Z_2)$, by the min--max formula~\cite[Theorem~1.5, p.~3]{Sim05} for $Z_1^{1/2},Z_2^{1/2}$; and $\lambda_k(Z^*Z)=\lambda_k(ZZ^*)$ for compact $Z$~\cite[(1.3), p.~3]{Sim05}.

For $m\ge0$ in $L^{3/2}(\R)$ put $y=m^{3/4}-u_\alpha$, so that $\nrm y_2=D(m)$. As $0\le a^{4/3}-b^{4/3}-\frac43b^{1/3}(a-b)\le|a-b|^{4/3}$ for $a,b\ge0$, by convexity and $|a^{1/3}-b^{1/3}|\le|a-b|^{1/3}$, the choice $a=m^{3/4}$, $b=u_\alpha$ gives
\begin{equation}\label{eq:diag-omega}
 m-m_\alpha=a_\alpha y+\omega_2,\qquad0\le\omega_2\le|y|^{4/3},\qquad\nrm{\omega_2}_{3/2}\le D(m)^{4/3}.
\end{equation}

\begin{lemma}[Canonical geometry and critical metric]\label{lem:canonical-metric}
There are $r_G\in(0,r_K]$ and $C$ such that, for real $|s|<r_G$,
\begin{gather}
 \Bigl|\frac{g_\alpha(t)}{t(1-t)}-1\Bigr|\le C|s|\quad(0<t<1),\label{eq:geometry-form}\\
 \sum_{i,j\ge1}\frac{\ip{e_i}{A_{a_\alpha y}e_j}^2}{\sqrt{\mu_i}+\sqrt{\mu_j}}\le C\nrm y_2^2\qquad(y\in L^2(\R)\text{ real}).\label{eq:canonical-critical-metric}
\end{gather}
Moreover $\nrm{u_\alpha-u_{1/2}}_2+\nrm{a_\alpha-a_{1/2}}_6+\nrm{m_\alpha-m_{1/2}}_{3/2}\le C|s|$, $x_\alpha$ maps $(0,1)$ onto $\R$, so $m_\alpha>0$, $A_\alpha$ is injective, and the $e_n$ form an orthonormal basis of $H^1(\R)$ with, up to sign,
\begin{equation}\label{eq:diag-eigvec}
 e_k\circ x_\alpha=\sqrt{\mu_k}\,\upsilon_k\,(2g_\alpha)^{-1/2},\quad\text{so}\quad\int_\R fe_ke_l\dd x=\sqrt{\mu_k\mu_l}\int_0^1(f\circ x_\alpha)\frac{\upsilon_k\upsilon_l}{(2g_\alpha)^2}\dd t
\end{equation}
for measurable $f$, whenever one side converges absolutely.
\end{lemma}
\begin{proof}
\emph{Forms and Green diagonal.} \Cref{lem:levels,lem:eigen-envelope,lem:k-small} apply as $r_G\le r_K$. By \cref{lem:k-small}(b) and the symmetry of $V_\alpha$ about $\frac12$, $|V_\alpha(t)|\le|s|(t^{-2}+(1-t)^{-2})+C|s|$ on $(0,1)$. Hardy's inequality~\cite[Theorem~2.65, (2.47), p.~128]{FLW22}, unweighted, for $v\in H^1_0(0,1)$ and $v(1-\cdot)$ extended by zero to $(0,\infty)$ gives $\int_0^1v^2(t^{-2}+(1-t)^{-2})\dd t\le8\int_0^1v'^2\dd t$; with $\pi^2\nrm v_2^2\le\nrm{v'}_2^2$, $|\int_0^1V_\alpha v^2\dd t|\le C|s|\nrm{v'}_2^2$. As $H_\alpha$ and $H_D$ are the Friedrichs extensions of their minimal operators (\cref{prop:reconstruction}, $\gamma>\frac12$), both have the form domain $H^1_0(0,1)$, and $(1-C|s|)H_D\le H_\alpha\le(1+C|s|)H_D$. Shrinking $r_G$ so that $C|s|\le\frac14$, the order of resolvents at $0$~\cite[Theorem~VI-2.21, p.~330]{Kato} gives $(1+C|s|)^{-1}H_D^{-1}\le H_\alpha^{-1}\le(1-C|s|)^{-1}H_D^{-1}$; testing with $(2h)^{-1}\ind_{(t-h,t+h)}$, $h\downarrow0$, and the continuity of $G_\alpha$ (\cref{thm:A}) and of the kernel $(t\wedge z)(1-t\vee z)$ of $H_D^{-1}$ give the bound on $g_\alpha$.

\emph{Physical profile.} As $\dd x_\alpha/\dd t=(2g_\alpha)^{-1}$ and $x_\alpha(\frac12)=0=x_{1/2}(\frac12)$, $|x_\alpha(t)-x_{1/2}(t)|\le2C|s||x_{1/2}(t)|$, where $x_{1/2}(t)=\frac12\log\frac t{1-t}$; so $x_\alpha$ maps $(0,1)$ onto $\R$, and $m_\alpha>0$ by \cref{prop:green-coordinate}. Then $A_\alpha$, with $\ip v{A_\alpha v}=\int_\R m_\alpha v^2\dd x$, is injective, its unit eigenvectors form an orthonormal basis, and \cref{prop:green-coordinate} with $\dd x_\alpha=\dd t/(2g_\alpha)$ gives \eqref{eq:diag-eigvec}. For $x\in\R$, $x_D=x_{1/2}(t_\alpha(x))$ satisfies $|x_D-x|\le2C|s||x_D|$, hence $|x_D|\ge\frac34|x|$ and $|x_D-x|\le4C|s||x|$ after shrinking $r_G$. As $2t(1-t)=\frac12\sech^2x_D$ at $t=t_\alpha(x)=t_{1/2}(x_D)=\frac12(1+\tanh x_D)$, \eqref{eq:xpic} gives $\sqrt{m_\alpha(x)}=2g_\alpha(t_\alpha(x))=(1+O(|s|))\frac12\sech^2x_D$ and $\sqrt{m_{1/2}(x)}=\frac12\sech^2x$. With $|(\sech^2)'|\le2\sech^2$ and $\sech^2w\le4e^{-3|x|/2}$ for $w$ between $x$ and $x_D$, the mean value theorem gives $|\sqrt{m_\alpha}-\sqrt{m_{1/2}}|\le C|s|(1+|x|)e^{-3|x|/2}$, and both are at most $Ce^{-3|x|/2}$. As $u_\alpha$, $\frac34a_\alpha$ and $m_\alpha$ are the powers $\frac32$, $\frac12$ and $2$ of $\sqrt{m_\alpha}$, the bounds $|a^p-b^p|\le p\max(a,b)^{p-1}|a-b|$ ($p\ge1$), $|\sqrt a-\sqrt b|\le|a-b|/\sqrt b$ and $\sqrt{m_{1/2}}\ge\frac12e^{-2|x|}$ give $|u_\alpha-u_{1/2}|+|m_\alpha-m_{1/2}|\le C|s|(1+|x|)e^{-9|x|/4}$ and $|a_\alpha-a_{1/2}|\le C|s|(1+|x|)e^{-|x|/2}$.

\emph{Critical metric.} Compressing $H_\alpha^{-1}\le(1-C|s|)^{-1}H_D^{-1}$ to the span of the first $L$ sine functions, applying the L\"owner--Heinz theorem~\cite[Theorem~V.1.9, p.~115]{Bha} and letting $L\to\infty$ (the compressions of these compact operators converge in norm, and so do their $\frac34$ powers, $t^{3/4}$ being a uniform limit of polynomials on bounded intervals) give $H_\alpha^{-3/4}\le C_1H_D^{-3/4}$. The kernels $B_\alpha(t,z)=\sum_n\mu_n^{3/4}\upsilon_n(t)\upsilon_n(z)$ and $B_D(t,z)=2\pi^{-3/2}\sum_nn^{-3/2}\sin\pi nt\sin\pi nz$ are continuous by \cref{lem:levels,lem:eigen-envelope}(c). For real $w\in L^2(0,1)$ the operators $S_\alpha=\mathsf M_{|w|^{1/2}}H_\alpha^{-3/4}\mathsf M_{|w|^{1/2}}$ and $S_D=\mathsf M_{|w|^{1/2}}H_D^{-3/4}\mathsf M_{|w|^{1/2}}$ have the kernels $|w(t)|^{1/2}B(t,z)|w(z)|^{1/2}\in L^2((0,1)^2)$, $B=B_\alpha,B_D$, and $0\le S_\alpha\le C_1S_D$ (on $\{\varphi:|w|^{1/2}\varphi\in L^2\}$, then by continuity); so (O1) and~\cite[Theorem~2.11, (2.7), p.~23]{Sim05} give
\[
 \int\!\!\int|w(t)w(z)|B_\alpha(t,z)^2\dd t\dd z=\nrm{S_\alpha}_{\mathfrak S_2}^2\le C_1^2\nrm{S_D}_{\mathfrak S_2}^2=C_1^2\int\!\!\int|w(t)w(z)|B_D(t,z)^2\dd t\dd z.
\]

Let $\Psi(\theta)=\sum_nn^{-3/2}\cos n\theta$, so that $B_D(t,z)=\pi^{-3/2}[\Psi(\pi|z-t|)-\Psi(\pi(z+t))]$. On $(0,\pi]$, $\Psi'(\theta)=-\sum_nn^{-1/2}\sin n\theta$, locally uniformly by Abel summation, and splitting at $L=\lfloor1/\theta\rfloor$, with $|\sum_{a\le n\le b}\sin n\theta|\le\pi/\theta$ and Abel summation for the tail, $|\Psi'(\theta)|\le\theta\sum_{n\le L}n^{1/2}+2\pi\theta^{-1}(L+1)^{-1/2}\le(1+2\pi)\theta^{-1/2}$. Hence $|B_D(t,z)|\le C(\sqrt{z+t}-\sqrt{z-t})\le Ct/\sqrt z$ for $t\le z$, $t+z\le1$, and the symmetry $B_D(t,z)=B_D(1-z,1-t)$ covers $t+z>1$; with $\chi(t)=\min(t,1-t)$, $|B_D(t,z)|\le C\min(\chi(t),\chi(z))\max(\chi(t),\chi(z))^{-1/2}$. As $g_\alpha\ge\frac34t(1-t)\ge\frac38\chi$, $B_D(t,z)^2/(g_\alpha(t)g_\alpha(z))\le C\min(\chi(t),\chi(z))\max(\chi(t),\chi(z))^{-2}$, whose integral in $z$ is at most $2C\int_0^\infty\min(a,u)\max(a,u)^{-2}\dd u=3C$, $a=\chi(t)$; so $2|w(t)w(z)|\le w(t)^2+w(z)^2$ gives $\int\!\!\int|w(t)w(z)|B_D(t,z)^2(g_\alpha(t)g_\alpha(z))^{-1}\dd t\dd z\le3C\nrm w_2^2$.

Let $y\in L^2(\R)$ be real and $w=(a_\alpha y\circ x_\alpha)/(2g_\alpha)=\frac43(y\circ x_\alpha)(2g_\alpha)^{-1/2}$, so that $\nrm w_2^2=\frac{16}9\nrm y_2^2$ and, by \eqref{eq:diag-eigvec}, $\ip{e_i}{A_{a_\alpha y}e_j}=\sqrt{\mu_i\mu_j}\int_0^1w\upsilon_i\upsilon_j(2g_\alpha)^{-1}\dd t$. If $w$ vanishes near $0$ and $1$, then $\mu_i\mu_j/(\sqrt{\mu_i}+\sqrt{\mu_j})\le\frac12(\mu_i\mu_j)^{3/4}$ and the uniformly convergent expansion of $B_\alpha$ bound the left side of \eqref{eq:canonical-critical-metric} by $\frac18\int\!\!\int B_\alpha^2|w(t)w(z)|(g_\alpha(t)g_\alpha(z))^{-1}\dd t\dd z$, hence, by the comparison bound for $w/g_\alpha$, which lies in $L^2$ as $w$ vanishes near $0$ and $1$, and then the bound for $H_D$ applied to $w$, by $C\nrm w_2^2$. For general $w$ apply this to $w\ind_{[1/j,1-1/j]}$: as $|\upsilon_i\upsilon_l|/g_\alpha$ is bounded for fixed $i,l$ (\cref{lem:eigen-envelope}(c)) and $w\in L^1$, the matrix elements converge by dominated convergence, and Fatou's lemma for the double series proves \eqref{eq:canonical-critical-metric}.
\end{proof}

\subsection{Localization}\label{sec:localization}

Let $\dot H^1(\R^6)$ be the completion of $C_c^\infty(\R^6)$ in the norm $\nrm v_{\dot H}=\nrm{\nabla v}_2$, with inner product $\ip\cdot\cdot_{\dot H}$. Let $\bar g(y)=4(1+|y|^2)^{-2}$, and let $\mathcal M$ be the set of the functions $c\bar g((\cdot-b)/r)$ and $\mathcal M_0$ the set of the functions $c\bar g(\cdot/r)$, where $c\in\R$, $b\in\R^6$ and $r>0$.

\begin{lemma}[Centering]\label{lem:centering}
For radial $u\in\dot H^1(\R^6)$,
\[
 \inf_{h\in\mathcal M_0}\nrm{u-h}_{\dot H}^2\le4\inf_{g\in\mathcal M}\nrm{u-g}_{\dot H}^2 .
\]
\end{lemma}
\begin{proof}
Rotations act isometrically on $\dot H^1(\R^6)$, and the average $Pv=\int_{SO(6)}v\circ R\dd R$ over the Haar probability measure is the orthogonal projection onto the radial functions. Let $g=c\bar g((\cdot-b)/r)\in\mathcal M$ and $h=c\bar g(\cdot/r)\in\mathcal M_0$. As $u-Pg$ and $Pg-h$ are radial and $g-Pg$ is orthogonal to the radial functions,
\[
 \nrm{u-g}_{\dot H}^2=\nrm{u-Pg}_{\dot H}^2+\nrm{g-Pg}_{\dot H}^2,\qquad \nrm{g-h}_{\dot H}^2=\nrm{Pg-h}_{\dot H}^2+\nrm{g-Pg}_{\dot H}^2 .
\]
Since $R_0=-I$ lies in $SO(6)$ and $\bar g$ is even, $g\circ R_0=c\bar g((\cdot+b)/r)$, and $g\circ R_0-Pg=(g-Pg)\circ R_0$; so $\nrm{g-g\circ R_0}_{\dot H}\le2\nrm{g-Pg}_{\dot H}$.

Let $N^2=\nrm{\bar g}_{\dot H}^2$ and $k(\rho)=N^{-2}\ip{\bar g(\cdot-\rho e)}{\bar g}_{\dot H}$ for a unit vector $e$; $k$ does not depend on $e$. Scaling gives $\nrm{g-h}_{\dot H}^2=2c^2r^4N^2(1-k(|b|/r))$ and $\nrm{g-g\circ R_0}_{\dot H}^2=2c^2r^4N^2(1-k(2|b|/r))$. As $-\Delta\bar g=6\bar g^2$, $k(\rho)=6N^{-2}(\bar g*\bar g^2)(\rho e)$. The convolution $F=f_1*f_2$ of nonnegative radial nonincreasing functions is radial and nonincreasing: for $|y|<|y'|$ let $\sigma$ be the reflection in the bisecting hyperplane of $y,y'$ and $H$ the open half-space containing $y$, hence $0$; for $x\in H$, $|x|\le|\sigma x|$, $|y-x|\le|y'-x|$, $|y-\sigma x|=|y'-x|$ and $|y'-\sigma x|=|y-x|$, so
\[
 F(y)-F(y')=\int_H\bigl(f_2(x)-f_2(\sigma x)\bigr)\bigl(f_1(y-x)-f_1(y'-x)\bigr)\dd x\ge0 .
\]
Hence $k(2|b|/r)\le k(|b|/r)$ and $\nrm{g-h}_{\dot H}^2\le\nrm{g-g\circ R_0}_{\dot H}^2\le4\nrm{g-Pg}_{\dot H}^2$, so $\nrm{Pg-h}_{\dot H}^2\le3\nrm{g-Pg}_{\dot H}^2$, and by the Cauchy--Schwarz inequality $\nrm{u-h}_{\dot H}\le\nrm{u-Pg}_{\dot H}+\sqrt3\,\nrm{g-Pg}_{\dot H}\le2\nrm{u-g}_{\dot H}$.
\end{proof}

\begin{proof}[Proof of \cref{lem:global-localization}]\refstepcounter{prooflink}\label{proof:lem:global-localization}
\emph{The quantitative inequality.} With $\nrm\cdot_A$ and $S=4/C_\mathrm{SN}$ of \cref{app:moment} and $c_A=\frac14\bigl(\frac1{20}-\frac1{12\sqrt7}\bigr)>\frac1{220}$, we show
\begin{equation}\label{eq:quant-sobolev-short}
 \nrm w_A^2-S\nrm w_3^2\ge c_A\inf_{b\ge0,a\in\R}\nrm{w-b\sech^2(\cdot-a)}_A^2
 \qquad(0\le w\in H^1(\R)).
\end{equation}
By \eqref{eq:emden-fowler}, $\pi^{-3/2}\mathcal T$, with the Emden--Fowler map $\mathcal T$ of \cref{app:moment}, is a linear isometry of $(H^1(\R),\nrm\cdot_A)$ into the radial functions of $\dot H^1(\R^6)$ that preserves positivity; by \eqref{eq:emden-fowler-bubble} it maps the functions $b\sech^2(\cdot-a)$, $a,b\in\R$, onto $\mathcal M_0$. In dimension $6$, where $q=3$ and $\mathsf m(\nu)=\frac25-\frac23\nu$, \cite[Proposition~2.4 and (11), p.~372; Theorem~3.1, p.~392; Section~3.3 and Remark~3.11, pp.~405--407]{DEFFL25} give the stability inequality~\cite[(48), p.~407]{DEFFL25} for nonnegative functions with the constant $\delta\,\mathsf m(\sqrt{\delta/(1-\delta)})$ for every $\delta\in(0,\frac12)$; at $\delta=\frac18$ this constant is $\frac1{20}-\frac1{12\sqrt7}=4c_A$, so
\[
 \nrm f_{\dot H}^2-\pi S\nrm f_3^2\ge4c_A\inf_{g\in\mathcal M}\nrm{f-g}_{\dot H}^2\qquad(0\le f\in\dot H^1(\R^6)).
\]
For $f=\mathcal Tw$, $0\le w\in H^1(\R)$, \cref{lem:centering} and division by $\pi^3$ give \eqref{eq:quant-sobolev-short} with $b\in\R$, and $b\ge0$ suffices, as $\ip w{\sech^2(\cdot-a)}_A=6\int_\R w\sech^4(\cdot-a)\dd x\ge0$.

\emph{The density inequality.} For $a\in\R$ let $v_a=\sqrt{15/2}\,u_{1/2}(\cdot-a)=(15/16)^{1/2}\sech^3(\cdot-a)$, a unit vector of $L^2(\R)$. Let $m\ne0$, first with $E(m)=1$, and put $\Xi=e^{-2|\cdot|}*m$, $L=\nrm{\Xi}_3$ and $\delta_{\mathrm{SN}}=C_\mathrm{SN}-T_2(m)$. By \eqref{eq:moment-chain}, valid for every nonnegative $m\in L^{3/2}(\R)$ (\cref{app:moment}), $\nrm{\Xi}_A^2=4T_2(m)$ and $0<T_2(m)\le L\le\sqrt{C_\mathrm{SN}T_2(m)}$; hence $\delta_{\mathrm{SN}}\ge0$ and $\nrm{\Xi}_A^2-SL^2\le4T_2(m)-ST_2(m)^2\le4\delta_{\mathrm{SN}}$. Integrating $\frac23a^2+\frac13b^2-a^{4/3}b^{2/3}\ge\frac13(a-b)^2$ ($a,b\ge0$) for the unit vectors $m^{3/4}$ and $(\Xi/L)^{3/2}$ of $L^2(\R)$ gives $\nrm{m^{3/4}-(\Xi/L)^{3/2}}_2^2\le3(1-T_2(m)/L)\le3\delta_{\mathrm{SN}}/C_\mathrm{SN}$. We show $\inf_a\nrm{(\Xi/L)^{3/2}-v_a}_2^2\le144\delta_{\mathrm{SN}}/(c_AC_\mathrm{SN})$. As unit vectors are at distance at most $2$, this holds if $\delta_{\mathrm{SN}}>C_\mathrm{SN}/2$. Otherwise $L\ge T_2(m)\ge C_\mathrm{SN}/2$, and for $\eta>0$, \eqref{eq:quant-sobolev-short} for $0\le \Xi\in H^1(\R)$ and \eqref{eq:sharp-GN} give $h=b\sech^2(\cdot-a)$, $b\ge0$, with $\nrm{\Xi-h}_3^2\le S^{-1}\nrm{\Xi-h}_A^2\le C_\mathrm{SN}(\delta_{\mathrm{SN}}+\eta)/c_A$. If $b=0$, then $C_\mathrm{SN}^2/4\le L^2\le C_\mathrm{SN}(\delta_{\mathrm{SN}}+\eta)/c_A$, and the bound $144(\delta_{\mathrm{SN}}+\eta)/(c_AC_\mathrm{SN})\ge36$ is trivial. If $b>0$, then $\nrm{\Xi/L-h/\nrm h_3}_3\le2\nrm{\Xi-h}_3/L$, $(h/\nrm h_3)^{3/2}=v_a$, and $\nrm{f_1^{3/2}-f_2^{3/2}}_2\le3\nrm{f_1-f_2}_3$ for nonnegative unit vectors $f_1,f_2$ of $L^3$, by $|a^{3/2}-b^{3/2}|\le\frac32|a-b|(\sqrt a+\sqrt b)$ and H\"older's inequality; so $\inf_a\nrm{(\Xi/L)^{3/2}-v_a}_2^2\le36\nrm{\Xi-h}_3^2/L^2\le144(\delta_{\mathrm{SN}}+\eta)/(c_AC_\mathrm{SN})$, and $\eta\downarrow0$ gives the claim. Hence $\inf_a\nrm{m^{3/4}-v_a}_2^2\le K\delta_{\mathrm{SN}}$ with $K=(6+288/c_A)/C_\mathrm{SN}$. For general $m$ apply this to $E(m)^{-2/3}m$: with $E=E(m)$ and $E_{\mathrm{SN}}=E_{\mathrm{SN}}(m)$, $C_\mathrm{SN}(E^{4/3}-E_{\mathrm{SN}}^{4/3})=C_\mathrm{SN}E^{4/3}-T_2(m)\ge K^{-1}E^{1/3}\inf_a\nrm{m^{3/4}-\sqrt Ev_a}_2^2$. Finally $E\ge E_{\mathrm{SN}}$, $E^{4/3}-E_{\mathrm{SN}}^{4/3}\le\frac43E^{1/3}(E-E_{\mathrm{SN}})$, $(\sqrt E-\sqrt{E_{\mathrm{SN}}})^2\le E-E_{\mathrm{SN}}$, the triangle inequality and $\sqrt{E_{\mathrm{SN}}}\,v_a=\sqrt{15E_{\mathrm{SN}}/2}\,u_{1/2}(\cdot-a)$ prove \eqref{eq:global-localization} with $c_1=(2+\frac83C_\mathrm{SN}K)^{-1}=(18+768/c_A)^{-1}>5.9\cdot10^{-6}$.
\end{proof}

\subsection{Calibration}\label{sec:unified-calibration}

With $y$, $D=D(m)$ and $\omega_2$ of \eqref{eq:diag-omega}, also
\begin{equation}\label{eq:positive-density-remainder}
 0\le\omega_2\le m+\tfrac13m_\alpha,\qquad\tfrac32\sqrt{m_\alpha}\,\omega_2\le\tfrac12y^2,
\end{equation}
the first as $\omega_2=m+\frac13m_\alpha-\frac43u_\alpha^{1/3}m^{3/4}$, the second as $3\omega_2\le u_\alpha^{-2/3}y^2$, which for $z=(m^{3/4}/u_\alpha)^{1/3}$ is $(z^3-1)^2-3[z^4-1-\frac43(z^3-1)]=z^3(z-1)^2(z+2)\ge0$, while $\sqrt{m_\alpha}=u_\alpha^{2/3}$.

For a positive semidefinite matrix $A$ with eigenvalues $\lambda_i$ and a symmetric matrix $Z$ of the same size put $h_A(Z)=\sum_{i,j}Z_{ij}^2/(\sqrt{\lambda_i}+\sqrt{\lambda_j})$ in an orthonormal eigenbasis of $A$, with $0/0=0$ and $c/0=\infty$ for $c>0$. Entrywise maximization gives $h_A(Z)=\sup_Q(2\tr ZQ-2\tr\sqrt AQ^2)$ over symmetric $Q$; as $A\ge cB$, $c>0$, implies $\sqrt A\ge\sqrt c\sqrt B$~\cite[Theorem~V.1.9, p.~115]{Bha}, replacing $Q$ by $Q/\sqrt c$ gives $h_A(Z)\le c^{-1/2}h_B(Z)$. Also $h_A(Z+Z')\le2h_A(Z)+2h_A(Z')$.

\begin{proof}[Proof of \cref{prop:calibration}]\refstepcounter{prooflink}\label{proof:prop:calibration}
Let $r_G$ be that of \cref{lem:canonical-metric}, and put $R(m)=\tr A_m^{3/2}-\tr A_\alpha^{3/2}-\frac32\tr\bigl[A_\alpha^{1/2}(A_m-A_\alpha)\bigr]$.

\emph{Part (b), first step: $0\le\sum_n\sqrt{\mu_n}\,\Delta_n(m)\le\frac23R(m)$.}
As $A_\alpha^{1/2}\in\mathfrak S_3$ and $A_m\in\mathfrak S_{3/2}$, $A_\alpha^{1/2}A_m$ is of trace class~\cite[Theorem~2.8, (2.5b), p.~21]{Sim05}, and its trace in the basis $(e_n)$~\cite[Theorem~3.1, p.~31]{Sim05} is the series $\sum_n\sqrt{\mu_n}\int_\R me_n^2\dd x$ of nonnegative terms; with $\sum_n\sqrt{\mu_n}\,\mu_n(m)<\infty$ (H\"older's inequality), the series of the claim converges absolutely and $R(m)$ is finite. Let $P_{\le L}$ be the orthogonal projection onto $e_1,\ldots,e_L$ and $v_k$ unit eigenvectors of $A_m$ for its nonzero eigenvalues. Then $\sum_{n\le L}\int_\R me_n^2\dd x=\tr[P_{\le L}A_m]=\sum_k\mu_k(m)\nrm{P_{\le L}v_k}^2$, with weights in $[0,1]$ of sum at most $L$, so $\Delta_{\le L}=\sum_{n\le L}\Delta_n(m)\ge0$; this is Ky Fan's maximum principle~\cite[Exercise~II.1.13, (II.15), p.~35]{Bha}. As $\sqrt{\mu_n}$ decreases (\cref{lem:levels}), Abel summation gives $\sum_{n\le L}\sqrt{\mu_n}\,\Delta_n(m)=\sum_{n<L}(\sqrt{\mu_n}-\sqrt{\mu_{n+1}})\Delta_{\le n}+\sqrt{\mu_L}\Delta_{\le L}\ge0$. Young's inequality $ab\le\frac13a^3+\frac23b^{3/2}$ gives $\sum_n\sqrt{\mu_n}\,\mu_n(m)\le\frac13\tr A_\alpha^{3/2}+\frac23\tr A_m^{3/2}$; subtracting $\tr[A_\alpha^{1/2}A_m]$ gives the upper bound.

\emph{Part (b), second step: $R(m)\le CD^2$.}
Let $X=A_{a_\alpha y}$, where $a_\alpha y\in L^{3/2}$ as $a_\alpha\in L^6$, and $Y=A_{\omega_2}\ge0$, so that $A_m=A_\alpha+X+Y$. By \eqref{eq:canonical-critical-metric}, $\sum_{i,j}\ip{e_i}{Xe_j}^2/(\sqrt{\mu_i}+\sqrt{\mu_j})\le CD^2$, and $\tr Y^{3/2}\le\pi^{-1}\int_\R\omega_2^{3/2}\dd x\le\pi^{-1}D^2$ by \cref{lem:density-trace-ideal} and \eqref{eq:diag-omega}. Fix $L$ and, on the range of $P_{\le L}$, let $A_0=P_{\le L}A_\alpha P_{\le L}$, $A_1=P_{\le L}A_mP_{\le L}$, $A_t=(1-t)A_0+tA_1$, $X^L=P_{\le L}XP_{\le L}$ and $Y^L=P_{\le L}YP_{\le L}$. Then $h_{A_0}(X^L)\le CD^2$, and $h_{Y^L}(Y^L)=\frac12\tr(Y^L)^{3/2}\le\frac12\tr Y^{3/2}$ by (O1), as $Y^L=Z^*Z$ for $Z=Y^{1/2}P_{\le L}$ and $ZZ^*\le Y$. As $A_t\ge(1-t)A_0$ and $A_t\ge\min(t,1-t)(A_0+A_1)\ge t(1-t)Y^L$, since $A_0+A_1=P_{\le L}A_{m+m_\alpha}P_{\le L}$ and $\omega_2\le m+m_\alpha$ \eqref{eq:positive-density-remainder}, for $0<t<1$ we get $h_{A_t}(X^L)\le C(1-t)^{-1/2}D^2$ and $h_{A_t}(Y^L)\le C[t(1-t)]^{-1/2}D^2$.

Let $\varphi(t)=\tr A_t^{3/2}$, continuous on $[0,1]$. For $0\le t<1$, $A_t>0$, and the Daleckii--Krein formula~\cite[Theorem~V.3.3, (V.12), p.~124]{Bha}, carried from $(-1,1)$ by an affine change of variable to an interval in $(0,\infty)$ containing the spectra of $A_\tau$ for $\tau$ near $t$, gives for $F(\lambda)=\lambda^{3/2}$ and $F'$ that $\varphi'(t)=\tr[F'(A_t)\dot A]$ and $\varphi''(t)=\sum_{i,j}F'^{[1]}(\lambda_i,\lambda_j)\dot A_{ij}^2=\frac32h_{A_t}(\dot A)$ in an eigenbasis of $A_t$, $\dot A=A_1-A_0=X^L+Y^L$, as $F'^{[1]}(\lambda,\lambda')=\frac32(\sqrt\lambda+\sqrt{\lambda'})^{-1}$. So $0\le\varphi''(t)\le3h_{A_t}(X^L)+3h_{A_t}(Y^L)\le C[t(1-t)]^{-1/2}D^2$, and Taylor's formula on $[0,\tau]$, $\tau\uparrow1$, gives $\varphi(1)-\varphi(0)-\varphi'(0)\le CD^2$. As $L\to\infty$, $P_{\le L}A_mP_{\le L}\to A_m$ in $\mathfrak S_{3/2}$, since $A_m$ is the $\mathfrak S_{3/2}$-limit of its finite-rank spectral truncations, whose compressions converge in norm; so $\varphi(1)\to\tr A_m^{3/2}$, while $\varphi(0)=\sum_{n\le L}\mu_n^{3/2}$ and $\varphi'(0)=\frac32\sum_{n\le L}\sqrt{\mu_n}(\int_\R me_n^2\dd x-\mu_n)$ converge to $\tr A_\alpha^{3/2}$ and $\frac32\tr[A_\alpha^{1/2}(A_m-A_\alpha)]$. Hence $R(m)\le CD^2$, which proves (b).

\emph{Part (a).} As $E(m)-E(m_\alpha)=\nrm{u_\alpha+y}_2^2-\nrm{u_\alpha}_2^2=2\ip{u_\alpha}y_{L^2}+D^2$ and $2u_\alpha y=\frac32\sqrt{m_\alpha}\,a_\alpha y=\frac32\sqrt{m_\alpha}\,(m-m_\alpha-\omega_2)$, \eqref{eq:positive-density-remainder} gives
\[
 E(m)-E(m_\alpha)\ge\tfrac32\int_\R\sqrt{m_\alpha}\,(m-m_\alpha)\dd x+\tfrac12D^2.
\]
By the Fubini--Tonelli theorem, with $|18\mu_n+\eta_n|\le C\sqrt{\mu_n}$ ($\mu_n\le C_L$, \cref{lem:levels}) and $\tr[A_\alpha^{1/2}A_{|m-m_\alpha|}]<\infty$ as in (b), the expansion of $\frac32\sqrt{m_\alpha}$ may be integrated termwise against $m-m_\alpha$. As $\int_\R(m-m_\alpha)e_n^2\dd x=\mu_n(m)-\mu_n-\Delta_n(m)$ and, in the basis $(e_n)$~\cite[Theorem~3.1, p.~31]{Sim05}, $18\sum_n\mu_n\ip{e_n}{(A_m-A_\alpha)e_n}=18\tr[A_\alpha(A_m-A_\alpha)]=9\tr A_m^2-9\tr A_\alpha^2-9\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}^2$, this gives \eqref{eq:unified-calibration-gap}, the series converging absolutely by $|\eta_n|\le C_\eta\sqrt{\mu_n}$ and (b).
\end{proof}

\subsection{The homogeneous gap}\label{sec:homogeneous}

\begin{proof}[Proof of \cref{lem:homogeneous-gap}]\refstepcounter{prooflink}\label{proof:lem:homogeneous-gap}
$T$ has the symmetric kernel $3\sech x\,e^{-2|x-x'|}\sech x'$ in $L^2(\R^2)$, so it is compact and self-adjoint. As $e^{-2|\cdot|}*=4(-\partial_x^2+4)^{-1}$~\cite[Theorem~6.23(vi) and (8), p.~164]{LL01}, $T=ZZ^*$ for the compact $Z=\sqrt{12}\sech\cdot(-\partial_x^2+4)^{-1/2}$, and by (O1) $T$ and $Z^*Z$ have the same nonzero eigenvalues and multiplicities. $Z^*Z$ is the operator $A^{-1/2}BA^{-1/2}$ of~\cite[Lemma~1.54, p.~61]{FLW22} for the form of $-\partial_x^2+4\ge4$ on $H^1(\R)$ and of the bounded form $12\int_\R\sech^2x\,|w|^2\dd x$, which satisfy the hypotheses of~\cite[Section~1.2.8, p.~59]{FLW22} and (1.65) there; so, by~\cite[Theorem~1.52, (1.68), p.~60]{FLW22} and~\cite[Proposition~4.9, p.~256]{FLW22}, $\lambda>0$ is an eigenvalue if and only if $-4=-(\xi-l+1)^2$ for an integer $1\le l\le\lceil\xi\rceil$, where $\xi(\xi+1)=12/\lambda$, $\xi>0$, that is, when $\xi=j+2$, $j\ge0$, and it is then simple. As $(-\partial_x^2+4)\sech^2=6\sech^4$ and $(-\partial_x^2+4)(\sech^2\tanh)=12\sech^4\tanh$, $T\sech^3=2\sech^3$ and $T(\sech^3\tanh)=\sech^3\tanh$; so $u_{1/2}$ and $u_{1/2}'$ span the eigenspaces of $j=0,1$, the next eigenvalue is $\frac35$, and the first relation of \eqref{eq:homogeneous-gap} follows. By \eqref{eq:density-HS} and $a_{1/2}=\frac43\cdot2^{-1/2}\sech$, $9\nrm{A_{a_{1/2}y}}_{\mathfrak S_2}^2=\frac94\cdot\frac89\int\!\!\int y\sech\,e^{-2|x-x'|}(y\sech)(x')\dd x\dd x'=\frac23\langle Ty,y\rangle$.
\end{proof}

\subsection{Continuum stability}\label{sec:unified-finite}

\begin{proof}[Proof of \cref{thm:unified-stability}]\refstepcounter{prooflink}\label{proof:thm:unified-stability}
Throughout, $|s|<r_0$, so that \eqref{eq:unified-local-start} holds for every $m$, $\Omega=\Omega_s(\mu(m),\mu(m_\alpha))$, finite by \cref{lem:density-trace-ideal}, and $\vartheta(s)=\nrm{u_\alpha-u_{1/2}}_2+\nrm{a_\alpha-a_{1/2}}_6+{\nrm{m_\alpha-m_{1/2}}_{3/2}}$, so that $\vartheta(s)\le C|s|$ by \cref{lem:canonical-metric}.

\emph{Phase.} For nonzero $u\ge0$ in $L^2(\R)$, $f_u(b)=\ip{u(\cdot+b)}{u_{1/2}}_{L^2}$ is positive, tends to zero as $|b|\to\infty$, and is $C^1$ with $f_u'(b)=-\ip{u(\cdot+b)}{u_{1/2}'}_{L^2}$. At a maximum point $b_*$, $\ip{u(\cdot+b_*)-u_\alpha}{u_{1/2}'}_{L^2}=0$, since $u_\alpha$ is even (\cref{lem:k-small}(c)) and $u_{1/2}'$ is odd; and $b_*$ minimizes $\nrm{u(\cdot+b)-u_{1/2}}_2$, so $\nrm{u(\cdot+b_*)-u_\alpha}_2\le\inf_b\nrm{u(\cdot+b)-u_\alpha}_2+2\vartheta(s)$.

\emph{Local estimate.} Let $D=D(m)\le1$, $\Omega\le1$ and $y\perp u_{1/2}'$. By \cref{lem:density-trace-ideal} and \eqref{eq:diag-omega}, $\nrm{A_{(a_\alpha-a_{1/2})y}}_{\mathfrak S_2}\le\vartheta(s)D$ and $\nrm{A_{\omega_2}}_{\mathfrak S_2}\le D^{4/3}$, while $9\nrm{A_{a_{1/2}y}}_{\mathfrak S_2}^2=\frac23\langle Ty,y\rangle\le\frac43D^2$ by \eqref{eq:homogeneous-gap}; so $9\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}^2\le\frac23\langle Ty,y\rangle+C(\vartheta(s)+D^{1/3})D^2$. Write $y=\theta u_{1/2}/\nrm{u_{1/2}}_2+y_\perp$ with $y_\perp\perp u_{1/2},u_{1/2}'$; by \cref{lem:homogeneous-gap}, $\langle Ty,y\rangle=2\theta^2+\langle Ty_\perp,y_\perp\rangle\le\frac35D^2+\frac75\theta^2$.

The second moment controls $\theta$. By \eqref{eq:density-HS}, $T_2(m)-T_2(m_\alpha)=2\int_\R(e^{-2|\cdot|}*m_\alpha){(m-m_\alpha)}\dd x+4\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}^2$, and $\nrm{A_{m-m_\alpha}}_{\mathfrak S_2}\le\nrm{m-m_\alpha}_{3/2}\le\nrm{a_\alpha}_6D+D^{4/3}\le CD$. By Young's inequality, replacing $m_\alpha$ by $m_{1/2}$ in the convolution costs at most $C\vartheta(s)D$, and $2e^{-2|\cdot|}*m_{1/2}=\frac23u_{1/2}^{2/3}$ (\cref{app:moment}), $\frac23u_{1/2}^{2/3}a_{1/2}=\frac89u_{1/2}$; as $m-m_\alpha-a_{1/2}y={(a_\alpha-a_{1/2})}y+\omega_2$, H\"older's inequality gives $T_2(m)-T_2(m_\alpha)=\frac89\ip{u_{1/2}}y_{L^2}+{O(\vartheta(s)D+D^{4/3})}$. As $|T_2(m)-T_2(m_\alpha)|=4|\sum_n\mu_n(m)^2-\sum_n\mu_n^2|\le4\Omega$ (\cref{lem:density-trace-ideal}), $|\theta|\le C{(\Omega+\vartheta(s)D+D^{4/3})}$. So \eqref{eq:unified-local-start} gives $E(m)-E(m_\alpha)\ge(\frac12-\frac25)D^2-\frac{14}{15}\theta^2-C{(|s|+\vartheta(s)+D^{1/3})}D^2-C\Omega$, and with $\Omega^2\le\Omega$, $E(m)-E(m_\alpha)\ge(\frac1{10}-C(|s|+\vartheta(s)+D^{1/3}))D^2-C\Omega$. So there are $r_3\in(0,1]$, $s_2>0$ and $C_0$ with $E(m)-E(m_\alpha)\ge\frac1{20}D(m)^2-C_0\Omega$ whenever $|s|\le s_2$, $D(m)\le r_3$, $\Omega\le1$ and $y\perp u_{1/2}'$. Shrink $s_2$ so that $2\vartheta(s)\le r_3/2$ for $|s|\le s_2$, and let $r_2=r_3/2$. If $|s|\le s_2$, $\Omega\le1$ and $D_c(m)<r_2$, the phase for $u=m^{3/4}$ gives $b_*$, and $m'=m(\cdot+b_*)$ has the energy and the spectrum of $m$, $D_c(m)\le D(m')\le r_3$ and the orthogonality; hence
\begin{equation}\label{eq:local-stability}
 E(m)-E(m_\alpha)\ge\tfrac1{20}D_c(m)^2-C_0\Omega .
\end{equation}

\emph{Localization.} By \cref{lem:density-trace-ideal,prop:green-coordinate} and \eqref{eq:edgedata}, $T_2(m_\alpha)=\sum_k\Lambda_k^2={[4(\alpha+1)^2(\alpha+2)]}^{-1}$, so $E_{\mathrm{SN}}(m_\alpha)$ is smooth in $\alpha$ and equals $\frac2{15}=\nrm{u_{1/2}}_2^2$ at $\alpha=\frac12$, as does $E(m_\alpha)=\nrm{u_\alpha}_2^2$; so $\vartheta_1(s)=|E(m_\alpha)-E_{\mathrm{SN}}(m_\alpha)|+\vartheta(s)\le C|s|$. Shrinking $s_2$, fix $\epsilon_G\in(0,1]$ with $T_2(m_\alpha)-4\epsilon_G\ge\frac1{45}$. If $\Omega\le\epsilon_G$, then $T_2(m)\ge\frac1{45}$, so $m\ne0$, and $|E_{\mathrm{SN}}(m)-E_{\mathrm{SN}}(m_\alpha)|+|\sqrt{E_{\mathrm{SN}}(m)}-\sqrt{E_{\mathrm{SN}}(m_\alpha)}|\le C\Omega$. Let $E(m)\le E(m_\alpha)+\epsilon_E$ and $\Omega\le\epsilon_\Omega\le\epsilon_G$. Then $E(m)-E_{\mathrm{SN}}(m)\le\vartheta_1(s)+\epsilon_E+C\epsilon_\Omega$, and \cref{lem:global-localization} and $\nrm{u_{1/2}}_2^2=\frac2{15}$ give $D_c(m)\le c_1^{-1/2}(\vartheta_1(s)+\epsilon_E+C\epsilon_\Omega)^{1/2}+C(\epsilon_\Omega+\vartheta_1(s))$. Choose $\epsilon_E,\epsilon_\Omega$ and then $\epsilon_0\le\min(s_2,r_0)$ so that the right side is less than $r_2$ for $|s|<\epsilon_0$; then such $m$ satisfy \eqref{eq:local-stability}.

\emph{Remaining cases.} Let $E_1=\sup_{|s|<\epsilon_0}E(m_\alpha)$. As $D_c(m)\le\nrm{m^{3/4}}_2+\nrm{u_\alpha}_2$, $D_c(m)^2\le2(E(m)-E(m_\alpha))+4E_1$, and $E(m)-E(m_\alpha)\ge-E_1$; so \eqref{eq:unified-omega} holds when $E(m)-E(m_\alpha)>\epsilon_E$ or $\Omega>\epsilon_\Omega$, with $\kappa=\min(\frac1{20},(2+4E_1/\epsilon_E)^{-1})$ and $C_\Omega=\max(C_0,(E_1+\kappa(2\epsilon_E+4E_1))/\epsilon_\Omega)$, and by the localization step it holds in all cases.

\emph{Bounded mass and exact spectrum.} Let $a=\mu(m)$ and $b=\mu(m_\alpha)$; then $\nrm a_{\ell^1}=\tr A_m=\frac12\int_\R m\dd x\le M'/2$ and $\nrm b_{\ell^1}=M/2<\frac14$, and $|a_k^{3/2}-b_k^{3/2}|\le\frac32{|a_k-b_k|}{(\sqrt{a_k}+\sqrt{b_k})}$, the Cauchy--Schwarz inequality, $\nrm\cdot_{\ell^2}\le\nrm\cdot_{\ell^1}$ and $|s|<\frac12$ give $\Omega_s(a,b)\le{[\nrm a_{\ell^2}+\nrm b_{\ell^2}+\frac34(\nrm a_{\ell^1}^{1/2}+\nrm b_{\ell^1}^{1/2})]}\nrm{a-b}_{\ell^2}\le(1+M')\nrm{a-b}_{\ell^2}$, the last step by $\frac34(M'/2)^{1/2}\le\frac38+\frac3{16}M'$; with \eqref{eq:unified-omega} this proves \eqref{eq:unified-lipschitz}. At the exact spectrum, $E(m)=c_*(\alpha)$ forces $D_c(m)=0$. Then translates $m^{3/4}(\cdot+b_j)$ converge to $u_\alpha$ in $L^2$; the $b_j$ are bounded, as translates escaping to infinity converge weakly to zero, and a limit point $b$ gives $m^{3/4}(\cdot+b)=u_\alpha$.
\end{proof}

\emph{The point $\alpha=\frac12$.} Here $\mu_n=(\pi n)^{-2}$, and \eqref{eq:recon-gradient} holds with $a_{0,n}=18\mu_n^2$, as $6t^2(1-t)^2=\frac15-\frac{18}{\pi^4}\sum_nn^{-4}\cos2\pi nt=\sum_n36(\pi n)^{-4}\sin^2\pi nt$ on $[0,1]$; so $\eta_n=0$ for all $n$, and \cref{thm:unified-stability} reduces to \cref{lem:global-localization}.

\subsection{Finite fibers}\label{sec:rates-finite}

\begin{proof}[Proof of \cref{cor:unified-finite}]\refstepcounter{prooflink}\label{proof:cor:unified-finite}
Let $p_n$ be as in (a) or $p_n=P_n^{(\alpha,\beta)}$, with $\Lambda=\Lambda^{(\alpha)}$, and $J\in\cJ(p_n)$. By \eqref{eq:transfer}, $E(m_J)=n^{-3}\Energy(J)$, $\nrm{m_J}_1=M_n$, and, as $\mu(m_\alpha)=\frac12\Lambda$ (\cref{prop:green-coordinate}), ${\nrm{\mu(m_J)-\mu(m_\alpha)}_{\ell^2}}\le\nrm{\lambda(A_{m_J})-\frac12\Lambda}_{\ell^1}\le\varepsilon_n$; $m_J\in L^{3/2}(\R)$, being bounded with compact support. In (a), $\varepsilon_n\to0$ and $M_n\to M$, so $M'=\sup_nM_n<\infty$, and \eqref{eq:unified-lipschitz} with this $M'$ gives $n^{-3}\Energy(J)-c_*(\alpha)\ge-C_{M'}\varepsilon_n$ uniformly on $\cJ(p_n)$, which proves (a). For (b), \cref{lem:spec} gives the hypothesis of (a) for $P_n^{(\alpha,\beta)}$, while $J_n^*\in\cJ(P_n^{(\alpha,\beta)})$ and $n^{-3}\Energy(J_n^*)\to c_*(\alpha)$ by \cref{thm:A}.
\end{proof}
\section{Diagonal regularity}\label{app:diag}

\emph{Setting.} Throughout, $|s|<r_D$, where $r_D\le1/8$ is at most the radii of \cref{lem:levels,lem:eigen-envelope,lem:canonical-metric} and so small that \eqref{eq:geometry-form} gives $\frac12t(1-t)\le g_\alpha(t)\le2t(1-t)$ on $(0,1)$; then $\gamma=1+s/2>3/4$. By \cref{lem:canonical-metric}, the unit eigenvectors $e_k$ of $A_\alpha$ form an orthonormal basis of $H^1(\R)$ and satisfy \eqref{eq:diag-eigvec}; by \cref{lem:eigen-envelope}, $|\upsilon_k(t)|\le C_U\min(1,k\min(t,1-t))^\gamma$. Below, $c$ and $C$ depend only on $c_L$, $C_L$ and $C_U$, and inner products and norms of vectors are those of $H^1(\R)$. By \eqref{eq:levels-mu}, $\mu_k-\mu_{k+1}\ge\frac12c_Lk^{-3}$ and $|\mu_n-\mu_l|\ge c_L|n^2-l^2|/(n^2l^2)$, hence, for $l\ne n$,
\begin{equation}\label{eq:diag-recip}
 \frac1{|\mu_n-\mu_l|}\le Cl^2\ \ \bigl(l\le\tfrac n2\bigr),\qquad
 \frac{Cn^3}{|n-l|}\ \ \bigl(\tfrac n2<l<2n\bigr),\qquad
 Cn^2\ \ (l\ge2n).
\end{equation}

Let $m\ge0$ belong to $L^{3/2}(\R)$, with $\Delta_n(m)$ and $D=D(m)$ as in \cref{prop:diag-reg}, and let $y$, $a_\alpha$ and $\omega_2$ be as in \eqref{eq:diag-omega}, so that $\nrm y_2=D$. As $a_\alpha=\frac43m_\alpha^{1/4}\in L^2(\R)\cap L^6(\R)$ ($\int_\R\sqrt{m_\alpha}\dd x=1$ by \cref{prop:green-coordinate}, and $E(m_\alpha)<\infty$), $a_\alpha y\in L^1(\R)\cap L^{3/2}(\R)$, and \eqref{eq:features} and \cref{lem:density-trace-ideal} define $X=A_{a_\alpha y}\in\mathfrak S_1$ and $Y=A_{\omega_2}\ge0$ in $\mathfrak S_{3/2}$, with $A_m=A_\alpha+X+Y$. With $X_{kl}=\ip{e_k}{Xe_l}=\int_\R a_\alpha ye_ke_l\dd x$ and $Y_{kl}=\ip{e_k}{Ye_l}$, $\ip{e_n}{A_me_n}=\int_\R me_n^2\dd x$ gives $\Delta_n(m)=\mu_n(m)-\mu_n-X_{nn}-Y_{nn}$.

For $I\subset\N$ let $P_I=\sum_{k\in I}\ip{e_k}\cdot e_k$, and write $P_{\le i}$, $P_{>i}$, $P_{\ne n}$ for $I=\{k\le i\}$, $\{k>i\}$, $\{k\ne n\}$. If $z>0$ and $z\ne\mu_k$ for $k\in I$, then $\inf_{k\in I}|z-\mu_k|>0$, as $\mu_k\to0$; put ${|z-A_\alpha|}_I^{\pm1/2}=\sum_{k\in I}|z-\mu_k|^{\pm1/2}\ip{e_k}\cdot e_k$, $X_I(z)={|z-A_\alpha|}_I^{-1/2}X\,{|z-A_\alpha|}_I^{-1/2}$, and $Y_I(z)$ likewise. For compact self-adjoint $R$ and $\theta>0$, $N(R;\theta)$ is the number of eigenvalues of $R$ in $(\theta,\infty)$, with multiplicity, so that $\mu_n(m)\le\theta$ if and only if $N(A_m;\theta)\le n-1$; $\lambda_k(|R|)$ are the singular values of $R$ ($\mu_k(R)$ in~\cite[Theorem~1.4]{Sim05}).

\emph{Operator facts.} As (O1) in \cref{sec:geometry}, the following facts~\cite[Section~1.1.1, p.~8]{FLW22} hold here by complexification. (O2) \emph{Glazman's lemma}: for compact self-adjoint $R$ and $\theta>0$, $N(R;\theta)=\sup\dim L$ over the subspaces $L$ with $\ip v{(R-\theta)v}>0$ for $0\ne v\in L$~\cite[Theorem~1.25, (1.48), p.~38]{FLW22}, applied to $-R$ at the level $-\theta$. (O3) \emph{Fan's inequality}: $\lambda_{j+k+1}(|Z_1+Z_2|)\le\lambda_{j+1}(|Z_1|)+\lambda_{k+1}(|Z_2|)$ for compact $Z_1,Z_2$ and $j,k\ge0$~\cite[Theorem~1.7, (1.5), p.~3]{Sim05}. (O4) For $p\ge1$, $\nrm\cdot_{\mathfrak S_p}$ is a norm, $\nrm R\le\nrm R_{\mathfrak S_p}$, and $\nrm{Z_1RZ_2}_{\mathfrak S_p}\le\nrm{Z_1}\nrm{Z_2}\nrm R_{\mathfrak S_p}$~\cite[Theorem~2.7(a), (2.3)--(2.4), p.~19]{Sim05}; $\nrm R_{\mathfrak S_2}^2=\sum_{k,l}\ip{e_k}{Re_l}^2$ and $\nrm R_{\mathfrak S_1}=\sum_k\ip{e_k}{Re_k}$ for $R\ge0$~\cite[Theorems~2.15 and~2.14, p.~25]{Sim05}; and $\nrm\cdot_{\mathfrak S_{3/2}}\le\nrm\cdot_{\mathfrak S_1}$.

\begin{lemma}[Matrix elements]\label{lem:diag-entries}
For all $k,l\ge1$,
\begin{equation}\label{eq:diag-entries}
 \begin{gathered}
 |X_{kl}|\le CD\,\frac{\sqrt{\min(k,l)}}{kl}\le CD\,(kl)^{-3/4},\qquad
 0\le Y_{kk}\le\frac{CD^{4/3}}k,\\
 \nrm X\le\nrm X_{\mathfrak S_1}\le CD,\qquad
 \nrm Y\le\nrm Y_{\mathfrak S_{3/2}}\le CD^{4/3}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:diag-eigvec}, $a_\alpha\circ x_\alpha=\frac43(2g_\alpha)^{1/2}$; with $\int_0^1(y\circ x_\alpha)^2(2g_\alpha)^{-1}\dd t=D^2$, the Cauchy--Schwarz inequality gives $|X_{kl}|\le\frac43\sqrt{\mu_k\mu_l}\,D\,(\int_0^1\upsilon_k^2\upsilon_l^2(2g_\alpha)^{-2}\dd t)^{1/2}$. For $k\le l$, $g_\alpha\ge\frac12t(1-t)$ and the envelope on both halves bound the integral by $C\int_0^{1/2}\min(1,kt)^{2\gamma}\min(1,lt)^{2\gamma}t^{-2}\dd t\le Ck$ (split at $1/l$ and $1/k$; $4\gamma-1\ge2$, $2\gamma-1\ge\frac12$), and $\mu_k\le C_Lk^{-2}$ gives the bound on $X_{kl}$. H\"older's inequality and \eqref{eq:diag-omega} give $0\le Y_{kk}\le D^{4/3}\nrm{e_k}_6^2$, and in the same way $\nrm{e_k}_6^6=\mu_k^3\int_0^1\upsilon_k^6(2g_\alpha)^{-4}\dd t\le C\mu_k^3\int_0^{1/2}\min(1,kt)^{6\gamma}t^{-4}\dd t\le Ck^{-3}$, as $6\gamma-3\ge\frac32$. By \eqref{eq:features}, $\nrm X_{\mathfrak S_1}\le\frac12\nrm{a_\alpha y}_1\le\frac12\nrm{a_\alpha}_2D$; \cref{lem:density-trace-ideal} and \eqref{eq:diag-omega} bound $Y$.
\end{proof}

\begin{lemma}[Weighted compressions]\label{lem:diag-weighted}
For $n\ge1$, $I\subset\N$ and $z>0$ with
\begin{equation}\label{eq:diag-near}
 |z-\mu_l|\ge\tfrac12|\mu_n-\mu_l|\quad(l\in I,\ l\ne n),\qquad
 |z-\mu_n|\ge\tfrac14c_Ln^{-3}\quad(\text{if }n\in I),
\end{equation}
we have $\nrm{X_I(z)}_{\mathfrak S_2}\le C_WDn^{3/2}(1+\log n)$ and $\nrm{Y_I(z)}_{\mathfrak S_{3/2}}\le C_WD^{4/3}n^2(1+\log n)$, where $C_W$ depends only on $c_L$, $C_L$ and $C_U$.
\end{lemma}
\begin{proof}
By (O4) and \eqref{eq:diag-entries}, $\nrm{X_I(z)}_{\mathfrak S_2}^2=\sum_{k,l\in I}X_{kl}^2|z-\mu_k|^{-1}|z-\mu_l|^{-1}\le CD^2\bigl(\sum_{l\in I}l^{-3/2}|z-\mu_l|^{-1}\bigr)^2$. By \eqref{eq:diag-near} and \eqref{eq:diag-recip}, the ranges $l\le n/2$, $n/2<l<2n$ with $l\ne n$, $l=n$ and $l\ge2n$ contribute to the last sum at most $Cn^{3/2}$, $Cn^{3/2}\sum_{0<|l-n|<n}|l-n|^{-1}\le Cn^{3/2}(1+\log n)$, $Cn^{3/2}$ and $Cn^2\sum_{l\ge2n}l^{-3/2}\le Cn^{3/2}$.

Let $I_1=\{l\in I:l<2n\}$, $I_2=I\setminus I_1$, $Z=Y^{1/2}|z-A_\alpha|_I^{-1/2}$ and $Z_j=Y^{1/2}|z-A_\alpha|_{I_j}^{-1/2}$. Then $Z^*Z=Y_I(z)$, $Z_j^*Z_j=Y_{I_j}(z)$ and $ZZ^*=Z_1Z_1^*+Z_2Z_2^*$, so (O1) and (O4) give $\nrm{Y_I(z)}_{\mathfrak S_{3/2}}\le\nrm{Y_{I_1}(z)}_{\mathfrak S_{3/2}}+\nrm{Y_{I_2}(z)}_{\mathfrak S_{3/2}}$. As $Y_{I_1}(z)\ge0$, (O4), \eqref{eq:diag-entries}, \eqref{eq:diag-near} and \eqref{eq:diag-recip} give $\nrm{Y_{I_1}(z)}_{\mathfrak S_{3/2}}\le\sum_{k\in I_1}Y_{kk}|z-\mu_k|^{-1}\le CD^{4/3}\sum_{k\in I_1}k^{-1}|z-\mu_k|^{-1}\le CD^{4/3}n^2(1+\log n)$, the ranges $k\le n/2$, $n/2<k<2n$ with $k\ne n$ and $k=n$ contributing at most $Cn^2$, $Cn^2(1+\log n)$ and $Cn^2$; and $\nrm{Y_{I_2}(z)}_{\mathfrak S_{3/2}}\le\sup_{k\ge2n}|z-\mu_k|^{-1}\nrm Y_{\mathfrak S_{3/2}}\le Cn^2D^{4/3}$.
\end{proof}

\begin{lemma}[Counting]\label{lem:diag-bs}
If $i\ge0$ and $\mu_{i+1}<\theta<\mu_i$, with $\mu_0=\infty$, then
\[
 i-\nrm{X_{\le i}(\theta)}_{\mathfrak S_2}^2\le N(A_m;\theta)\le i+4\nrm{X_{>i}(\theta)}_{\mathfrak S_2}^2+2^{3/2}\nrm{Y_{>i}(\theta)}_{\mathfrak S_{3/2}}^{3/2}.
\]
\end{lemma}
\begin{proof}
Let $L$ be a subspace with $\ip v{(A_m-\theta)v}>0$ for $0\ne v\in L$, and $L'$ its intersection with the range of $P_{>i}$, so that $\dim L'\ge\dim L-i$. There $\theta-A_\alpha\ge\theta-\mu_{i+1}>0$, so $v\mapsto w=|\theta-A_\alpha|_{>i}^{1/2}v$ is injective on $L'$, and $\ip v{(A_m-\theta)v}=-\nrm w^2+\ip w{Rw}$ with $R=X_{>i}(\theta)+Y_{>i}(\theta)$, so $\ip w{(R-1)w}>0$ for $w\ne0$ in the image of $L'$. By (O2), $\dim L-i\le N(R;1)$, and by (O2) for $A_m$, $N(A_m;\theta)\le i+N(R;1)$. If $a$ and $b$ are the numbers of singular values greater than $\frac12$ of $X_{>i}(\theta)$ and of $Y_{>i}(\theta)$, then (O3) gives $\lambda_{a+b+1}(|R|)\le1$, so $N(R;1)\le a+b\le4\nrm{X_{>i}(\theta)}_{\mathfrak S_2}^2+2^{3/2}\nrm{Y_{>i}(\theta)}_{\mathfrak S_{3/2}}^{3/2}$.

For the lower bound let $i\ge1$. As $Y\ge0$, a subspace on which $\ip v{(A_\alpha+X-\theta)v}>0$ for $v\ne0$ serves for $A_m$ in (O2). On the $i$-dimensional range of $P_{\le i}$, $A_\alpha-\theta\ge\mu_i-\theta>0$, and the eigenvectors of $X_{\le i}(\theta)$ in this range with eigenvalues greater than $-1$ span a subspace $L$ of codimension at most $\nrm{X_{\le i}(\theta)}_{\mathfrak S_2}^2$. For $0\ne w\in L$, $v=|\theta-A_\alpha|_{\le i}^{-1/2}w$ gives $\ip v{(A_\alpha+X-\theta)v}=\nrm w^2+\ip w{X_{\le i}(\theta)w}>0$, so (O2) gives $N(A_m;\theta)\ge\dim L$.
\end{proof}

\begin{proof}[Proof of \cref{prop:diag-reg}]\refstepcounter{prooflink}\label{proof:prop:diag-reg}
Let $n\ge1$ and $c_B=\min(1,(4C_W)^{-1})$.

\emph{Low modes.} Let $(Dn^{3/2}+D^{4/3}n^2)(1+\log n)\le c_B$. Whenever \eqref{eq:diag-near} holds, \cref{lem:diag-weighted} and (O4) give $\nrm{X_I(z)}+\nrm{Y_I(z)}\le\frac12$, and the error terms of \cref{lem:diag-bs} are at most $\frac4{16}+\frac{2^{3/2}}8<1$. Put $z_\pm=\mu_n\pm\frac14c_Ln^{-3}$. As $\mu_n-\mu_{n+1}$ and $\mu_{n-1}-\mu_n$ are at least $\frac12c_Ln^{-3}$, every $z$ with $|z-\mu_n|\le\frac14c_Ln^{-3}$ lies in $(\mu_{n+1},\mu_{n-1})$ and has $|z-\mu_l|\ge\frac12|\mu_n-\mu_l|$ for $l\ne n$; so \eqref{eq:diag-near} holds for $(I,z)=(\{l\ge n\},z_+)$, $(\{l\le n\},z_-)$ and $(\{l\ne n\},z)$. \Cref{lem:diag-bs} with $(i,\theta)=(n-1,z_+)$ and $(n,z_-)$ gives $N(A_m;z_+)\le n-1$ and $N(A_m;z_-)\ge n$, hence $z_-<\mu_n(m)\le z_+$.

Let $z=\mu_n(m)$, $A_mv=zv$ and $\nrm v=1$. On the range of $P_{\ne n}$, $P_{\ne n}(z-A_m)P_{\ne n}=|z-A_\alpha|_{\ne n}^{1/2}R_z|z-A_\alpha|_{\ne n}^{1/2}$ with $R_z=\sum_{l\ne n}\operatorname{sgn}(z-\mu_l)\ip{e_l}\cdot e_l-X_{\ne n}(z)-Y_{\ne n}(z)$; the sum is a self-adjoint unitary on this range and $\nrm{X_{\ne n}(z)+Y_{\ne n}(z)}\le\frac12$, so $R_z$ is invertible there with $\nrm{R_z^{-1}}\le2$. As $P_{\ne n}A_me_n=P_{\ne n}(X+Y)e_n$, the $P_{\ne n}$-component of $(A_m-z)v=0$ gives $P_{\ne n}v=\ip{e_n}v\,|z-A_\alpha|_{\ne n}^{-1/2}R_z^{-1}\chi$ with $\chi=|z-A_\alpha|_{\ne n}^{-1/2}(X+Y)e_n$, so $\ip{e_n}v\ne0$, and the $e_n$-component, $\ip{e_n}v(\ip{e_n}{A_me_n}-z)+\ip{(X+Y)e_n}{P_{\ne n}v}=0$, gives $\Delta_n(m)=z-\ip{e_n}{A_me_n}=\ip\chi{R_z^{-1}\chi}$. Hence $|\Delta_n(m)|\le2\nrm\chi^2\le8\sum_{l\ne n}(X_{ln}^2+Y_{ln}^2)/|\mu_n-\mu_l|$.
By \eqref{eq:diag-entries} and \eqref{eq:levels-mu}, the $X$-part is at most $CD^2\sum_{l\ne n}\min(n,l)/|n^2-l^2|\le CD^2(1+\log n)$, since $\min(n,l)/|n^2-l^2|\le|n-l|^{-1}$ for $l\le2n$ and $\le2n/l^2$ for $l>2n$. As $Y\ge0$, $Y_{ln}^2\le Y_{ll}Y_{nn}\le CD^{8/3}/(ln)$ and $\sum_lY_{ln}^2=\nrm{Ye_n}^2\le\nrm YY_{nn}\le CD^{8/3}/n$; with \eqref{eq:diag-recip}, the ranges $l\le n/2$, $n/2<l<2n$ and $l\ge2n$ contribute to the $Y$-part at most $CD^{8/3}\sum_{l\le n/2}l/n\le CD^{8/3}n$, $CD^{8/3}n\sum_{0<|l-n|<n}|l-n|^{-1}\le CD^{8/3}n(1+\log n)$ and $CD^{8/3}n$. As $D^{8/3}n=D^2(D^{4/3}n^2)^{1/2}\le D^2$, $|\Delta_n(m)|\le CD^2(1+\log n)$.

\emph{Other modes.} Otherwise $Dn^{3/2}(1+\log n)>c_B/2$ or $D^{4/3}n^2(1+\log n)>c_B/2$, and in both cases $n^{-3/2}<CD(1+\log n)$; hence $n^{-3}$, $Dn^{-3/2}$ and $D^{4/3}n^{-1}=D^{4/3}(n^{-3/2})^{2/3}$ are at most $CD^2(1+\log n)^2$; as $|\Delta_n(m)|\le|\mu_n(m)-\mu_n|+|X_{nn}|+Y_{nn}$ and $|X_{nn}|+Y_{nn}\le C{(Dn^{-3/2}+D^{4/3}n^{-1})}$ by \eqref{eq:diag-entries}, it suffices to show $|\mu_n(m)-\mu_n|\le C(n^{-3}+D^2(1+\log n)^2)$. For $i\ge1$, $\theta_i=(\mu_i+\mu_{i+1})/2$ satisfies \eqref{eq:diag-near}, with $i$ in place of $n$, for $I=\{k\le i\}$ and for $I=\{k>i\}$: $\mu_i-\theta_i=\frac12(\mu_i-\mu_{i+1})\ge\frac14c_Li^{-3}$, $\mu_l-\theta_i\ge\mu_l-\mu_i$ for $l<i$, and $\theta_i-\mu_l\ge\frac12(\mu_i-\mu_l)$ for $l>i$. So \cref{lem:diag-weighted,lem:diag-bs} give $|N(A_m;\theta_i)-i|\le x=C_1D^2n^3(1+\log n)^2$ for $1\le i\le2n$, with $C_1$ depending only on $C_W$, hence $|N(A_m;\theta_i)-i|\le j=\lfloor x\rfloor$.

If $x\le n/2-1$, then $N(A_m;\theta_{n+j})\ge n$ and $N(A_m;\theta_{n-1-j})\le n-1$, so $\mu_{n+j+1}<\mu_n(m)<\mu_{n-1-j}$, and \eqref{eq:levels-mu} with $n-1-j\ge n/2$ gives $|\mu_n(m)-\mu_n|\le C_L((n-1-j)^{-2}-(n+j+1)^{-2})\le16C_L(j+1)n^{-3}\le C(n^{-3}+D^2(1+\log n)^2)$.

Otherwise $n\le3$, or $n\ge4$ and $x>n/2-1\ge n/4$, that is, $Dn(1+\log n)\ge(4C_1)^{-1/2}$. As $\mu_n,\mu_n(m)\ge0$, $|\mu_n(m)-\mu_n|\le\max(\mu_n,\mu_n(m))$. For $n\le3$, (O3) and \eqref{eq:diag-entries} give $\mu_n(m)\le\mu_n+\nrm X+\nrm Y\le C(1+D^2)\le C(n^{-3}+D^2)$. For $n\ge4$, $\mu_n\le C_Ln^{-2}\le CD^2(1+\log n)^2$, and, with $k=\lfloor(n-1)/3\rfloor$, so that $3k+1\le n$ and $k+1\ge n/3$, two applications of (O3), $(k+1)\lambda_{k+1}(|X|)\le\nrm X_{\mathfrak S_1}$ and $(k+1)\lambda_{k+1}(Y)^{3/2}\le\nrm Y_{\mathfrak S_{3/2}}^{3/2}$ give
\[
 \mu_n(m)\le\mu_{k+1}+\lambda_{k+1}(|X|)+\lambda_{k+1}(Y)\le C\bigl(n^{-2}+Dn^{-1}+D^{4/3}n^{-2/3}\bigr)\le CD^2(1+\log n)^2,
\]
as $Dn^{-1}=D^2(Dn)^{-1}$ and $D^{4/3}n^{-2/3}=D^2(Dn)^{-2/3}$.
\end{proof}
\backmatter

\section*{Declarations}

\bmhead{Funding} No funding was received for this study.

\bmhead{Competing interests} The authors have no competing interests to declare.

\bmhead{Formal verification}
The numbered results in the main text and appendices and the analytical
claims in the main text are formalized in Lean~4 with Mathlib.
The explicit quantitative estimates that use~\cite{DEFFL25} take the cited
Sobolev stability inequality in dimension six as a hypothesis.

\bmhead{Data availability} No data sets were generated or analyzed.

\bmhead{Code availability}
The Lean formalization is available on GitHub.\footnote{\url{https://github.com/DmitriiPasechniuk/IsospectralEnergy}}
The scripts for the numerical values in Sections~\ref{sec:canonical}
and~\ref{sec:lower} are available from the corresponding author on request.

\bmhead{Use of AI tools}
The authors used the language models Claude Opus 5.5 (Anthropic) and GPT-6.1 Astra (OpenAI) for:
(i)~checking the longest proofs and chains of symbolic transformations, in addition to the authors' own verification;
(ii)~an assessment of the novelty of the methods, and suggestions of known methods that shorten a proof where such a
method is easier to check or more general;
(iii)~recommendations on places where a result or the order of a proof needs an explanation in prose;
(iv)~editing notation, typesetting and grammar;
(v)~developing the Lean formalization and checking its correspondence to the article.
The authors take full responsibility for the content of the article and the accompanying formalization.


\begin{thebibliography}{99}

\bibitem{AHM07}
S.~Albeverio, R.~Hryniv, and Ya.~Mykytyuk, Inverse spectral problems for Bessel operators.
\emph{J. Differential Equations} \textbf{241} (2007), no.~1, 130--159
\DOI{10.1016/j.jde.2007.06.017}

\bibitem{AW85}
R.~Askey and J.~Wilson, Some basic hypergeometric orthogonal polynomials that generalize Jacobi polynomials.
\emph{Mem. Amer. Math. Soc.} \textbf{54} (1985), no.~319
\DOI{10.1090/memo/0319}

\bibitem{BKMM07}
J.~Baik, T.~Kriecherbauer, K.~T.-R. McLaughlin, and P.~D. Miller, \emph{Discrete orthogonal polynomials: asymptotics and applications}.
Ann. of Math. Stud. 164, Princeton University Press, Princeton, NJ, 2007
\DOI{10.1515/9781400837137}

\bibitem{BG88}
P.~Baratella and L.~Gatteschi, The bounds for the error term of an asymptotic approximation of Jacobi polynomials.
In \emph{Orthogonal polynomials and their applications (Segovia, 1986)}, pp.~203--221, Lecture Notes in Math. 1329, Springer, Berlin, 1988
\DOI{10.1007/BFb0083360}

\bibitem{BSS00}
R.~Beals, D.~H. Sattinger, and J.~Szmigielski, Multipeakons and the classical moment problem.
\emph{Adv. Math.} \textbf{154} (2000), no.~2, 229--257
\DOI{10.1006/aima.1999.1883}

\bibitem{BCL26a}
S.~Z. Beaulac, N.~Cramp\'e, Q.~Labriet, L.~Morey, M.~J. Rivera Valladares, and L.~Vinet, The para-Racah Hamiltonian as an exactly solvable discretization of the P\"oschl--Teller box.
2026, \arxiv{2609.30624v2}

\bibitem{Bha}
R.~Bhatia, \emph{Matrix analysis}.
Grad. Texts in Math. 169, Springer, New York, 1997
\DOI{10.1007/978-1-4612-0653-8}

\bibitem{BFR90}
A.~M. Bloch, H.~Flaschka, and T.~Ratiu, A convexity theorem for isospectral manifolds of Jacobi matrices in a compact Lie algebra.
\emph{Duke Math. J.} \textbf{61} (1990), no.~1, 41--65
\DOI{10.1215/S0012-7094-90-06103-4}

\bibitem{dBG}
C.~de Boor and G.~H. Golub, The numerically stable reconstruction of a Jacobi matrix from spectral data.
\emph{Linear Algebra Appl.} \textbf{21} (1978), 245--260
\DOI{10.1016/0024-3795(78)90086-1}

\bibitem{dBS86}
C.~de Boor and E.~B. Saff, Finite sequences of orthogonal polynomials connected by a Jacobi matrix.
\emph{Linear Algebra Appl.} \textbf{75} (1986), 43--55
\DOI{10.1016/0024-3795(86)90180-1}

\bibitem{BDK05c}
L.~Borcea, V.~Druskin, and L.~Knizhnerman, On the continuum limit of a discrete inverse spectral problem on optimal finite difference grids.
\emph{Comm. Pure Appl. Math.} \textbf{58} (2005), no.~9, 1231--1279
\DOI{10.1002/cpa.20073}

\bibitem{Borg46}
G.~Borg, Eine Umkehrung der Sturm--Liouvilleschen Eigenwertaufgabe. Bestimmung der Differentialgleichung durch die Eigenwerte.
\emph{Acta Math.} \textbf{78} (1946), 1--96
\DOI{10.1007/BF02421600}

\bibitem{Car17}
E.~A. Carlen, Duality and stability for functional inequalities.
\emph{Ann. Fac. Sci. Toulouse Math. (6)} \textbf{26} (2017), no.~2, 319--350

\bibitem{CFL14}
E.~A. Carlen, R.~L. Frank, and E.~H. Lieb, Stability estimates for the lowest eigenvalue of a Schr\"odinger operator.
\emph{Geom. Funct. Anal.} \textbf{24} (2014), 63--84
\DOI{10.1007/s00039-014-0253-z}

\bibitem{Car97}
R.~Carlson, A Borg--Levinson theorem for Bessel operators.
\emph{Pacific J. Math.} \textbf{177} (1997), no.~1, 1--26
\DOI{10.2140/pjm.1997.177.1}

\bibitem{DH87}
E.~B. Davies and E.~M. Harrell~II, Conformally flat Riemannian metrics, Schr\"odinger operators, and semiclassical approximation.
\emph{J. Differential Equations} \textbf{66} (1987), 165--188
\DOI{10.1016/0022-0396(87)90030-1}

\bibitem{DEFFL25}
J.~Dolbeault, M.~J. Esteban, A.~Figalli, R.~L. Frank, and M.~Loss, Sharp stability for Sobolev and log-Sobolev inequalities, with optimal dimensional dependence.
\emph{Camb. J. Math.} \textbf{13} (2025), no.~2, 359--430
\DOI{10.4310/cjm.250325022725}

\bibitem{DELL14}
J.~Dolbeault, M.~J. Esteban, A.~Laptev, and M.~Loss, One-dimensional Gagliardo--Niren\-berg--Sobolev inequalities: remarks on duality and flows.
\emph{J. Lond. Math. Soc. (2)} \textbf{90} (2014), 525--550
\DOI{10.1112/jlms/jdu040}

\bibitem{DBK05}
V.~Druskin, L.~Borcea, and L.~Knizhnerman, On the sensitivity of Lanczos recursions to the spectrum.
\emph{Linear Algebra Appl.} \textbf{396} (2005), 103--125
\DOI{10.1016/j.laa.2004.08.031}

\bibitem{EGNT13b}
J.~Eckhardt, F.~Gesztesy, R.~Nichols, and G.~Teschl, Inverse spectral theory for Sturm--Liouville operators with distributional potentials.
\emph{J. Lond. Math. Soc. (2)} \textbf{88} (2013), no.~3, 801--828
\DOI{10.1112/jlms/jdt041}

\bibitem{EKT16}
J.~Eckhardt, A.~Kostenko, and G.~Teschl, The Camassa--Holm equation and the string density problem.
\emph{Internat. Math. Nachr.} \textbf{233} (2016), 1--24
\arxiv{1701.03598}

\bibitem{ES07}
A.~Edelman and B.~D. Sutton, From random matrices to stochastic operators.
\emph{J. Stat. Phys.} \textbf{127} (2007), no.~6, 1121--1165
\DOI{10.1007/s10955-006-9226-4}

\bibitem{FLW22}
R.~L. Frank, A.~Laptev, and T.~Weidl, \emph{Schr\"odinger operators: eigenvalues and Lieb--Thirring inequalities}.
Cambridge Stud. Adv. Math. 200, Cambridge University Press, Cambridge, 2023
\DOI{10.1017/9781009218436}

\bibitem{FW85}
C.~L. Frenzen and R.~Wong, A uniform asymptotic expansion of the Jacobi polynomials with error bounds.
\emph{Canad. J. Math.} \textbf{37} (1985), 979--1007
\DOI{10.4153/CJM-1985-053-5}

\bibitem{GK37}
F.~Gantmakher and M.~Krein, Sur les matrices compl\`etement non n\'egatives et oscillatoires.
\emph{Compositio Math.} \textbf{4} (1937), 445--476,
\url{https://www.numdam.org/item/CM_1937__4__445_0/}

\bibitem{Gat87}
L.~Gatteschi, New inequalities for the zeros of Jacobi polynomials.
\emph{SIAM J. Math. Anal.} \textbf{18} (1987), no.~6, 1549--1562
\DOI{10.1137/0518111}

\bibitem{Gat94}
L.~Gatteschi, New error bounds for asymptotic approximations of Jacobi polynomials and their zeros.
\emph{Rend. Mat. Appl. (7)} \textbf{14} (1994), no.~2, 177--198

\bibitem{GeLe51}
I.~M. Gel'fand and B.~M. Levitan, On the determination of a differential equation from its spectral function.
\emph{Izv. Akad. Nauk SSSR Ser. Mat.} \textbf{15} (1951), no.~4, 309--360; English transl. \emph{Amer. Math. Soc. Transl. (2)} \textbf{1} (1955), 253--304
\DOI{10.1090/trans2/001/11}

\bibitem{GTVZ17}
V.~X. Genest, S.~Tsujimoto, L.~Vinet, and A.~Zhedanov, Persymmetric Jacobi matrices, isospectral deformations and orthogonal polynomials.
\emph{J. Math. Anal. Appl.} \textbf{450} (2017), 915--928
\DOI{10.1016/j.jmaa.2017.01.056}

\bibitem{GLN20}
F.~Gesztesy, L.~L. Littlejohn, and R.~Nichols, On self-adjoint boundary conditions for singular Sturm--Liouville operators bounded from below.
\emph{J. Differential Equations} \textbf{269} (2020), no.~9, 6448--6491
\DOI{10.1016/j.jde.2020.05.005}

\bibitem{GS96a}
F.~Gesztesy and B.~Simon, The xi function.
\emph{Acta Math.} \textbf{176} (1996), no.~1, 49--71
\DOI{10.1007/BF02547335}

\bibitem{GST19}
A.~Gil, J.~Segura, and N.~M. Temme, Noniterative computation of Gauss--Jacobi quadrature.
\emph{SIAM J. Sci. Comput.} \textbf{41} (2019), no.~1, A668--A693
\DOI{10.1137/18M1179006}

\bibitem{GW89}
G.~M.~L. Gladwell and N.~B. Willms, A discrete Gel'fand--Levitan method for band-matrix inverse eigenvalue problems.
\emph{Inverse Problems} \textbf{5} (1989), no.~2, 165--179
\DOI{10.1088/0266-5611/5/2/005}

\bibitem{Gul23}
N.~J. Guliyev, Inverse square singularities and eigenparameter-dependent boundary conditions are two sides of the same coin.
\emph{Q. J. Math.} \textbf{74} (2023), no.~3, 889--910
\DOI{10.1093/qmath/haad004}

\bibitem{HT13}
N.~Hale and A.~Townsend, Fast and accurate computation of Gauss--Legendre and Gauss--Jacobi quadrature nodes and weights.
\emph{SIAM J. Sci. Comput.} \textbf{35} (2013), no.~2, A652--A674
\DOI{10.1137/120889873}

\bibitem{HW13}
E.~M. Harrell~II and M.~L. Wong, On a transformation of Bohl and its discrete analogue.
In \emph{Spectral analysis, differential equations and mathematical physics: a festschrift in honor of Fritz Gesztesy's 60th birthday}, pp.~191--203, Proc. Sympos. Pure Math. 87, American Mathematical Society, Providence, RI, 2013
\DOI{10.1090/pspum/087/01433}

\bibitem{Hoch67}
H.~Hochstadt, On some inverse problems in matrix theory.
\emph{Arch. Math. (Basel)} \textbf{18} (1967), 201--207
\DOI{10.1007/BF01899647}

\bibitem{Hoch74}
H.~Hochstadt, On the construction of a Jacobi matrix from spectral data.
\emph{Linear Algebra Appl.} \textbf{8} (1974), no.~5, 435--446
\DOI{10.1016/0024-3795(74)90077-9}

\bibitem{Hor54}
A.~Horn, Doubly stochastic matrices and the diagonal of a rotation matrix.
\emph{Amer. J. Math.} \textbf{76} (1954), no.~3, 620--630
\DOI{10.2307/2372705}

\bibitem{KK74}
I.~S. Kac and M.~G. Krein, On the spectral functions of the string.
\emph{Amer. Math. Soc. Transl. (2)} \textbf{103} (1974), 19--102
\DOI{10.1090/trans2/103/02}

\bibitem{Kato}
T.~Kato, \emph{Perturbation theory for linear operators}.
Reprint of the 1980 edn., Classics Math., Springer, Berlin, 1995
\DOI{10.1007/978-3-642-66282-9}

\bibitem{KLS}
R.~Koekoek, P.~A. Lesky, and R.~F. Swarttouw, \emph{Hypergeometric orthogonal polynomials and their $q$-analogues}.
Springer Monogr. Math., Springer, Berlin, 2010
\DOI{10.1007/978-3-642-05014-5}

\bibitem{KST10}
A.~Kostenko, A.~Sakhnovich, and G.~Teschl, Inverse eigenvalue problems for perturbed spherical Schr\"odinger operators.
\emph{Inverse Problems} \textbf{26} (2010), article no.~105013
\DOI{10.1088/0266-5611/26/10/105013}

\bibitem{Kr51a}
M.~G. Krein, On certain problems on the maximum and minimum of characteristic values and on the Lyapunov zones of stability.
\emph{Prikl. Mat. Mekh.} \textbf{15} (1951), no.~3, 323--348 (in Russian); English transl. \emph{Amer. Math. Soc. Transl. (2)} \textbf{1} (1955), 163--187
\DOI{10.1090/trans2/001/08}

\bibitem{KMVV04}
A.~B.~J. Kuijlaars, K.~T.-R. McLaughlin, W.~Van Assche, and M.~Vanlessen, The Riemann--Hilbert approach to strong asymptotics for orthogonal polynomials on $[-1,1]$.
\emph{Adv. Math.} \textbf{188} (2004), no.~2, 337--398
\DOI{10.1016/j.aim.2003.08.015}

\bibitem{LVZ18}
J.-M. Lemay, L.~Vinet, and A.~Zhedanov, A $q$-generalization of the para-Racah polynomials.
\emph{J. Math. Anal. Appl.} \textbf{462} (2018), 323--336
\DOI{10.1016/j.jmaa.2018.02.007}

\bibitem{Lev}
B.~Ya. Levin, \emph{Lectures on entire functions}.
Transl. Math. Monogr. 150, American Mathematical Society, Providence, RI, 1996
\DOI{10.1090/mmono/150}

\bibitem{LL01}
E.~H. Lieb and M.~Loss, \emph{Analysis}.
2nd edn., Grad. Stud. Math. 14, American Mathematical Society, Providence, RI, 2001
\DOI{10.1090/gsm/014}

\bibitem{MZL03}
E.~J. Ma, X.~F. Zhu, and X.~C. Li, Asymptotic approximations of Jacobi polynomials and their zeros with error bounds.
\emph{Tsinghua Sci. Technol.} \textbf{8} (2003), no.~1, 71--78

\bibitem{Mar86}
V.~A. Marchenko, \emph{Sturm--Liouville operators and applications}.
Oper. Theory Adv. Appl. 22, Birkh\"auser, Basel, 1986
\DOI{10.1007/978-3-0348-5485-6}

\bibitem{NZ92}
H.-D. Niessen and A.~Zettl, Singular Sturm--Liouville problems: the Friedrichs extension and comparison of eigenvalues.
\emph{Proc. London Math. Soc. (3)} \textbf{64} (1992), no.~3, 545--578
\DOI{10.1112/plms/s3-64.3.545}

\bibitem{DLMF}
F.~W.~J. Olver, A.~B. Olde Daalhuis, D.~W. Lozier, B.~I. Schneider, R.~F. Boisvert, C.~W. Clark, B.~R. Miller, B.~V. Saunders, H.~S. Cohl, and M.~A. McClain (eds.), \emph{NIST Digital Library of Mathematical Functions}.
Release 1.2.8 of 2026-09-15, accessed 2026-11-26,
\url{https://dlmf.nist.gov}

\bibitem{PT1}
D.~Pasechnyuk-Vilensky and M.~Tak\'a\v{c}, Momentum realizations of the Chebyshev iteration under Hessian variation.
Preprint, HAL hal-05876256, 2026, \url{https://hal.science/hal-05876256}

\bibitem{PT87}
J.~P\"oschel and E.~Trubowitz, \emph{Inverse spectral theory}.
Pure Appl. Math. 130, Academic Press, Boston, MA, 1987

\bibitem{PTel33}
G.~P\"oschl and E.~Teller, Bemerkungen zur Quantenmechanik des anharmonischen Oszillators.
\emph{Z. Phys.} \textbf{83} (1933), 143--151
\DOI{10.1007/bf01331132}

\bibitem{RR09}
J.~A. Ram\'irez and B.~Rider, Diffusion at the random matrix hard edge.
\emph{Comm. Math. Phys.} \textbf{288} (2009), no.~3, 887--906
\DOI{10.1007/s00220-008-0712-1}

\bibitem{RSN}
F.~Riesz and B.~Sz.-Nagy, \emph{Functional analysis}.
Frederick Ungar, New York, 1955

\bibitem{Ser07}
F.~Serier, The inverse spectral problem for radial Schr\"odinger operators on $[0,1]$.
\emph{J. Differential Equations} \textbf{235} (2007), no.~1, 101--126
\DOI{10.1016/j.jde.2006.12.014}

\bibitem{Sim05}
B.~Simon, \emph{Trace ideals and their applications}.
2nd edn., Math. Surveys Monogr. 120, American Mathematical Society, Providence, RI, 2005
\DOI{10.1090/surv/120}

\bibitem{SzN41}
B.~Sz.-Nagy, \"Uber Integralungleichungen zwischen einer Funktion und ihrer Ableitung.
\emph{Acta Sci. Math. (Szeged)} \textbf{10} (1941), 64--74,
\url{http://acta.bibl.u-szeged.hu/13524/}

\bibitem{Sz}
G.~Szeg\H{o}, \emph{Orthogonal polynomials}.
4th edn., Amer. Math. Soc. Colloq. Publ. 23, American Mathematical Society, Providence, RI, 1975
\DOI{10.1090/coll/023}

\bibitem{Tes09}
G.~Teschl, \emph{Mathematical methods in quantum mechanics. With applications to Schr\"odinger operators}.
Grad. Stud. Math. 99, American Mathematical Society, Providence, RI, 2009
\DOI{10.1090/gsm/099}; cited from the online edition of February 12, 2009, posted with the permission of the AMS

\bibitem{Tit}
E.~C. Titchmarsh, \emph{The theory of functions}.
2nd edn., Clarendon Press, Oxford, 1939

\bibitem{VZ12}
L.~Vinet and A.~Zhedanov, How to construct spin chains with perfect state transfer.
\emph{Phys. Rev. A} \textbf{85} (2012), no.~1, article no.~012323
\DOI{10.1103/PhysRevA.85.012323}

\bibitem{WZ03}
R.~Wong and Y.-Q. Zhao, Estimates for the error term in a uniform asymptotic expansion of the Jacobi polynomials.
\emph{Anal. Appl. (Singap.)} \textbf{1} (2003), no.~2, 213--241
\DOI{10.1142/S0219530503000107}

\end{thebibliography}
\end{document}